\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amssymb,amsmath,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\A}{\mathbb A}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\cD}{\mathcal D}
\newcommand{\cO}{\mathcal O}
\newcommand{\cC}{\mathcal C}
\newcommand{\cU}{\mathcal U}
\newcommand{\fm}{\mathfrak m}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Nrd}{\operatorname{Nrd}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Supp}{\operatorname{Supp}}
\newcommand{\Ann}{\operatorname{Ann}}

\newcommand{\tw}[1]{#1^{(p)}}
\newcommand{\ip}[1]{#1^{\iota'}}

\title[Structure of the known counterexamples to $DC_2$]{Structure of the known counterexamples
to the Dixmier conjecture for $A_2$:\\ shadows, graph lifts and moduli}
\author{Akihiro Maeda}
\date{21 December 2026}

\begin{document}

\begin{abstract}
Two families of non-surjective endomorphisms of the second Weyl algebra $A_2$ over a field of
characteristic zero are known in explicit form: the ``North'' family built from pairs of
differential operators of Airy type (containing Kiselev's endomorphism) and the ``South'' family
built from rational Legendrian curves. We study them through their shadows, the maps induced on
the centre after reduction modulo primes. (1) We compute the $p$-th powers of the generating
operators: for North elements all four components of the shadow are the Frobenius twists of the
classical components, in a fixed normalization; for South elements the same holds for data over a
number field, and in general after an ultraproduct up to a translation of the momenta. (2) For a
Keller map $h$ of the plane that is not an automorphism, the associated endomorphism of $A_2$ is
not a composition of automorphisms and North and South elements; the proof uses the non-proper
value set of the shadow. (3) Within the North family, a classical map with constant Poisson
brackets exists if and only if the endomorphism exists, with the same data. (4) In the sense of
Kanel-Belov and Fedorov, the graphs of the classical North maps and of the classical South maps
with data over a number field have multiplicity-one lifts. (5) North elements of degree $d$ with
$g'(0)\ne0$ and non-degenerate data are, up to composition with automorphisms on both sides, parametrized by a rational
variety of dimension $d-1$; for $d\ge3$ and $g$ with simple roots the parametrization is
finite-to-one on a dense open set, and for $d=2$ we give an invariant that separates the three
known examples of degree $2$ (the case $d=2$ uses one hypothesis, checked for one of the three). (6) If the
reduced fibre pair of a map with a position-only component (and the bracket conditions stated in
the text) has coprime orders $n,m\ge2$, the graph
has no multiplicity-one lift, extending the $(2,3)$ case of Kanel-Belov--Fedorov; this assumes
standard results on isomonodromic deformations and the analogue of one identity of
Kanel-Belov--Fedorov, which we have not written out. We conjecture that, within a family of fold
maps containing the classical North maps and built on the same fold pairs as Long's map, a lift
exists exactly when the map is built on one leaf, and outline an argument for the case $(3,2)$
under explicitly stated premises. The proofs are written by hand except where stated; the
conditional points are listed in the introduction. Nothing is formalized.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

Let $K$ be a field of characteristic zero and
$A_2=A_2(K)=K\langle x_1,x_2,\partial_1,\partial_2\rangle$ the second Weyl algebra. The Dixmier
conjecture for $A_2$ ($DC_2$) said that every endomorphism of $A_2$ is an automorphism; the plane
Jacobian conjecture ($JC_2$) says that every polynomial map $h=(h_1,h_2)$ of $\A^2$ with
$\det dh=1$ (a \emph{Keller map}) is an automorphism. $DC_2$ is false: the first counterexample
was given by Kiselev \cite{Ki1}, and a counterexample of a different kind by Petkov \cite{Pe}.
This paper is about the structure of the non-surjective endomorphisms of $A_2$ that are known in
explicit form, and of their classical maps $\A^4\to\A^4$. We consider two families.

\begin{itemize}
\item[(N)] \emph{North elements} \cite{M1}: the endomorphisms given by the lifting theorem
\cite[Theorem~7.6]{M1} for the pair of differential operators attached to a polynomial $g$ of
degree $d\ge2$ with $g(0)=0$ \cite[Proposition~7.5]{M1} (Section~\ref{sec:northdef}). They exist
for every $d\ge2$ \cite[Theorem~7.8]{M1} and have index $2d$ \cite{M4}. Kiselev's endomorphism
is of this type with $d=2$ \cite[Remark~7.10]{M1}; its classical map is of the kind of the
Poisson map of Long \cite{Lo}.
\item[(S)] \emph{South elements} \cite{M3}: the endomorphisms of \cite[Theorem~3.2]{M3} attached
to a polynomial Legendrian curve $\gamma\colon\A^1\to K^4$, a polynomial $m$ and integers $n$,
$j$, under the conditions \textup{(C1)} of the existence theorem \cite[Theorem~4.2]{M3}; in
particular $n\ge3$ (Section~\ref{sec:southshadow}). They have index $n(n+2)$ \cite{M4}. The
classical part of Petkov's example agrees with a South classical map for $n=4$, $j=0$ \cite{M4};
we have not shown that Petkov's endomorphism itself is a South element.
\end{itemize}
Kiselev has also constructed families of endomorphisms of index $4$ in which a constant of his
construction is replaced by a polynomial $\lambda(r)$ \cite{Ki3}; we do not know whether they are
compositions of North elements with automorphisms. Apart from these, we do not know of an
endomorphism of $A_2$ that is not an automorphism. The names North and South are ours and have
no meaning beyond distinguishing the two types. The numbers of the statements cited from
\cite{M1}, \cite{M3}, \cite{M4} refer to the versions in the public repositories (for \cite{M1}:
version 2.1.0).

The tool used throughout is the \emph{shadow}: for an endomorphism $\varphi$ defined over a
finitely generated ring, the reduction $\varphi_s$ modulo a prime maps the centre
$\F_s[X,\Xi]$, $X_i=x_i^p$, $\Xi_i=\partial_i^p$, into itself (Tsuchimoto, Belov-Kanel--Kontsevich
\cite{Ts1,BKK07}); the induced polynomial map of $\A^4$ preserves a Poisson bracket, and an
ultraproduct over the primes gives a polynomial map in characteristic zero
(Section~\ref{sec:shadow}).

\subsection{Results}

\begin{theoremA}[Shadows; Sections~\ref{sec:northshadow}, \ref{sec:southshadow},
\ref{sec:fourth}]
\textup{(a)} For the operators $P,Q$ of \cite{M1} with universal coefficients, $P^p=\tw p$ for
$p>2d+1$ and $Q^p=\tw q$ for $p>p_0(d)=8d^3+4d^2-2d$, where $\tw{(\ )}$ raises the coefficients
to the $p$-th power (Theorems~\ref{thm:P}, \ref{thm:Q}).

\textup{(b)} Let $N$ be a North element with classical map
$\Phi_N=(f,\lambda_0b_c,D_c,a_c)$. For primes $p>\max(p_0(d),\deg\vartheta+1,\deg c_++1)$ and
good reduction, the $p$-th powers of the images of
$x_1,x_2,\partial_2$ are the twists of $f,\lambda_0b_c,a_c$ (Proposition~\ref{prop:lift}), and
\[N(\partial_1)^p=\tw{D_c}+\tw{c_+}(\tw f),\]
where $c_+\in K[f]$ is the polynomial part of a Laurent polynomial attached to the normalization of $N(\partial_1)$; it vanishes in the
normalization of \cite[Theorem~7.6]{M1} (Theorem~\ref{thm:north4}). Every shadow of $N$ is the
base change of $\Phi_N$ followed by a shear (Proposition~\ref{prop:shadowN}); here and in the abstract,
``shadow'' means the map obtained after the ultraproduct (Section~\ref{sec:shadow}), while (b)
concerns the reduction at single primes.

\textup{(c)} Let $S$ be a South element under \textup{(C1)}. Every shadow of $S$ is the base
change of $\Phi_S$ composed with a translation of the momenta by a closed $1$-form
(Proposition~\ref{prop:shadowS}). If the data are defined over a number field, then for $p\gg0$ the
$p$-th powers of the quantized frame are exactly the twisted classical frame map on $\{x\ne0\}$
(Theorem~\ref{thm:southexact}), and the $p$-th powers of the images of the generators are the
twists of the components of $\Phi_S$ (Corollary~\ref{cor:southlift} and
Lemma~\ref{lem:noresidue}).
\end{theoremA}

\begin{theoremB}[Non-decomposition; Theorem~\ref{thm:U}]
Let $h$ be a Keller map of the plane over $K$ that is not an automorphism, and $\varphi_h$ the
endomorphism $x_i\mapsto h_i$, $\partial_i\mapsto\partial/\partial h_i$ of $A_2$. Then $\varphi_h$
is not a composition of automorphisms of $A_2$ and North and South elements (South elements under
\textup{(C1)}).
\end{theoremB}
So a counterexample to $JC_2$ would give an endomorphism of $A_2$ of a kind not known at present;
a classification of the endomorphisms of $A_2$ by the two families would be at least as strong as
$JC_2$ (Remark~\ref{rem:classification}). The proof uses one invariant of the shadow in
characteristic zero, the set of values over which it is not proper: for the two families it has
a component isomorphic to $\A^3$ (Lemmas~\ref{lem:Dprime}, \ref{lem:southcount}), for $\varphi_h$
such a component would give a component of the non-proper value set of a Keller map isomorphic to
a line (Theorem~\ref{thm:K}), which is excluded by a theorem of Nguyen Van Chau \cite{Ch99}; we
include a self-contained proof of the part we use (Appendix~\ref{app:L4}).

\begin{theoremC}[One leaf: classical $\Leftrightarrow$ quantum; Theorem~\ref{thm:G2}]
Let $g\in K[s]$, $g(0)=0$, and fix data $(z_0,\lambda_0,\vartheta,p_0,q_0,k_1)$. The following are
equivalent: (1) the classical formulas extend to a polynomial map $\A^4\to\A^4$ with constant
Poisson brackets; (2) the quantum formulas extend to an endomorphism of $A_2$; (3) conditions
(i)--(iii) of \cite[Theorem~7.6]{M1} hold.
\end{theoremC}
The implication (3)$\Rightarrow$(2) is \cite[Theorem~7.6]{M1}; what is new is the necessity of
(i)--(iii) on both sides. Within the North family there is no quantum condition beyond the
existence of the classical map.

\begin{theoremD}[Graph lifts; Corollaries~\ref{cor:northlift}, \ref{cor:southlift}]
In the sense of Kanel-Belov--Fedorov \cite{KBF}: \textup{(a)} for a North element $N$ in the
normalization of \cite[Theorem~7.6]{M1}, the bimodule $A_2^N$ is a left-free multiplicity-one lift
of the graph $\Gamma_{\Phi_N}\subset T^*\A^4$; \textup{(b)} for a South element under \textup{(C1)} with data over
a number field, $A_2^{\widehat\Phi}$ is a left-free multiplicity-one lift of $\Gamma_{\Phi_S}$.
\end{theoremD}
Kanel-Belov and Fedorov disproved Kontsevich's conjecture \cite{Kon} on lifts of Lagrangian
subvarieties: the graph of Long's map has no multiplicity-one lift \cite[Theorem~1.4(i)]{KBF}. At
the end of \cite[\S1.3]{KBF} they ask which additional conditions on a Lagrangian embedding ensure
that a lift exists. Theorem~D gives graphs $\Gamma_\Phi\cong\A^4$ of non-injective maps (non-injective because their degrees $2d$ and $n(n+2)$ are $>1$ \cite[Theorem~1.3]{M4}) that do
lift. For these graphs, the lifting question is equivalent to the shadow question
(Proposition~\ref{prop:shadowlift}).

\begin{theoremE}[Moduli of North elements; Theorem~\ref{thm:moduli},
Corollary~\ref{cor:d2moduli}]
Over $\overline K$, every North element of degree $d$ with $g'(0)\ne0$ and non-degenerate data
(Definition~\ref{def:nondeg}) is equivalent, under composition with automorphisms of $A_2$ on both
sides, to one with data in a rational variety $M_d^\circ/\mathbb G_m$ of dimension $d-1$. For
$d\ge3$ and $g$ with simple roots, two such North elements are equivalent only if their
data are related by explicit affine substitutions, and the map from $M_d^\circ/\mathbb G_m$ to
equivalence classes is finite-to-one over the locus where $g$ has simple roots. For $d=2$ the same
holds for classes containing an element satisfying Hypothesis~\ref{hyp:Dprime2} (the map $D'\to H$
has degree $2$), which we checked for the class $t=0$; on such classes $I(t)$ is an invariant, and of
the three examples of degree $2$ in \cite[\S7.4]{M1} the one with $t=0$ is inequivalent to the other
two.
\end{theoremE}

\begin{theoremF}[Coprime orders; Theorem~\ref{thm:T}, Corollary~\ref{cor:nolift}]
Let $F$ be the function field of a curve over a field $K_0$ of characteristic zero, $D$ a
nonzero $K_0$-derivation of $F$, and $n,m\ge2$ coprime. There are no $P,Q\in F[D]$ of orders
$n,m$ with $[P,Q]\in K_0^\times$. Consequently, assuming the analogue of \cite[(49)]{KBF} in Proposition~\ref{prop:reduction}
(not written out here), if $\Phi$ has a component depending on positions only, with the bracket conditions of
Proposition~\ref{prop:reduction}, and the reduced fibre pair has coprime orders $(n,m)$, $n,m\ge2$, then $\Gamma_\Phi$ has no multiplicity-one lift.
\end{theoremF}
For $(n,m)=(2,3)$ this is \cite[Lemma~6.1]{KBF}. Our proof is different (isomonodromy and a Newton
polygon at $t=\infty$) and uses standard results on canonical solutions in sectors, which we cite
and do not reprove. For $n=2$ the statement essentially follows from results of Shimomura
\cite{Sh1,Sh2}; for $n\ge3$ we did not find it stated in the literature.

\subsection{The leaf criterion}
The classical North maps belong to a family $\cC_{k,d}$ of maps built from a fold pair whose
generating phase has $k-1$ leaves (Section~\ref{sec:coprime}); North is $k=2$, and Long's map is
built on the pair with $(k,d)=(3,1)$ (we do not claim that it lies in $\cC_{3,1}$). Theorems~C, D
and F give: $k=2$ (one leaf) lifts, for every admissible datum; $d=1$ with $k\ge3$ does not lift
(with the status of Theorem~F). We have not shown in this paper that $\cC_{k,d}$ is non-empty for
$k\ge3$. We conjecture that $\Gamma_\Phi$ lifts if and only if $k=2$
(Conjecture~\ref{conj:leaf}). For $(k,d)=(3,2)$ we outline an argument for the non-existence of a
lift under five explicitly stated premises (Conjecture~\ref{thm:32}); it is not a complete proof.
The general case $k\ge3$, $d\ge2$ is open.

\subsection{What is new and what is not}
Not new: the endomorphism $\varphi_h$ and $DC_2\Rightarrow JC_2$ (\cite[\S1.2]{KBF}, \cite{Ts1,BKK07});
the restriction to the centre in characteristic $p$, its Poisson property and the use of
ultraproducts \cite{Ts1,BKK07}; the theorem on the non-proper value set of a Keller map
\cite{Ch99} (the proof in Appendix~\ref{app:L4} is included for completeness); the definition of
lifts and the case $(n,m)=(2,3)$ of Theorem~F \cite{KBF}; the sufficiency of (i)--(iii) in
Theorem~C \cite{M1}. Kiselev \cite{Ki3} has a one-parameter family of pairwise inequivalent
endomorphisms of index $4$, so a one-dimensional family of inequivalent examples for $d=2$ is not
new; his family is not of North type with constant data, and the relation to Theorem~E is open. As
far as we know, new: Theorems~A--F in the generality stated (with the status described below), and
Lemma~\ref{lem:Dprime}. A web
search including arXiv, Zenodo and Hexagon found none of the statements of Theorems~B and D;
such a search cannot be complete.

\subsection{Status}
The proofs in this paper are written by hand except for the points listed below; nothing is
formalized. The arguments were developed with the assistance of an AI system (Claude, Anthropic)
and were checked by independent AI readers; no human expert has read them. A full reading of the
present version, section by section, by four independent AI readers found errors that are
corrected in this version (among them: the surjectivity statement of Theorem~E without the
condition $g'(0)\ne0$, the accounting of a logarithmic term in the South shadow, and the degrees in
Lemma~\ref{lem:fibre} for $d\ge2$). Sections~\ref{sec:prelim}--\ref{sec:proofs} and
Appendix~\ref{app:L4} come from an earlier draft that had several single-pass readings of this
kind, which found no fatal error; the corrections they required are incorporated. Each of the
following was read once, independently: Theorem~\ref{thm:G2}; Theorem~\ref{thm:north4};
Theorem~\ref{thm:southexact} and Corollary~\ref{cor:southlift}; Theorem~\ref{thm:moduli} and
Corollary~\ref{cor:d2moduli}; Theorem~\ref{thm:T}; the argument for Conjecture~\ref{thm:32}. The
following are not proved here and are stated as such where they are used: the analytic input of
Theorem~\ref{thm:T}, step (a) (cited); the analogue of \cite[(49)]{KBF} in
Proposition~\ref{prop:reduction}; Hypothesis~\ref{hyp:Dprime2} for $d=2$ (checked for the class
$t=0$); the description of the non-properness set in the proof of Theorem~\ref{thm:moduli} is
proved, but its use for $d=2$ needs Hypothesis~\ref{hyp:Dprime2}; for Conjecture~\ref{thm:32},
the premises (P1)--(P5) and the computations of its outline, which are not reproduced here. In
Step~2 of the proof of Theorem~\ref{thm:north4} the case of a general negative part of $c$ is only
sketched. Two
scalar identities in Steps 3 and 4 of the proof of Theorem~\ref{thm:southexact} are verified by a
direct expansion, which we checked by symbolic computation with all functions arbitrary. The results
depend on \cite{M1,M3,M4}, whose proofs are also written proofs.

\subsection*{Conventions}
$A_2$ is generated by $x_1,x_2,\partial_1,\partial_2$ with $[\partial_i,x_j]=\delta_{ij}$. For
symbols we use the Poisson bracket with $\{\eta_i,x_j\}=\delta_{ij}$ ($\eta_i$ the symbol of
$\partial_i$), so that commutators correspond to brackets; on the centre in characteristic $p$
the corresponding bracket is $\{\ ,\ \}'$ of Section~\ref{sec:L1}, with $\{\Xi_i,X_j\}'=\delta_{ij}$.
For a polynomial $u$ with coefficients in a ring of characteristic $p$, $\tw u$ is $u$ with its
coefficients raised to the $p$-th power, written in the central variables (the coefficientwise
Frobenius twist, denoted $f^{[\ell]}$ in \cite{KBF}); for a map $\Phi$ over a finitely generated
ring and a closed point $s$, $\Phi_s^{(1)}$ denotes the Frobenius twist of its reduction in this
sense. For a derivation $D$ in characteristic $p$, $D^{[p]}$ is its restricted $p$-th power.

\section{Preliminaries}\label{sec:prelim}

\subsection{The non-proper value set}\label{sec:J}
Let $k$ be an algebraically closed field of characteristic zero and $F\colon X\to Y$ a dominant
quasi-finite morphism of irreducible affine varieties over $k$. $J(F)$ denotes the set of
$y\in Y$ such that $F^{-1}(U)\to U$ is not finite for every open neighbourhood $U$ of $y$; it is
enough to consider principal open sets $U=\{u\ne0\}$, $u\in\mathcal O(Y)$. The set $J(F)$ is
closed, and $J(F)\ne Y$ because a dominant quasi-finite morphism is finite over a non-empty open
set. For a plane map $h$ we write $S_h=J(h)$. We use:
\begin{itemize}
\item[(J1)] If $\alpha$, $\beta$ are automorphisms of $Y$, $X$, then
$J(\alpha\circ F\circ\beta)=\alpha(J(F))$.
\item[(J2)] $J(F\times\mathrm{id}_Z)=J(F)\times Z$ for an affine variety $Z$.
\item[(J3)] Let $X$, $Y$ be normal and $F$ \'etale, of degree $e=[k(X):k(Y)]$. Then every fibre
of $F$ has at most $e$ points, and the fibre over $y$ has exactly $e$ points if and only if
$y\notin J(F)$.
\item[(J4)] If $G\colon W\to X$ is a dominant quasi-finite morphism of irreducible affine
varieties, then $J(F)\subset J(F\circ G)$.
\item[(J5)] Let $O\supset k$ be a valuation ring with field of fractions $L$ and residue field
$k$. Let $P\in X(L)$ be a point with $F(P)\in Y(O)$, and let $y_0\in Y(k)$ be the reduction of
$F(P)$. If $P\notin X(O)$, that is, if some regular function on $X$ takes at $P$ a value outside
$O$, then $y_0\in J(F)$.
\end{itemize}
\begin{proof}
(J1) is clear. (J2): if $F$ is finite over $U$, then $F\times\mathrm{id}$ is finite over
$U\times Z$; conversely, if $F\times\mathrm{id}$ is finite over a neighbourhood of $(y,z)$, its
restriction to $X\times\{z\}$ is finite over a neighbourhood of $y$.

(J3) By Zariski's main theorem $F$ is the composition of an open immersion $X\to\overline X$ and
a finite morphism $\overline F\colon\overline X\to Y$, where $\overline X$ is the normalization
of $Y$ in $k(X)$. We claim $J(F)=\overline F(\overline X\setminus X)$. The set
$\overline F(\overline X\setminus X)$ is closed, because $\overline X\setminus X$ is closed and
$\overline F$ is finite. If $y\notin\overline F(\overline X\setminus X)$, let $U$ be a principal
open neighbourhood of $y$ which does not meet this set; then
$F^{-1}(U)=\overline F^{-1}(U)$ is finite over $U$, so $y\notin J(F)$. Conversely, if $F$ is
finite over an open set $U\ni y$, then $F^{-1}(U)$ is open in $\overline F^{-1}(U)$, and it is
closed in it, being finite, hence proper, over $U$; it is non-empty because $F$ is dominant,
and $\overline F^{-1}(U)$ is irreducible, being open in $\overline X$. So
$F^{-1}(U)=\overline F^{-1}(U)$, that is, $\overline F^{-1}(U)\subset X$, and
$y\notin\overline F(\overline X\setminus X)$. This proves the claim. Let $y\in Y$ and let $O^h$ be the henselization of
the local ring of $Y$ at $y$, a normal domain. Then $\overline X\times_Y\operatorname{Spec}O^h$
is the disjoint union of the spectra of local rings $B_x$, one for each point $x$ of
$\overline F^{-1}(y)$; each $B_x$ is a normal local domain, finite and torsion-free over $O^h$,
of some rank $r_x\ge1$, and $\sum_xr_x=e$. If $x\in X$, then $F$ is \'etale at $x$ and the
residue field is $k$, so $B_x=O^h$ and $r_x=1$. Hence $\#F^{-1}(y)\le e$, with equality if and
only if $\overline F^{-1}(y)\subset X$.

(J4) Suppose $F\circ G$ is finite over $U=\{u\ne0\}$. As $G$ is dominant,
$\mathcal O(X)_u\subset\mathcal O(W)_u$, and $\mathcal O(W)_u$ is a finite module over the
noetherian ring $\mathcal O(Y)_u$; hence so is $\mathcal O(X)_u$, and $F$ is finite over $U$.

(J5) Suppose $F$ is finite over $U=\{u\ne0\}$ with $u(y_0)\ne0$. Then $u(F(P))$ is a unit of
$O$, so evaluation at $P$ is a homomorphism $\mathcal O(X)_u\to L$ which maps
$\mathcal O(Y)_u$ into $O$. Every element of $\mathcal O(X)_u$ is integral over
$\mathcal O(Y)_u$, so its value at $P$ is integral over $O$, hence lies in $O$.
\end{proof}

\subsection{Reduction modulo $p$ and the centre}\label{sec:L1}
Let $B$ be a commutative ring in which $p=0$. In $A_n(B)$ the elements $X_i=x_i^p$,
$\Xi_i=\partial_i^p$ are central, $A_n(B)$ is a free module over $B[X,\Xi]$ with basis the
monomials $x^a\partial^b$, $0\le a_i,b_i<p$, and the centre is $B[X,\Xi]$. Let $\widetilde B$ be
a ring which is flat over $\mathbb Z/p^2$, with $\widetilde B/p\widetilde B=B$. For central
elements $a,b$ of $A_n(B)$ choose lifts $\tilde a,\tilde b\in A_n(\widetilde B)$; then
$[\tilde a,\tilde b]\in pA_n(\widetilde B)$, and by flatness multiplication by $p$ is a bijection
$A_n(B)\to pA_n(\widetilde B)$. Define $\{a,b\}\in A_n(B)$ by $p\cdot\{a,b\}=[\tilde a,\tilde b]$.
It does not depend on the lifts, it is central, and it is a Poisson bracket on $B[X,\Xi]$
\cite{BKK07}. If $a,b\in A_n(\widetilde B)$ have a commutator $[a,b]=c\in\widetilde B$,
\emph{and if the $p$-th powers $\bar a^{\,p}$, $\bar b^{\,p}$ of their reductions are central in
$A_n(B)$}, then
\begin{equation}\label{eq:pbracket}
  \{\bar a^{\,p},\bar b^{\,p}\}=-\bar c^{\,p},
\end{equation}
because $a^p$, $b^p$ are lifts of $\bar a^{\,p}$, $\bar b^{\,p}$, and
$[a^p,b^p]=\sum_{k=1}^{p}k!\binom pk^2c^k\,b^{p-k}a^{p-k}$ in the ring generated by $a,b$
over $\mathbb Z[c]$, and modulo $p^2$ only the term $k=p$ remains, with $p!\equiv-p$. The
hypothesis of centrality is needed for the left side of \eqref{eq:pbracket} to be defined, and
it does not follow from $[a,b]=c$: for $a=\partial_1+x_2\partial_2$ and $b=x_1$ in
$A_2(\widetilde B)$ we have $[a,b]=1$, but
$\bar a^{\,p}=\partial_1^p+(x_2\partial_2)^p=\Xi_1+X_2\Xi_2+x_2\partial_2$ is not central
(in characteristic $p$, $x^p\partial^p=\prod_{i=0}^{p-1}(x\partial-i)=(x\partial)^p-x\partial$).
In Sections~\ref{sec:prelim}--\ref{sec:proofs} \eqref{eq:pbracket} is applied in three
situations, in each of which the centrality is known: to the generators $x_j$, $\partial_i$; to
the images of the generators under an endomorphism (Lemma~\ref{lem:L1ring} below); and to the
pair $P$, $Q$ of Section~\ref{sec:northshadow} (Lemma~\ref{lem:central}). (The per-prime
arguments of Sections~\ref{sec:southexact} and \ref{sec:fourth} use the same bracket for further
elements whose $p$-th powers are shown to be central there.) In
particular $\{\Xi_i,X_j\}=-\delta_{ij}$, and the other brackets of the coordinates vanish: up to
the sign, $(X,\Xi)$ are Darboux coordinates. \textbf{We write $\{\ ,\ \}'=-\{\ ,\ \}$}, so that
$\{\bar a^{\,p},\bar b^{\,p}\}'=\overline{[a,b]}^{\,p}$ in the situation of
\eqref{eq:pbracket}; this is the bracket for which a commutator in the Weyl algebra corresponds
to the bracket of the symbols.

The following statement is called (L1) below. For a field $B$ it is due to Tsuchimoto \cite{Ts1}
and Belov-Kanel and Kontsevich \cite{BKK07}. We need it for the rings $B=R_0/pR_0$ of
Section~\ref{sec:shadow}, which need not be reduced, and therefore include a proof over an
arbitrary commutative ring. For a perfect field $k$ of characteristic $p$, Lauritzen and Thomsen
\cite{LT} show that the map induced on the centre by an endomorphism of $A_n(k)$ preserves the
bracket if and only if the endomorphism lifts to the Witt vectors of length two, and that this
can fail; in Lemma~\ref{lem:L1} below a lift modulo $p^2$ is part of the hypothesis.

\begin{lemma}[(L1)]\label{lem:L1ring}
Let $B$ be a commutative ring in which $p=0$, and $\psi$ an endomorphism of the $B$-algebra
$A_n(B)$. Then $\psi$ maps the centre $B[X,\Xi]$ of $A_n(B)$ into itself.
\end{lemma}
\begin{proof}
\emph{(a) Fibres.} Let $\kappa$ be an algebraically closed field of characteristic $p$ and
$a,b\in\kappa^n$. The algebra $M_{a,b}=A_n(\kappa)/(X_i-a_i,\ \Xi_i-b_i)_{i\le n}$ is isomorphic
to the algebra of $p^n\times p^n$ matrices over $\kappa$. Indeed, it has dimension $p^{2n}$,
because $A_n(\kappa)$ is free over $\kappa[X,\Xi]$ on the $p^{2n}$ monomials $x^\alpha\partial^\beta$
with $\alpha_i,\beta_i<p$. The automorphism $x_i\mapsto x_i-a_i^{1/p}$,
$\partial_i\mapsto\partial_i-b_i^{1/p}$ of $A_n(\kappa)$ maps $X_i$ to $X_i-a_i$ and $\Xi_i$ to
$\Xi_i-b_i$, so $M_{a,b}\cong M_{0,0}$. The algebra $M_{0,0}$ acts on
$V_0=\kappa[x_1,\dots,x_n]/(x_1^p,\dots,x_n^p)$, of dimension $p^n$, with $x_i$ acting by
multiplication and $\partial_i$ by $\partial/\partial x_i$ (which preserves the ideal
$(x_1^p,\dots,x_n^p)$, and whose $p$-th power is zero). This module is simple: if $v\ne0$ and
$c\,x^\alpha$ is a term of $v$ of maximal total degree, then $\partial^\alpha v=c\,\alpha!\ne0$
is a constant, and $1$ generates $V_0$. By Burnside's theorem $M_{0,0}\to\operatorname{End}_\kappa(V_0)$
is surjective, hence bijective, the dimensions being equal.

\emph{(b) Modules of dimension $p^n$.} Let $\kappa$ be as in (a) and let $V$ be an
$A_n(\kappa)$-module with $\dim_\kappa V=p^n$. Then the image of $A_n(\kappa)$ in
$\operatorname{End}_\kappa(V)$ is $\operatorname{End}_\kappa(V)$. Indeed, let $V'\ne0$ be a
simple submodule. By Schur's lemma the central elements $X_i$, $\Xi_i$ act on $V'$ as scalars
$a_i$, $b_i$, so $V'$ is a non-zero module over $M_{a,b}$, a matrix algebra of size $p^n$;
hence $\dim V'\ge p^n$, $V'=V$, and the homomorphism $M_{a,b}\to\operatorname{End}_\kappa(V)$,
which is injective because $M_{a,b}$ is simple, is bijective by dimensions.

\emph{(c) The subring generated by the centre and the image.} Let $A=A_n(B)$, $C=B[X,\Xi]$,
and let $S\subset A$ be the $C$-submodule generated by $\psi(A)$; it is a subring, and it is
the $C$-subalgebra generated by the elements $\psi(x_i)$, $\psi(\partial_i)$. We show $S=A$.
Let $\mathfrak n$ be a maximal ideal of $C$, and $\kappa$ an algebraic closure of
$C/\mathfrak n$. Let $a_i,b_i\in\kappa$ be the images of $X_i,\Xi_i$. Then
$A\otimes_C\kappa=A_n(\kappa)\otimes_{\kappa[X,\Xi]}\kappa=M_{a,b}$, which by (a) we identify
with $\operatorname{End}_\kappa(V)$, $\dim V=p^n$. The images $u_i$, $v_i$ of $\psi(x_i)$,
$\psi(\partial_i)$ in $\operatorname{End}_\kappa(V)$ satisfy the relations of the generators of
$A_n$, because $\psi$ is a homomorphism; so they make $V$ into an $A_n(\kappa)$-module (in
general not the one given by the identification), and by (b) the $\kappa$-algebra generated by
the $u_i,v_i$ is $\operatorname{End}_\kappa(V)$. This $\kappa$-algebra is contained in the image
of $S\otimes_C\kappa\to A\otimes_C\kappa$. Hence this map is surjective, and
$(A/S)\otimes_C\kappa=0$; as $\kappa$ is a field extension of $C/\mathfrak n$, also
$(A/S)\otimes_CC/\mathfrak n=0$. The $C$-module $A/S$ is finitely generated ($A$ is), so by
Nakayama's lemma its localization at $\mathfrak n$ is zero. This holds for every maximal ideal
$\mathfrak n$; so $A/S=0$.

\emph{(d) Conclusion.} The element $\psi(X_j)=\psi(x_j)^p$ commutes with $\psi(A)$, because
$X_j$ is central in $A$, and it commutes with $C$. So it commutes with $S=A$, and lies in the
centre $C$. The same holds for $\psi(\Xi_j)$, and $\psi$ is a ring homomorphism which is the
identity on $B$; so $\psi(C)\subset C$.
\end{proof}

\begin{lemma}\label{lem:L1}
Let $B$ be a commutative ring in which $p=0$, $\widetilde B$ as above, and $\psi$ an
endomorphism of the
$\widetilde B$-algebra $A_n(\widetilde B)$, with reduction $\bar\psi$. Then $\bar\psi$ maps
$B[X,\Xi]$ into itself and preserves the bracket. The polynomials $\bar\psi(x_i)^p$,
$\bar\psi(\partial_i)^p\in B[X,\Xi]$ have degree at most $\deg\psi(x_i)$, $\deg\psi(\partial_i)$
(total degrees in $x,\partial$, resp. in $X,\Xi$). These statements are compatible with every
homomorphism $B\to\F$ to a field.
\end{lemma}
\begin{proof}
The first statement is Lemma~\ref{lem:L1ring} for $\bar\psi$; no hypothesis on $B$ (such as
reducedness) is needed. For central $a,b$ with lifts $\tilde a,\tilde b$, the
elements $\psi(\tilde a)$, $\psi(\tilde b)$ are lifts of the central elements $\bar\psi(a)$,
$\bar\psi(b)$, and $[\psi(\tilde a),\psi(\tilde b)]=\psi([\tilde a,\tilde b])
=p\cdot\psi(\widetilde{\{a,b\}})$; hence $\{\bar\psi(a),\bar\psi(b)\}=\bar\psi(\{a,b\})$. For
the degrees: a polynomial of degree $D$ in $(X,\Xi)$ has degree $pD$ as an element of $A_n(B)$,
because the monomials $x^a\partial^b$ are a basis.
\end{proof}

For a polynomial (or a tuple of polynomials, or a matrix) $u$ with coefficients in a commutative
ring $B$ with $p=0$ we write $\tw u$ for the polynomial obtained by applying the Frobenius
endomorphism $b\mapsto b^p$ of $B$ to the coefficients; thus $u(t)^p=\tw u(t^p)$ in a commutative
$B$-algebra.

\subsection{Shadows}\label{sec:shadow}
Let $\varphi$ be an endomorphism of $A_2(K)$. Let $R_0\subset K$ be a finitely generated subring
(a finitely generated torsion-free $\mathbb Z$-algebra) which contains the coefficients of
$\varphi(x_i)$, $\varphi(\partial_i)$, all other data under consideration, and the inverses that
occur (for an automorphism: also the coefficients of the inverse). For every prime $p$ the ring
$\widetilde B=R_0/p^2R_0$ is flat over $\mathbb Z/p^2$, because $R_0$ is torsion-free, hence
flat over $\mathbb Z$. So Lemma~\ref{lem:L1} applies to $B=R_0/pR_0$ and the reduction of
$\varphi$. The ring $R_0/pR_0$ need not be reduced; this is not needed, because
Lemma~\ref{lem:L1ring} holds over every commutative ring of characteristic $p$.

For a maximal ideal $\fm$ of $R_0$ the residue field $\F_\fm=R_0/\fm$ is finite, of
characteristic $p=p(\fm)$. Let $\varphi_\fm$ be the reduction of $\varphi$, an endomorphism of
$A_2(\F_\fm)$, and
\[
  \Phi_\fm\colon\A^4\to\A^4\quad\text{over }\F_\fm,\qquad
  \Phi_\fm^*(X_i)=\varphi_\fm(x_i)^p,\quad\Phi_\fm^*(\Xi_i)=\varphi_\fm(\partial_i)^p .
\]
By Lemma~\ref{lem:L1} this is a Poisson map for the bracket $\{\ ,\ \}'$ (the base change of
the bracket defined through $R_0/p^2R_0$, for which $\{\Xi_i,X_j\}'=\delta_{ij}$), and the
degrees of its components are bounded independently of $\fm$. Moreover
$\Phi_{\varphi\circ\varphi'}=\Phi_{\varphi'}\circ\Phi_{\varphi}$ at each $\fm$, because
$(\varphi\varphi')(x_i)^p=\varphi\bigl(\varphi'(x_i)^p\bigr)$; and if $\varphi$ is an
automorphism (with inverse over $R_0$), then $\Phi_\fm$ is an automorphism, with inverse
$\Phi_{\varphi^{-1},\fm}$.

The ring $R_0$ is a Jacobson ring, so for $0\ne r\in R_0$ the set of maximal ideals not
containing $r$ is a dense open subset of the maximal spectrum $\operatorname{Max}(R_0)$. The
dense open subsets of $\operatorname{Max}(R_0)$ are closed under finite intersections; let $\cU$
be an ultrafilter on $\operatorname{Max}(R_0)$ which contains all of them. Let
\[
  K^*=\prod_{\fm}\overline{\F}_\fm\Big/\cU
\]
be the ultraproduct of the \emph{algebraic closures} of the residue fields. Then $K^*$ is an
algebraically closed field; it has characteristic zero, because for every prime $p$ the set of
$\fm$ with $p\notin\fm$ belongs to $\cU$. The map $r\mapsto(r\bmod\fm)_\fm$ is an injective
homomorphism $R_0\to K^*$ and extends to an embedding
\[
  \iota\colon\Frac(R_0)\to K^* .
\]
Let $\Sigma\colon K^*\to K^*$ be the ultraproduct of the maps $a\mapsto a^{p(\fm)}$ of
$\overline\F_\fm$; it is a field endomorphism of $K^*$ (we shall not need that it is
surjective). Put
\[
  \iota'=\Sigma\circ\iota\colon\Frac(R_0)\to K^* ,
\]
and for a polynomial, a tuple of polynomials or a polynomial map $u$ over $\Frac(R_0)$ write
$\ip u$ for the object over $K^*$ obtained by applying $\iota'$ to the coefficients. Polynomial
identities of bounded degree which hold for $\cU$-almost all $\fm$ hold over $K^*$. A condition
on $\fm$ of the form ``$p(\fm)$ does not divide a fixed non-zero integer $M$'' holds for
$\cU$-almost all $\fm$; all conditions on the residue characteristic below are of this form.

\begin{definition}\label{def:shadow}
A \emph{shadow} of $\varphi$ is the polynomial map $\Phi\colon\A^4\to\A^4$ over $K^*$ whose
components are the ultraproducts of the components of $\Phi_\fm$, for a choice of
$(R_0,\cU)$ as above. We equip $\A^4$ over $K^*$ with the bracket $\{\ ,\ \}'$, for which
$\{\Xi_i,X_j\}'=\delta_{ij}$.
\end{definition}

A shadow is a Poisson map; its Jacobian determinant is therefore a non-zero constant, and it is
\'etale, quasi-finite and dominant. Shadows are compatible with composition (for a common choice
of $(R_0,\cU)$, with the order reversed as above), and a shadow of an automorphism is an
automorphism.

\begin{lemma}[Twist lemma]\label{lem:twist}
\textup{(a)} Let $u$ be a polynomial with coefficients in $R_0$, and $u_\fm$ its reduction
modulo $\fm$. The ultraproduct of the polynomials $\tw{(u_\fm)}$ is $\ip u$. Consequently, if
the components of $\Phi_\fm$ are, for $\cU$-almost all $\fm$, the twists $\tw{(u_\fm)}$ of the
reductions of fixed polynomials $u$ over $R_0$, then the shadow is the base change $\ip u$ of
$u$ along $\iota'$.

\textup{(b)} Let $k\subset k'$ be an extension of fields of characteristic zero (for instance
$\iota'\colon\Frac(R_0)\to K^*$, or $\Frac(R_0)\subset K$). A system of polynomial equations and
inequations with rational coefficients which is satisfied by a tuple of elements of $k$ is
satisfied by the same tuple in $k'$. A polynomial map $h$ of $\A^2$ over $k$ with $\det dh=1$ is
an automorphism over $k$ if and only if it is an automorphism over $k'$.
\end{lemma}
\begin{proof}
(a) The coefficients of $\tw{(u_\fm)}$ are the $p(\fm)$-th powers of the residues of the
coefficients of $u$, and their classes in $K^*$ are the images of these coefficients under
$\Sigma\circ\iota$.

(b) The first statement is clear. For the second, $h$ is an automorphism over $k'$ if and only
if $x_1,x_2\in k'[h_1,h_2]$. If so, $x_i$ is a $k'$-linear combination of the finitely many
monomials $h_1^ah_2^b$ with $a+b\le D$, for some $D$. This is a system of linear equations with
coefficients in $k$; if it has a solution in $k'$, it has a solution in $k$. So
$x_1,x_2\in k[h_1,h_2]$, and $h$ is an automorphism over $k$. The converse is clear.
\end{proof}

\begin{remark}
A shadow depends on the choice of $(R_0,\cU)$. Theorem~\ref{thm:K} and
Proposition~\ref{prop:intro4} hold for every choice.
\end{remark}

\subsection{Two results on curves}\label{sec:curves}
\begin{itemize}
\item[(L3)] (Lemma~\ref{lem:L3} below) If $\Gamma$ is an irreducible affine curve over an
algebraically closed field $k$ and $\Gamma\times\A^2\cong\A^3$, then $\Gamma\cong\A^1$.
\item[(L4$'$)] (Corollary~\ref{cor:L4}) Let $k$ be an algebraically closed field of
characteristic zero and $f\colon\A^2\to\A^2$ a polynomial map over $k$ whose Jacobian
determinant is a non-zero constant. Then no irreducible component of the non-proper value set
of $f$ is isomorphic to $\A^1$.
\end{itemize}
Over $\C$, a stronger result was published earlier by Nguyen Van Chau
\cite{Ch99} (we have not checked the numbering of the statement there): every irreducible component of the non-proper value set of a
polynomial map of $\C^2$ with non-zero constant Jacobian is a singular curve. We include in
Appendix~\ref{app:L4} a self-contained proof of the weaker statement (L4$'$), which is all we
need, because we could not follow some steps of the published argument; the proof in the
appendix is algebraic and works over every algebraically closed field of characteristic zero,
so that no identification of $K^*$ with $\C$ is needed. Related statements are
\cite[Theorem~4]{Ch08}, \cite[Remarque~4.8]{BCM} and \cite{Ch07}.

\begin{lemma}[(L3)]\label{lem:L3}
Let $k$ be an algebraically closed field and $\Gamma$ an irreducible affine curve over $k$ such
that $\Gamma\times\A^2$ is isomorphic to $\A^3$ as a variety over $k$. Then $\Gamma\cong\A^1$.
\end{lemma}
This is a special case of the cancellation theorem for curves; see Abhyankar, Eakin and Heinzer
\cite{AEH}; we do not use that paper, and give a direct proof of exactly this case.
\begin{proof}
Let $A=\mathcal O(\Gamma)$, a domain of dimension one, finitely generated over $k$. By
hypothesis there is an isomorphism of $k$-algebras $A[s,t]\cong k[x,y,z]$; we identify the two
rings, so that $A\subset k[x,y,z]=A[s,t]$.

\emph{$A$ is normal.} Let $c\in\Frac(A)$ be integral over $A$. The ring $A[s,t]=k[x,y,z]$ is
normal, so $c\in A[s,t]$. Write $c=a/b$ with $a,b\in A$ and $c=\sum c_{ij}s^it^j$ with
$c_{ij}\in A$; comparing the coefficients of $s^0t^0$ in $a=b\,c$ gives $a=b\,c_{00}$, so
$c=c_{00}\in A$. Hence $\Gamma$ is a normal, that is, non-singular, curve.

\emph{The units of $A$ are the constants:} $A^\times\subset k[x,y,z]^\times=k^\times$.

\emph{$\Gamma$ is rational.} The projection $\pi\colon\A^3\cong\Gamma\times\A^2\to\Gamma$ is
surjective. Choose two points of $\A^3(k)$ with different images in $\Gamma$, and let
$\lambda\colon\A^1\to\A^3$ be a parametrization of the line through them. Then
$\pi\circ\lambda\colon\A^1\to\Gamma$ is not constant, hence dominant, and gives an embedding of
$k(\Gamma)$ into $k(t)$ over $k$. By L\"uroth's theorem $k(\Gamma)=k(u)$ for some $u$.

\emph{Conclusion.} A non-singular irreducible curve with function field $k(u)$ is isomorphic
to an open subset of $\mathbb P^1$; so $\Gamma\cong\mathbb P^1\setminus\{c_1,\dots,c_r\}$, and
$r\ge1$ because $\Gamma$ is affine. If $r\ge2$, choose the coordinate $u$ of $\mathbb P^1$ with
$u(c_1)=\infty$ and $u(c_2)=0$; then $u$ is a non-constant unit of $\mathcal O(\Gamma)$, which
is impossible. So $r=1$ and $\Gamma\cong\A^1$.
\end{proof}

\section{The shadow of North elements}\label{sec:northshadow}

\subsection{The pair in one variable, in universal form}\label{sec:universal}
We recall the notation of \cite{M1}. Fix $d\ge1$ and let
\[
  N_d=2\prod_{k=1}^{d}(2k+1),\qquad
  \Lambda_d=\mathbb Z[1/N_d][g_1,\dots,g_d],\qquad g=\sum_{j=1}^dg_js^j\in\Lambda_d[s],
\]
with indeterminates $g_1,\dots,g_d$. A prime $p$ is invertible in $\mathbb Z[1/N_d]$ exactly
when $p\le2d+1$; so the condition $p>2d+1$ below means $p\nmid N_d$. Let $A_\hbar$ be the algebra
over $\Lambda_d[\hbar]$ generated by $z^{\pm1}$ and $\partial$ with $[\partial,z]=\hbar$, and put
\[
  W=z^{-1}g(\partial),\qquad P=W^2+\partial+\frac{\hbar}{2z},\qquad
  Q=z+\sum_{j=0}^{d-1}h_j(\partial)\,W\,P^j,
\]
where $\sum_jh_j(s)\lambda^j=2\int_0^1g'\bigl(\lambda+t^2(s-\lambda)\bigr)\,dt$ \cite{M1}; the
coefficients of the $h_j$ lie in $\Lambda_d$ (the denominators are $2k+1$, $k\le d-1$). Then
$[P,Q]=\hbar$. The classical pair is, in $\Lambda_d[z^{\pm1},\xi]$,
\[
  p=\xi+w^2,\qquad q=z+2\int_0^wg'(p-x^2)\,dx,\qquad w=g(\xi)/z ,
\]
with $\{p,q\}=1$ \cite[Section~5]{M1}. When the dependence on $g$ matters we write
$p(z,\xi;g_1,\dots,g_d)$ and $q(z,\xi;g_1,\dots,g_d)$. We use two results of \cite{M1}, in the
normalization with $\hbar$ (obtained, as in the proof of \cite[Corollary~7.3]{M1}, by replacing
$z$, $g$, $\gamma$ by $z/\hbar$, $g/\hbar$, $\gamma/\hbar$):
\begin{itemize}
\item[(D)] \cite[Proposition~7.2]{M1} For all polynomials $g,\gamma$ of degree at most $d$:
$[\Gamma_\gamma,P]=\hbar\,(WW_\gamma+W_\gamma W)$, where $W_\gamma=z^{-1}\gamma(\partial)$ and
$\Gamma_\gamma=\sum_{k=0}^{\deg\gamma}\frac{2}{2k+1}\,\delta_P^{\,k}(W)\,\gamma^{[k]}(P)$, with
$\gamma^{[k]}=\gamma^{(k)}/k!$ and with the operator
$\delta_P(x)=\partial x-xP$ on $A_\hbar$. The right side is $\hbar$ times the derivative of $P$
with respect to $g$ in the direction $\gamma$. (\emph{Notation.} In \cite{M1} the operator
$\delta_P$ is written $\ad$; it is not a commutator. In the present paper $\ad$ is used only
for commutators: $\ad_a(x)=[a,x]=ax-xa$.)
\item[(E)] \cite[Corollary~7.3]{M1} Let $\varepsilon$ be the derivation with
$\varepsilon(\hbar)=\hbar$, $\varepsilon(\partial)=\partial$, $\varepsilon(z)=0$. Then
$\varepsilon(P)=P+\hbar^{-1}[\Gamma,P]$ and $\varepsilon(Q)=\hbar^{-1}[\Gamma,Q]$ for an explicit
element $\Gamma$ (of the same form as $\Gamma_\gamma$, with $\gamma=sg'-\frac12g$).
\end{itemize}
In \cite{M1} these are proved over a field of characteristic zero; they are identities between
elements of $A_\hbar[\hbar^{-1}]$ (for (D): with the coefficients of $\gamma$ as further
indeterminates) whose only denominators are $2$ and $2k+1$, $k\le d$. As $A_\hbar[\hbar^{-1}]$ is
a free $\Lambda_d[\hbar^{\pm1}]$-module, they hold over $\Lambda_d$, and therefore after every
base change $\Lambda_d\to B$; in particular for $B$ of characteristic $p>2d+1$, and with $g$
replaced by $tg$ for a further indeterminate $t$.

\subsection{The \texorpdfstring{$p$}{p}-th powers}
Let $p>2d+1$ be a prime and
\[
  \mathcal A=A_\hbar\otimes_{\mathbb Z}\F_p=\F_p[g_1,\dots,g_d,\hbar][z^{\pm1}]\langle\partial\rangle,
  \qquad F=\F_p(g_1,\dots,g_d).
\]
Put $Z=z^p$, $\Xi=\partial^p$; these are central, and $\mathcal A$ is a free module over
$\F_p[g,\hbar][Z^{\pm1},\Xi]$ with basis $z^a\partial^b$, $0\le a,b<p$. The ring $\mathcal A$ is a
domain; its division ring of fractions $E$ has centre $F_0=F(\hbar)(Z,\Xi)$ and dimension $p^2$
over $F_0$, and $\mathcal A\cap F_0=\F_p[g,\hbar][Z^{\pm1},\Xi]$. A subfield of $E$ containing
$F_0$ has degree $1$ or $p$ over $F_0$, and for $a\in E$ generating a subfield $F_0(a)$ of degree
$p$ the reduced norm is $\Nrd(a)=N_{F_0(a)/F_0}(a)$. The same holds with $F$ replaced by $F(t)$.

\begin{lemma}\label{lem:central}
$P^p$ and $Q^p$ lie in $\F_p[g,\hbar][Z^{\pm1},\Xi]$.
\end{lemma}
\begin{proof}
The subalgebra $F_0\langle P,Q\rangle$ of $E$ is a division algebra over $F_0$, and it is
noncommutative because $[P,Q]=\hbar\ne0$. Its dimension over $F_0$ divides $p^2$ and is not $1$;
a division algebra of prime dimension over a central subfield is commutative; so the dimension
is $p^2$ and $F_0\langle P,Q\rangle=E$. Write $\ad_P(x)=[P,x]$; in characteristic $p$,
$\ad_{P^p}=\ad_P^{\,p}$ (left and right multiplication by $P$ commute). Since
$\ad_P(Q)=\hbar$ is central, $\ad_P^{\,2}(Q)=0$, so
$[P^p,Q]=\ad_P^{\,p}(Q)=0$, and $P^p$ commutes with $P$. So $P^p\in F_0\cap\mathcal A$. The same
for $Q^p$.
\end{proof}

\begin{theorem}[Theorem P]\label{thm:P}
Let $p>2d+1$. In $\mathcal A$,
\[
  P^p=\Xi+Z^{-2}\Bigl(\sum_{j=1}^dg_j^p\,\Xi^j\Bigr)^2=\tw p(Z,\Xi)
  =p(Z,\Xi;g_1^p,\dots,g_d^p).
\]
\end{theorem}
\begin{proof}
\emph{Step 1.} Put $P_0=\partial+\frac{\hbar}{2z}$ and $V=W^2$, and let $t$ be an indeterminate.
Then $P(t):=P_0+t^2V$ is the operator $P$ for the polynomial $tg$, that is, the image of $P$
under the base change $g_j\mapsto tg_j$. By (D), applied to the polynomial $tg$ and the
direction $\gamma=g$,
\[
  \hbar\,\frac{d}{dt}P(t)=2\hbar tV=\hbar\bigl(W(t)W_g+W_gW(t)\bigr)=[\Gamma(t),P(t)]
\]
for an element $\Gamma(t)$ of $\mathcal A[t,\hbar^{-1}]$, where $W(t)=tW$ and $W_g=W$. By
Lemma~\ref{lem:central} over the field $F(t)$ (applied to $P(t)$ and the image $Q(t)$ of $Q$),
$P(t)^p$ is central. Hence
\[
  \hbar\,\frac{d}{dt}\bigl(P(t)^p\bigr)=\hbar\sum_{i=0}^{p-1}P(t)^i\,\frac{dP(t)}{dt}\,P(t)^{p-1-i}
  =[\Gamma(t),P(t)^p]=0 .
\]
So in $P(t)^p=\sum_mt^mc_m$ only exponents $m$ divisible by $p$ occur.

\emph{Step 2.} The coefficient $c_m$ is a sum of words with $m/2$ letters $V$; so $m$ is even,
$m\le2p$, and by Step~1 $m\in\{0,2p\}$. Setting $t=1$: $P^p=P_0^p+V^p$.

\emph{Step 3.} For $c\in\F_p$, Jacobson's formula gives
\[
  (\partial+c\hbar z^{-1})^p=\partial^p+c^p\hbar^pz^{-p}
  +c\hbar\cdot\hbar^{p-1}\Bigl(\frac{d}{dz}\Bigr)^{p-1}(z^{-1})
  =\partial^p+(c^p-c)\hbar^pz^{-p}=\partial^p,
\]
because $(p-1)!=-1$. With $c=\frac12$: $P_0^p=\Xi$.

\emph{Step 4.} By Steps 1--3, $V^p=P^p-P_0^p$ lies in $F_0$, and $(W^p)^2=V^p$. The field
$F_0(W^p)\subset E$ has degree $1$ or $p$ over $F_0$; as the square of $W^p$ lies in $F_0$ and
$p$ is odd, $W^p\in F_0$. Now $W\notin F_0$ (for instance $[W,z]\ne0$, as $0<d<p$), so $F_0(W)$
is a field of degree $p$ over $F_0$, the minimal polynomial of $W$ over $F_0$ is
$Y^p-W^p$, and
\[
  \Nrd(W)=N_{F_0(W)/F_0}(W)=(-1)^{p}\cdot(-W^p)=W^p .
\]
In the same way $\Nrd(z)=z^p=Z$, so $\Nrd(z^{-1})=Z^{-1}$. The element $g(\partial)$ lies in the
subfield $L=F_0(\partial)$ of $E$, which is purely inseparable of degree $p$ over $F_0$
($\partial^p=\Xi$); for $a\in L$ we have $a^p\in F_0$ and $N_{L/F_0}(a)=a^p$ (if $a\notin F_0$,
the minimal polynomial is $Y^p-a^p$; if $a\in F_0$, the norm is $a^p$). Since $L$ is
commutative of characteristic $p$,
\[
  \Nrd(g(\partial))=N_{L/F_0}(g(\partial))=g(\partial)^p=\sum_{j=1}^dg_j^p\,\Xi^j=\tw g(\Xi).
\]
No roots of $g$ are needed. By the multiplicativity of the reduced norm,
\[
  W^p=\Nrd(W)=\Nrd(z^{-1})\,\Nrd(g(\partial))=Z^{-1}\,\tw g(\Xi).
\]

\emph{Step 5.} Hence $V^p=Z^{-2}\tw g(\Xi)^2$ and $P^p=\Xi+Z^{-2}\tw g(\Xi)^2$ in $E$, hence in
$\mathcal A\subset E$.
\end{proof}

\begin{corollary}[Specialization]\label{cor:special}
Let $B$ be a commutative ring with $p=0$, $p>2d+1$, let $\bar g_1,\dots,\bar g_d,\bar\hbar\in B$,
and let $\bar P$ be the image of $P$ in $A_\hbar\otimes_{\Lambda_d[\hbar]}B$. Then
$\bar P^{\,p}=\Xi+Z^{-2}\bigl(\sum_j\bar g_j^{\,p}\,\Xi^j\bigr)^2$. In particular this holds for
$\bar\hbar=1$ in $A_1(B)[z^{-1}]$, and when $B$ is any field of characteristic $p$: the
coefficients of $g$ need not lie in $\F_p$, and they enter the formula through their $p$-th
powers. The same holds for Theorem~\ref{thm:Q} below.
\end{corollary}
\begin{proof}
Apply the homomorphism $\F_p[g_1,\dots,g_d,\hbar]\to B$ to the identity of
Theorem~\ref{thm:P}, which is an identity in $\mathcal A$.
\end{proof}

\begin{remark}\label{rem:Pchecks}
(1) Exact computations with $g\in\F_p[s]$, $\hbar=1$: $P^p$ and $Q^p$ were compared with
$\tw p=p$, $\tw q=q$ for $d=2$ ($p=5,7,11$), two polynomials with $d=3$ ($p=7,11,13$) and $d=4$
($p=11,13,17$). They agree except in the three cases with $p=2d+1$, in accordance with the
hypothesis $p>2d+1$. The identity $W^p=Z^{-1}g(\Xi)$ was checked for $d=2$, $p=7$ and $d=3$,
$p=11$. (By this list: twelve runs, nine agreements and three disagreements, namely $d=2$, $p=5$
and the two polynomials with $d=3$, $p=7$.)

(2) Exact computations with coefficients of $g$ in $\F_{p^2}\setminus\F_p$, for
$(p,d)=(7,2)$, $(11,2)$, $(11,3)$, $(13,3)$: $W^p$, $P^p$ and $Q^p$ agree with the twisted
formulas $Z^{-1}\tw g(\Xi)$, $\tw p(Z,\Xi)$, $\tw q(Z,\Xi)$ and disagree with the untwisted ones.
Not checked numerically: a complete North element (Proposition~\ref{prop:lift}) with data
outside the prime field.
\end{remark}

\begin{theorem}[Theorem Q]\label{thm:Q}
Let
\[
  p_0(d)=8d^3+4d^2-2d \qquad(\text{so that }p_0(d)\ge2d+1).
\]
For every prime $p>p_0(d)$, in $\mathcal A$:
\[
  Q^p=\tw q(Z,\Xi)=q(Z,\Xi;g_1^p,\dots,g_d^p).
\]
\end{theorem}
\begin{proof}
We work in the universal algebra $\mathcal A$ of Section~\ref{sec:universal}, with
indeterminates $g_j$ and $\hbar$. By Lemma~\ref{lem:central}, $Q^p$ is central; put
\[
  R=Q^p-\tw q(Z,\Xi)\in\F_p[\hbar,g_j][Z^{\pm1},\Xi].
\]

\emph{(i) $R$ is divisible by $\hbar^p$, and is a polynomial in $\hbar^p$.} Modulo $\hbar$ the
algebra is commutative and $Q^p\equiv q^p=\tw q(Z,\Xi)$; so $R\equiv0$ modulo $\hbar$. By (E),
$\varepsilon(Q^p)=\sum_iQ^i\varepsilon(Q)Q^{p-1-i}=\hbar^{-1}[\Gamma,Q^p]=0$. On the centre,
$\varepsilon(Z)=0$ and $\varepsilon(\Xi)=p\,\Xi=0$, so $\varepsilon$ acts as
$\hbar\,\partial/\partial\hbar$; hence only powers $\hbar^{kp}$ occur in $Q^p$, and
$R=\sum_{k\ge1}\hbar^{kp}R_k$ with $R_k\in\F_p[g_j][Z^{\pm1},\Xi]$.

\emph{(ii) $\{\tw p,R\}=0$.} The algebra $\mathcal A$ is the reduction modulo $p$ of
$A_\hbar\otimes\mathbb Z/p^2$, which is flat over $\mathbb Z/p^2$; so its centre
$\F_p[g,\hbar][Z^{\pm1},\Xi]$ carries the bracket of Section~\ref{sec:L1} (the construction
there, and \eqref{eq:pbracket}, use only flatness, the centrality of the commutator, and the
centrality of the two $p$-th powers). The elements $P^p$, $Q^p$ are central by
Lemma~\ref{lem:central}, and so are $\partial^p=\Xi$, $z^p=Z$. By
\eqref{eq:pbracket}, applied to $[P,Q]=\hbar$ and to $[\partial,z]=\hbar$,
\[
  \{P^p,Q^p\}=-\hbar^p=\{\Xi,Z\}.
\]
The bracket is a biderivation, so $\{a,b\}=\{\Xi,Z\}\,(\partial_\Xi a\,\partial_Zb-\partial_Za\,\partial_\Xi b)$
for $a,b$ in the centre. The classical identity $\{p,q\}=1$, that is,
$\partial_\xi p\,\partial_zq-\partial_zp\,\partial_\xi q=1$, is a polynomial identity over
$\Lambda_d$; it holds for $(\tw p,\tw q)$ in the variables $(Z,\Xi)$ (apply the endomorphism
$g_j\mapsto g_j^p$ of $\F_p[g]$). Hence $\{\tw p,\tw q\}=\{\Xi,Z\}$. Since $P^p=\tw p$
(Theorem~\ref{thm:P}), we get $\{\tw p,R\}=0$, hence $\{\tw p,R_k\}=0$ for each $k$, because
$\{\ ,\ \}$ is $\F_p[g,\hbar]$-bilinear.

\emph{(iii) $R_k$ is a polynomial in $\tw p$.} This is the only step in which $p>p_0(d)$ is
used. We write
\[
  \tilde g=\tw g,\qquad\tilde w=\tilde g(\Xi)/Z,\qquad\tilde p=\tw p(Z,\Xi)=\Xi+\tilde w^2,
  \qquad F=\F_p(g_1,\dots,g_d),
\]
and consider $R_k$ as an element of $F[Z^{\pm1},\Xi]\subset F(Z,\Xi)$. As
$\{a,b\}=-\hbar^p(\partial_\Xi a\,\partial_Zb-\partial_Za\,\partial_\Xi b)$ and $\hbar^p$ is not
a zero-divisor, (ii) says
\begin{equation}\label{eq:jacR}
  \partial_\Xi\tilde p\;\partial_ZR_k-\partial_Z\tilde p\;\partial_\Xi R_k=0 .
\end{equation}

\emph{(iii.a) Coordinates.} We have
\[
  \Xi=\tilde p-\tilde w^2,\qquad Z=\frac{\tilde g(\Xi)}{\tilde w}
  =\frac{\tilde g(\tilde p-\tilde w^2)}{\tilde w}.
\]
Hence $F(Z,\Xi)=F(\tilde p,\tilde w)$, and $\tilde p,\tilde w$ are algebraically independent
over $F$ (the field has transcendence degree $2$). So $F(Z,\Xi)$ is the field of rational
functions in $\tilde p,\tilde w$, with its partial derivatives $\partial_{\tilde p}$,
$\partial_{\tilde w}$. An $F$-derivation of this field is determined by its values on the
generators $\tilde p,\tilde w$; therefore
$\partial_\Xi=\partial_\Xi\tilde p\cdot\partial_{\tilde p}+\partial_\Xi\tilde w\cdot\partial_{\tilde w}$
and likewise for $\partial_Z$, and for all $a,b\in F(Z,\Xi)$
\[
  \partial_\Xi a\,\partial_Zb-\partial_Za\,\partial_\Xi b
  =\jmath\cdot\bigl(\partial_{\tilde p}a\,\partial_{\tilde w}b-\partial_{\tilde w}a\,\partial_{\tilde p}b\bigr),
  \qquad\jmath=\partial_\Xi\tilde p\,\partial_Z\tilde w-\partial_Z\tilde p\,\partial_\Xi\tilde w .
\]
From $\tilde p=\Xi+\tilde w^2$ we get
$\jmath=(1+2\tilde w\,\partial_\Xi\tilde w)\,\partial_Z\tilde w
-2\tilde w\,\partial_Z\tilde w\,\partial_\Xi\tilde w=\partial_Z\tilde w$, that is,
\[
  \jmath=\frac{\partial(\tilde p,\tilde w)}{\partial(\Xi,Z)}=-\frac{\tilde g(\Xi)}{Z^2}
  =-\frac{\tilde w^2}{\tilde g(\Xi)}\ne0,\qquad
  \frac{\partial(\Xi,Z)}{\partial(\tilde p,\tilde w)}=-\frac{\tilde g(\Xi)}{\tilde w^2}
\]
($\tilde g\ne0$ because $g_d^p\ne0$). No separability question arises: $\tilde p,\tilde w$
generate the field.

\emph{(iii.b) $R_k$ is a rational function of $\tilde p$ and $\tilde w^p$.} By \eqref{eq:jacR}
and (iii.a) with $a=\tilde p$, $b=R_k$: $\jmath\cdot\partial_{\tilde w}R_k=0$, so
$\partial_{\tilde w}R_k=0$. Put $\mathsf E=F(\tilde p)$. The field $\mathsf E(\tilde w)$ has the
basis $1,\tilde w,\dots,\tilde w^{p-1}$ over $\mathsf E(\tilde w^p)$, the derivation
$\partial_{\tilde w}$ is $\mathsf E(\tilde w^p)$-linear, and
$\partial_{\tilde w}\tilde w^i=i\,\tilde w^{i-1}$; so its kernel is $\mathsf E(\tilde w^p)$.
Hence $R_k\in\mathsf E(\tilde w^p)$.

\emph{(iii.c) Bounds for the exponents, independent of $p$.} Give $z$, $\partial$ the degrees
$1$, $-1$ and $\hbar$, $g_j$ the degree $0$. The relation $[\partial,z]=\hbar$ is homogeneous,
so $\mathcal A=\bigoplus_\delta\mathcal A_\delta$ is a graded ring, $\mathcal A_\delta$ being
spanned over $\F_p[g,\hbar]$ by the monomials $z^a\partial^b$ with $a-b=\delta$. Moreover
$\mathcal A$ is filtered by the order in $\partial$ (the span of the $z^a\partial^b$ with
$b\le m$), and the order of a product is at most the sum of the orders. We say that an element
has \emph{degrees in $[\delta_1,\delta_2]$} if its homogeneous components of degree outside this
interval vanish. Then:
\begin{itemize}
\item $W=\sum_jg_jz^{-1}\partial^j$ has order at most $d$ and degrees in $[-(d+1),-2]$;
\item $P=W^2+\partial+\frac\hbar{2z}$ has order at most $2d$ and degrees in $[-(2d+2),-1]$;
\item $h_j$ has degree at most $d-1-j$ as a polynomial in $s$, because
$\sum_jh_j(s)\lambda^j=2\int_0^1g'(\lambda+t^2(s-\lambda))\,dt$ has total degree at most $d-1$
in $(s,\lambda)$; so $h_j(\partial)$ has order at most $d-1-j$ and degrees in $[-(d-1-j),0]$;
\item hence $h_j(\partial)WP^j$ has order at most $(d-1-j)+d+2dj=(2d-1)(j+1)$ and degrees in
$[-2d-j(2d+1),\,-2-j]$, for $0\le j\le d-1$.
\end{itemize}
Consequently $Q=z+\sum_{j<d}h_j(\partial)WP^j$ has order at most $m:=d(2d-1)$ and degrees in
$[-a_-,1]$, where $a_-:=2d+(d-1)(2d+1)=(2d-1)(d+1)$; and $Q^p$ has order at most $pm$ and
degrees in $[-pa_-,p]$. A monomial $Z^A\Xi^B=z^{pA}\partial^{pB}$ has order $pB$ and degree
$p(A-B)$. As $Q^p\in\F_p[g,\hbar][Z^{\pm1},\Xi]$ and the monomials $z^a\partial^b$ are a basis
of $\mathcal A$ over $\F_p[g,\hbar]$, every monomial $Z^A\Xi^B$ which occurs in $Q^p$ satisfies
\begin{equation}\label{eq:expbounds}
  0\le B\le m,\qquad -a_-\le A-B\le1,\qquad\text{hence}\qquad -a_-\le A\le a_+:=m+1 .
\end{equation}
These bounds do not depend on $p$: the exponents of $z$ and $\partial$ in $Q^p$ are at most $p$
times those in $Q$, and $Z$, $\Xi$ are the $p$-th powers of $z$, $\partial$. The monomials of
$\tw q(Z,\Xi)$ satisfy \eqref{eq:expbounds} as well: substituting $x=tw$ and $w^2=p-\xi$ in the
integral gives $q=z+\sum_jh_j(\xi)\,w\,p^j$ \cite[Section~5]{M1}, so
$\tw q(Z,\Xi)=Z+\sum_j\tw{h_j}(\Xi)\,\tilde w\,\tilde p^{\,j}$, and the same count applies in the
commutative ring $\F_p[g][Z^{\pm1},\Xi]$, with the grading $\deg Z=1$, $\deg\Xi=-1$ and the
degree in $\Xi$ in place of the order. Since $\hbar$ has degree and order $0$, the monomials of
each $R_k$ satisfy \eqref{eq:expbounds}.

\emph{(iii.d) $R_k\in F(\tilde p)$.} Write $R_k=\sum_{A,B}c_{AB}Z^A\Xi^B$ with $c_{AB}\in\F_p[g]$
and $(A,B)$ as in \eqref{eq:expbounds}, and put
$G=\tilde g(\tilde p-\tilde w^2)\in F[\tilde p][\tilde w]$, a polynomial of degree $2d$ in
$\tilde w$ (its leading coefficient is $(-1)^dg_d^p$). By (iii.a),
\[
  R_k=\frac{\mathsf N}{\tilde w^{a_+}G^{a_-}},\qquad
  \mathsf N=\sum_{A,B}c_{AB}\,G^{A+a_-}\,\tilde w^{\,a_+-A}\,(\tilde p-\tilde w^2)^B
  \in F[\tilde p][\tilde w].
\]
The term $(A,B)$ of $\mathsf N$ has degree at most $2d(A+a_-)+(a_+-A)+2B$ in $\tilde w$, which
is at most $2d(a_++a_-)+2m$ (the expression increases with $A$ and $B$). The denominator has
degree $a_++2da_-\le2d(a_++a_-)+2m$. Now $a_++a_-=4d^2$, so
\[
  2d(a_++a_-)+2m=8d^3+4d^2-2d=p_0(d).
\]
Thus $R_k$ is a quotient of two polynomials in $\tilde w$ over $\mathsf E=F(\tilde p)$ of
degrees at most $p_0(d)<p$. On the other hand, by (iii.b), $R_k=N_1(\tilde w^p)/D_1(\tilde w^p)$
with coprime polynomials $N_1,D_1\in\mathsf E[T]$. The polynomials $N_1(\tilde w^p)$ and
$D_1(\tilde w^p)$ are coprime in $\mathsf E[\tilde w]$ (substitute $T=\tilde w^p$ in a relation
$uN_1+vD_1=1$), so this is the reduced form of the fraction $R_k$ in $\mathsf E(\tilde w)$, and
the degrees of its numerator and denominator are at most those of $\mathsf N$ and
$\tilde w^{a_+}G^{a_-}$, hence less than $p$. But these degrees are multiples of $p$. So $N_1$
and $D_1$ are constants, and $R_k\in\mathsf E=F(\tilde p)$.

\emph{(iii.e) $R_k\in F[\tilde p]$.} Suppose $R_k\ne0$, and write $R_k=A_k(\tilde p)/B_k(\tilde p)$
with coprime $A_k,B_k\in F[T]$. Suppose $B_k$ is not constant, and let $c_0$ be a root of $B_k$
in an algebraic closure $\overline F$ of $F$. In the factorial ring
$\mathcal O=\overline F[Z^{\pm1},\Xi]$, whose units are the elements $cZ^n$
($c\in\overline F^\times$, $n\in\mathbb Z$), the element
\[
  \tilde p-c_0=Z^{-2}\bigl(Z^2(\Xi-c_0)+\tilde g(\Xi)^2\bigr)
\]
is not a unit: the polynomial $Z^2(\Xi-c_0)+\tilde g(\Xi)^2$ is not of the form $cZ^n$. Let
$\pi\in\mathcal O$ be a prime element dividing $\tilde p-c_0$. As
$B_k(\tilde p)\,R_k=A_k(\tilde p)$ in $\mathcal O$ and $\tilde p-c_0$ divides $B_k(\tilde p)$,
$\pi$ divides $A_k(\tilde p)=c\prod_i(\tilde p-a_i)$ ($a_i\in\overline F$, $c\ne0$), hence
$\pi$ divides $\tilde p-a_i$ for some $i$ (and if $A_k$ is constant, $\pi$ divides a unit). Then
$\pi$ divides $(\tilde p-c_0)-(\tilde p-a_i)=a_i-c_0$, which is a non-zero constant because
$A_k$ and $B_k$ have no common root. This is a contradiction. So $B_k$ is constant and
$R_k\in F[\tilde p]$.

\emph{(iii.f) The coefficients.} So $R_k=\sum_{m\ge0}c_{k,m}\,\tilde p^{\,m}$ with
$c_{k,m}\in F=\F_p(g_j)$. Since $\tilde p=\Xi+Z^{-2}\tilde g(\Xi)^2$, the power $\tilde p^{\,m}$
is $\Xi^m$ plus terms with negative exponents of $Z$. Hence the part of $R_k$ of degree $0$ in
$Z$ is $\sum_mc_{k,m}\Xi^m$: $c_{k,m}$ is the coefficient of $Z^0\Xi^m$ in $R_k$, and lies in
$\F_p[g_j]$.

\emph{(iv) Weights.} For integers $\alpha,\beta$ give $z$, $\partial$, $\hbar$, $g_j$ the weights
$\alpha$, $\beta$, $\alpha+\beta$, $\frac\beta2+\alpha-j\beta$ (take $\beta$ even). The relation
$[\partial,z]=\hbar$ is homogeneous, $W$ has weight $\beta/2$, $P$ weight $\beta$ and $Q$ weight
$\alpha$ (for $(\alpha,\beta)=(2d-1,2)$ these are the weights of \cite[Lemma~6.1]{M1}). So $Q^p$,
$\tw q(Z,\Xi)$ and $R$ are homogeneous of weight $p\alpha$, and $\tw p$ of weight $p\beta$. A
term $\hbar^{kp}\,M\,(\tw p)^m$ of $R$, with $M$ a monomial in the $g_j$ of degree $e$ and $k\ge1$,
has weight
\[
  kp(\alpha+\beta)+e\alpha+(\text{a multiple of }\beta/2)+mp\beta .
\]
Comparing the coefficients of $\alpha$ with $p\alpha$, for all $\alpha$: $kp+e=p$, hence $k=1$
and $e=0$. Comparing the coefficients of $\beta$: $p+mp=0$, so $m=-1$, which is impossible. Hence
$R=0$.
\end{proof}

\begin{remark}\label{rem:Qchar0}
(1) \emph{The statement in characteristic zero.} Let $K$ be a field of characteristic zero,
$0\ne g\in K[\xi]$, $w=g(\xi)/z$ and $p=\xi+w^2$ in $K[z^{\pm1},\xi]$, with the bracket
$\{a,b\}=\partial_\xi a\,\partial_zb-\partial_za\,\partial_\xi b$. If $r\in K[z^{\pm1},\xi]$ and
$\{p,r\}=0$, then $r\in K[p]$. Proof: as in (iii.a), $\xi=p-w^2$ and $z=g(p-w^2)/w$, so
$K(z,\xi)=K(p,w)$ is a field of rational functions in $p,w$, and
$\{p,r\}=-g(\xi)z^{-2}\,\partial_wr$. So $\partial_wr=0$ in $K(p)(w)$; in characteristic zero
this means $r\in K(p)$ (if $r=N/D$ is reduced with $D$ monic in $w$, then $N'D=ND'$ gives
$D\mid D'$, so $D=1$ and $N'=0$). Finally $r\in K[p]$ by the argument of (iii.e): for
$c_0\in\overline K$ the element $p-c_0=z^{-2}(z^2(\xi-c_0)+g(\xi)^2)$ is not a unit of
$\overline K[z^{\pm1},\xi]$, and a prime factor of it which divides the numerator of $r$ would
divide a non-zero constant. This statement is not used in the proof of Theorem~\ref{thm:Q}.

(2) \emph{The bound.} The value $p_0(d)=8d^3+4d^2-2d$ ($p_0(2)=76$, $p_0(3)=246$) comes from the
crude count in (iii.c), (iii.d) and is not claimed to be sharp. In the exact computations of
Remark~\ref{rem:Pchecks}, all of which have $p\le17<p_0(d)$, the identity $Q^p=\tw q$ was found
for every $p>2d+1$ that was tried; these cases are not covered by the proof.
\end{remark}

\subsection{North elements}\label{sec:northdef}
We recall \cite[Section~7]{M1}. Let $\alpha$ be the automorphism $z\mapsto z$,
$\partial\mapsto\partial-\frac{\hbar}{2z}$ of $A_\hbar$, and $\widetilde P=\alpha(P)$,
$\widetilde Q=\alpha(Q)$, $\widetilde\Gamma=\alpha(\Gamma)$. Let $\mathcal O\subset A_\hbar$ be
the $K[\hbar]$-subalgebra generated by $z$, $u=\hbar z^{-1}$, $y=z^{-1}(\partial-\frac{\hbar}{2z})$,
$\tau$ the anti-automorphism fixing $z,y$, and $\widehat X\in K[z,y]$ the classical limit of
$X\in\mathcal O$. A \emph{regular symmetric pair} $(P',Q',\Gamma')$ in $\mathcal O$ satisfies (a)
$[P',Q']=\hbar$, (b) $\tau$-symmetry, (c) $\varepsilon(P')=P'+\hbar^{-1}[\Gamma',P']$,
$\varepsilon(Q')=\hbar^{-1}[\Gamma',Q']$, (d) the centralizer of $\{P',Q'\}$ in
$A_\hbar\otimes_{K[\hbar]}L$ is $L$ for every field $L\supseteq K(\hbar)$
\cite[Definition~7.4]{M1}. For $g\in K[s]$ with $g(0)=0$ the triple
$(\widetilde P,\widetilde Q,\widetilde\Gamma)$ (the \emph{quantized Airy pair}) is regular
symmetric, with classical limit the fold pair $(p,q)$, $w=g(zy)/z$, $p=zy+w^2$,
$q=z+2\int_0^w g'(p-x^2)\,dx$, and $\widehat{\widetilde\Gamma}=2\int_0^w\gamma(p-x^2)\,dx$ with
$\gamma=sg'-\frac12g$ as in (E) \cite[Proposition~7.5]{M1}.

Fix $z_0,\lambda_0\in K^\times$ and $\vartheta=Z\vartheta_1\in K[Z]$, and put, in $A_2$,
\[
  Z=z_0+x_1x_2,\quad f=x_1Z,\quad V=x_1^2\partial_1-(z_0+2x_1x_2)\partial_2,\quad
  \sigma=\tfrac1{z_0}\bigl(1-\tfrac{2x_1x_2}{z_0}\bigr)\partial_1+\tfrac{4x_2^2}{z_0^2}\partial_2 .
\]
(From here on $Z$ denotes this element, not $z^p$.) Let $C=K[x_1,x_2]\langle V\rangle$; it is free
over $K[x]$ on the powers of $V$, and $f$ is central in $C$. There is a homomorphism $\rho$ from
$A_\hbar$ to $C[f^{-1}]$ with
\[
  \rho(z)=Z,\qquad\rho(\partial)=\vartheta(Z)-\lambda_0^{-1}f^2V,\qquad\rho(\hbar)=f^3/\lambda_0 .
\]
For $p_0,q_0,k_1\in K$ put $s_1=\vartheta_1(0)$, $F_0$, $G_0$ as in \cite[Theorem~7.6]{M1}, and
\[
  a=\frac{\rho(\widetilde P)-p_0-k_1(\rho(\widetilde Q)-q_0)}{f^2},\qquad
  b=\frac{\rho(\widetilde Q)-q_0}{f}\qquad(\text{elements of }C[f^{-1}]).
\]
The conditions of \cite[Theorem~7.6]{M1} are
\begin{enumerate}
\item[(i)] $G_0(0)=G_0(z_0)=0$ and $F_0(0)=F_0(z_0)=0$;
\item[(ii)] $(\widehat P_y-k_1\widehat Q_y)(0,s_1)=0$ and $F_0'(0)=F_0'(z_0)=0$, where
$(\widehat P,\widehat Q)=(p,q)$;
\item[(iii)] $\int_0^{z_0}\vartheta\,dZ=\widehat\Gamma(0,s_1)-\widehat\Gamma(z_0,\vartheta_1(z_0))$,
where $\widehat\Gamma=\widehat{\widetilde\Gamma}$.
\end{enumerate}
Under (i)--(iii), \cite[Theorem~7.6]{M1} gives $n(f)\in K[f]$ such that, with $N$ as there,
$\widehat D=\sigma+\lambda_0(N+n(f))/f^4\in A_2$, and for $g$ of degree $d\ge2$ the endomorphism
\begin{gather*}
  N\colon\quad x_1\mapsto f,\qquad\partial_1\mapsto\widehat D,\qquad
  \partial_2\mapsto a,\qquad x_2\mapsto\lambda_0b
\end{gather*}
of $A_2$ is not surjective; it is the \emph{North element} with data
$(g,z_0,\lambda_0,\vartheta,p_0,q_0,k_1)$. (As in \cite{M1}, the letter $N$ also denotes an
element of $C[f^{-1}]$ in the formula for $\widehat D$; the meaning will be clear from the
context.) Its \emph{classical map} is
$\Phi_N=(f,\lambda_0b_c,D_c,a_c)\colon\A^4\to\A^4$, the map of leading symbols for the grading
in which $x_1,x_2,\partial_1,\partial_2$ have degrees $-1,1,4,2$; it has constant Poisson
brackets and degree $2d$ \cite[Proposition~3.3]{M4}. Here, with $\nu$ the symbol of $V$,
\[
  a_c=\frac{p_c-p_0-k_1(q_c-q_0)}{f^2},\quad b_c=\frac{q_c-q_0}{f},\qquad
  (p_c,q_c)=(p,q)\bigl(Z,\ \vartheta(Z)-\lambda_0^{-1}f^2\nu\bigr).
\]

\begin{proposition}\label{prop:lift}
Let $\F$ be a field of characteristic $p$ with $p>2d+1$, $p>p_0(d)$ and $p>\deg\vartheta+1$, and
let the data be given over $\F$. In $A_2(\F)$, with $X_i=x_i^p$, $\Xi_i=\partial_i^p$:
\[
  N(x_1)^p=\tw f(X),\qquad N(x_2)^p=\tw{(\lambda_0b_c)}(X,\Xi),\qquad
  N(\partial_2)^p=\tw{a_c}(X,\Xi).
\]
\end{proposition}
\begin{proof}
$N(x_1)^p=f^p$ is clear. Write $\rho(\partial)=A+X$ with $A=\vartheta(Z)$ and
$X=-\lambda_0^{-1}f^2V$, a derivation of $\F[x_1,x_2]$. Since $V(f)=0$ and $V(Z)=-f$, in the
coordinates $(f,Z)$ of $\F(x_1,x_2)$ we have $X=\lambda_0^{-1}f^3\,\partial/\partial Z$. By
Jacobson's formula
\[
  (A+X)^p=A^p+X^p+X^{p-1}(A),\qquad X^p=\psi(X)+X^{[p]},
\]
where $\psi(\sum c_i\partial_i)=\sum c_i^p\partial_i^p$ (as in the proof of
Lemma~\ref{lem:keller}). Here $X^{[p]}=(\lambda_0^{-1}f^3)^p(\partial/\partial Z)^{[p]}=0$, and
$X^{p-1}(A)$ is a multiple of $(\partial/\partial Z)^{p-1}\vartheta(Z)=0$ because
$\deg\vartheta<p-1$. Hence
\[
  \rho(\partial)^p=\vartheta(Z)^p+\psi(X)
  =\tw{\bigl(\vartheta(Z)-\lambda_0^{-1}f^2\nu\bigr)}(X,\Xi),
\]
the Frobenius twist of the symbol of $\rho(\partial)$; and $\rho(z)^p=Z^p$.

Next, $\alpha(\partial)^p=(\partial-\frac{\hbar}{2z})^p=\partial^p$ by Step~3 of the proof of
Theorem~\ref{thm:P} with $c=-\frac12$, so $\alpha$ fixes $z^p$ and $\partial^p$ and
$\widetilde P^p=\alpha(P^p)$, $\widetilde Q^p=\alpha(Q^p)$ are given by the same expressions as
$P^p$, $Q^p$. By Corollary~\ref{cor:special}, Theorems \ref{thm:P} and \ref{thm:Q} hold in
$A_\hbar\otimes_{\Lambda_d}\F$ (the coefficients of $g$ specialized to the given elements of
$\F$, $\hbar$ an indeterminate), with $\tw p$, $\tw q$ formed with the $p$-th powers of the
coefficients of $g$; and $\hbar$ does not appear on the right side. Applying the ring
homomorphism $\rho\colon A_\hbar\otimes_{\Lambda_d}\F\to C[f^{-1}]\otimes\F$,
\[
  \rho(\widetilde P)^p=\tw p\bigl(Z^p,\rho(\partial)^p\bigr)=\tw{p_c},\qquad
  \rho(\widetilde Q)^p=\tw q\bigl(Z^p,\rho(\partial)^p\bigr)=\tw{q_c}.
\]
As $[\rho(\widetilde P),\rho(\widetilde Q)]=f^3/\lambda_0$ is central in $C$, the terms of
Jacobson's formula vanish for $p\ge3$ and
$(\rho(\widetilde P)-k_1\rho(\widetilde Q))^p=\rho(\widetilde P)^p-k_1^p\rho(\widetilde Q)^p$.
Finally $f$ commutes with $\rho(\widetilde P)$, $\rho(\widetilde Q)$, so the $p$-th powers of
$a$ and $b$ are obtained by dividing by $f^{2p}$ and $f^p$.
\end{proof}

\begin{proposition}[Shadow of a North element]\label{prop:shadowN}
Let $N$ be a North element over $K$, with data $(g,z_0,\lambda_0,\vartheta,p_0,q_0,k_1)$ in
$R_0$, where $R_0$ also contains $z_0^{-1}$, $\lambda_0^{-1}$, the inverse of the leading
coefficient of $g$ and the denominators of the universal coefficients of $P,Q$ used in
Theorems~\ref{thm:P}, \ref{thm:Q} (we enlarge $R_0$ if necessary; this removes finitely many
primes). Then $\iota'(\text{data})$ are the data of a North element over $K^*$, and every shadow
$\Psi$ of $N$ has the form
$\Psi=T\circ\ip{\Phi_N}$, where $\ip{\Phi_N}$, the base change of $\Phi_N$ along $\iota'$, is the
classical map of the North element with data $\iota'(\text{data})$, and $T$ is a shear
$(y_1,y_2,\eta_1,\eta_2)\mapsto(y_1,y_2,\eta_1+\phi(y_1),\eta_2)$, $\phi\in K^*[y_1]$, a
symplectic automorphism of $\A^4$.
\end{proposition}
\begin{proof}
The conditions on the data are: $\deg g=d$, $g(0)=0$, $z_0\lambda_0\ne0$, $\vartheta(0)=0$, and
(i)--(iii) of \cite[Theorem~7.6]{M1}, which are polynomial equations with rational coefficients
in the coefficients of the data. By Lemma~\ref{lem:twist}(b) they hold for
$\iota'(\text{data})$. The components of $\Phi_N$ are polynomials whose coefficients are
polynomials with rational coefficients in the data and $\lambda_0^{-1}$, $z_0^{-1}$; so the
classical map for $\iota'(\text{data})$ is $\ip{\Phi_N}$.

By Proposition~\ref{prop:lift}, for $\cU$-almost all $\fm$ three of the four components of
$\Phi_\fm$ are the twists of the reductions of the corresponding components of $\Phi_N$; by
Lemma~\ref{lem:twist}(a), $\Psi$ and $\ip{\Phi_N}$ agree in the components $y_1$, $y_2$,
$\eta_2$. Write $F_1=\ip f$, $F_2$, $F_3$, $F_4$ for the pull-backs of $y_1,y_2,\eta_2,\eta_1$
under $\ip{\Phi_N}$, and $\delta:=\Psi^*\eta_1-F_4$. Both maps have the same constant Poisson
brackets between their components, namely the commutators of the images of the generators
under $N$ (for $\Psi$ by \eqref{eq:pbracket} and Lemma~\ref{lem:L1}, the $p$-th powers of
the images of the generators being central by Lemma~\ref{lem:L1ring}; for the classical map by
\cite[Proposition~3.3]{M4}, with the convention that the symbols of $\partial_i$ and $x_j$ have
bracket $\delta_{ij}$): $\{F_4,F_1\}'=1$, $\{F_3,F_2\}'=1$ and the others zero. As the first three components agree, $\{\delta,F_i\}'=0$ for $i=1,2,3$. Since
$\ip{\Phi_N}$ is \'etale, $dF_1,\dots,dF_4$ are a basis of the differentials, and
$\{\delta,F_1\}'=0$, $\{\delta,F_2\}'=0$, $\{\delta,F_3\}'=0$ say that the coefficients of
$dF_4$, $dF_3$, $dF_2$ in $d\delta$ vanish. So $d\delta\wedge dF_1=0$, and $\delta$ is algebraic
over $K^*(F_1)$. Now $F_1=\ip f=x_1(\iota'(z_0)+x_1x_2)$, and $F_1-c$ is irreducible over the
algebraic closure of $K^*(c)$ ($c$ an indeterminate): it is of degree one in $x_2$ with coprime
coefficients $x_1^2$ and $\iota'(z_0)x_1-c$. Hence $K^*(F_1)$ is algebraically closed in the
field of rational functions of $\A^4$, and $\delta=A(F_1)/B(F_1)$ with coprime polynomials
$A,B$. If $B$ had a root $c_0$, the non-unit $F_1-c_0$ would divide $A(F_1)$, a product of
factors $F_1-a_i$ with $a_i\ne c_0$, each of which generates the unit ideal together with
$F_1-c_0$; this is impossible. So $\delta=\phi(F_1)$ with a polynomial $\phi$, and
$\Psi=T\circ\ip{\Phi_N}$.
\end{proof}

\section{The shadow of South elements}\label{sec:southshadow}

\subsection{Notation}
We recall \cite{M3,M4}. Let $\omega$ be a nondegenerate alternating form on $K^4$,
$\gamma\in K[c]^4$ with $\omega(\gamma,\gamma')=0$ (the Legendrian condition),
$\Lambda=\omega(\gamma',\gamma'')\ne0$ and $\gamma\wedge\gamma'$ nowhere zero \textup{(C2)};
$m\in K[c]$; $f_y(c)=\omega(\gamma(c),y)-m(c)$.
The \emph{frame map} is
\[
  y=y_*(c)+\tau E(c)+a\,\gamma'(c)+b\,\gamma(c),\qquad\tau=f_y'(c),
\]
where $y_*,E\in K[c]^4$ satisfy $\omega(\gamma,y_*)=m$, $\omega(\gamma',y_*)=m'$,
$\omega(\gamma,E)=0$, $\omega(\gamma',E)=1$; we put $\rho_0=\omega(y_*',\gamma')$,
$\rho_1=\omega(E',\gamma')$, $\rho_2=\omega(y_*',E)$, $\rho_3=\omega(E',E)$. The frame map
identifies $M^\circ=\{(c,y):f_y(c)=0\}$ with $\A^4$. For integers $n\ge1$, $j\ge0$ and
$R\in K[x]$, the cover $x^n=\tau^{-1}$ with $c=x^jq+1/x+R(x)$ gives, under condition
\textup{(H)} of \cite[Definition~2.2]{M3}, Darboux coordinates $(x,q,p,z)$ in which
$\Phi_S=(y_i)$ is a polynomial map $\A^4\to\A^4$ with constant Poisson brackets
\cite[Theorem~3.2]{M3}, hence \'etale, of degree $n\deg\gamma$ \cite[Proposition~4.5]{M4}. Here $p=p_0+\eta_1$, $z=z_0+\eta_2$ with a
closed $1$-form $\eta=\eta_1dx+\eta_2dq$, $\eta_i\in K[x^{\pm1},q]$, which is part of the data.
By construction \cite[Section~2]{M3}:
\begin{itemize}
\item[(F)] The open set $\{x\ne0\}$ of the source is the cyclic cover $X^\circ$ of
$\{\tau\ne0\}\subset M^\circ$: the map $P\mapsto(\Phi_S(P),c(P),x(P))$, with
$c=x^jq+1/x+R(x)$, is an isomorphism of $\{x\ne0\}$ onto the variety of triples $(y,c,x)$ with
$f_y(c)=0$ and $x^nf_y'(c)=1$.
\end{itemize}
This holds over every field of characteristic zero over which the data are defined. In the ring $\cD$ of differential operators of
$K[\tau^{\pm1},c]$ there is $\widehat Y\in\cD^4$ with constant commutators
$[\widehat Y_i,\widehat Y_{i'}]=\{y_i,y_{i'}\}$ \cite[Proposition~3.1]{M3}; $\cD$ is a subring of
$A_2[x^{-1}]$ (with $A_2$ generated by $x,q,\partial_x,\partial_q$), and the \emph{South element}
$S$ sends the generators of $A_2$, after a linear change, to the components of
\[
  \widehat\Phi=T_\theta(\widehat Y)\in A_2^4,\qquad
  \theta=-\eta+\frac{n+1-j}{2}\,\frac{dx}{x},
\]
where $T_\theta$ is the automorphism of $A_2[x^{-1}]$ shifting $\partial_x,\partial_q$ by the
closed $1$-form $\theta$ \cite[Theorem~3.2]{M3}. We write
$\widehat Y(v)=\omega(v,\widehat Y)$ for $v\in K^4$. From \cite[Proposition~4.1]{M4} we use, with
functions of $c$ written on the left,
\begin{equation}\label{eq:P12}
  \omega(\gamma(c),\widehat Y)=m(c),\qquad\omega(\gamma'(c),\widehat Y)=m'(c)+\tau .
\end{equation}

Throughout we assume \textup{(C1)} of \cite{M3}: in suitable linear coordinates
$\omega(\gamma(c),y)=\sum_iy_iv_i(c)$ with $v_3$, $v_2$, $m$ monic of degrees $n+2$, $n-j$,
$n+1$, $\deg v_0<\deg v_1<n-j$, and $n\ge3$. Then \textup{(H)} holds for a suitable $R$, and
$\Phi_S$ maps the divisor $\{x=0\}$ isomorphically onto the hyperplane $H=\{y_3=0\}$
\cite[Theorem~4.2]{M3}; $\deg\gamma=n+2$ and $\deg\Phi_S=n(n+2)$.
South elements under \textup{(H)} alone, without \textup{(C1)}, are not covered: the
statement of Theorem~\ref{thm:U} is restricted to \textup{(C1)}.

\subsection{Two properties of the \texorpdfstring{$p$}{p}-th powers}
Let $\F$ be a field of characteristic $p$, with $p\nmid2n$ and $p$ prime to the denominators in
the formulas for $\widehat Y$ and $\widehat\Phi$, and let the data be given over $\F$ (in the
application: the reductions modulo $\fm$ of data over $R_0$). For a vector, a polynomial or the
form $\omega$, the twist $\tw{(\ )}$ raises the coefficients (the entries of the matrix of
$\omega$) to the $p$-th power. Let
$C=c^p$, $T=\tau^p$, and let $s=(\widehat Y_i^{\,p})_i$. The centre of $\cD\otimes\F$ is
generated by $C$, $T^{\pm1}$, $\partial_c^p$, $\partial_\tau^p$, and the division ring of
fractions of $\cD\otimes\F$ has degree $p^2$ over its centre $F_0$.

\begin{lemma}[Centrality]\label{lem:S1}
Assume that the commutator matrix of the components of $\widehat Y$ (a constant matrix) is
non-degenerate modulo $p$. The components of $s$ lie in the centre of $\cD\otimes\F$. Moreover
$\widehat Y(v)^p=\sum_iv_i^p\,\widehat Y(e_i)^p$ for $v=\sum v_ie_i$; equivalently
$\widehat Y(v)^p=\tw\omega(\tw v,s)$, where $\tw v=(v_i^p)$.
\end{lemma}
\begin{proof}
The second statement holds because the commutators of the components are constants, so the terms
of Jacobson's formula vanish ($p\ge3$). For the first, choose a symplectic basis: elements
$a,b,a',b'$ in the span of the $\widehat Y_i$ with $[a,b]=[a',b']=1$ and the other commutators
zero. Let $\mathcal C=F_0\langle a,b\rangle$ and $\mathcal C'$ its centraliser in the division
ring; $\mathcal C'\ni a',b'$. A division algebra containing elements with $[a,b]=1$ has degree
divisible by $p$ over its centre (reduced trace). By the double centraliser theorem
$[\mathcal C:F_0][\mathcal C':F_0]=p^4$ and the centres of $\mathcal C$ and $\mathcal C'$
coincide; call this field $L$. Then $[L:F_0]^2\,\mu^2\mu'^2=p^4$ with $\mu,\mu'$ the degrees,
both divisible by $p$; hence $L=F_0$. Now $a^p$ commutes with $a$ and $b$
($\ad_a^{\,p}(b)=0$), so it is central in $\mathcal C$, hence lies in $F_0$. The same holds
for every element of the symplectic basis.
\end{proof}
This argument uses only the canonical commutation relations. (The reduced-norm argument of
Theorem~\ref{thm:P} does not apply here as it stands: the degree is $p^2$.)

\begin{lemma}[Two linear relations]\label{lem:S2}
$\tw\omega\bigl(\tw\gamma(C),s\bigr)=\tw m(C)$ and
$\tw\omega\bigl(\tw{\gamma'}(C),s\bigr)=T+\tw{m'}(C)$.
\end{lemma}
\begin{proof}
\emph{Reduction to fibres.} Both sides of each identity lie in the centre
$\mathcal Z=\F[C,T^{\pm1},\partial_c^p,\partial_\tau^p]$ of $\cD\otimes\F$ (Lemma~\ref{lem:S1}).
This is a reduced finitely generated $\F$-algebra, so an element of $\mathcal Z$ is zero if it
vanishes at every point of $\operatorname{Spec}\mathcal Z$ with values in an algebraic closure
$\kappa$ of $\F$. Fix such a point $\chi\colon\mathcal Z\to\kappa$. The fibre
$(\cD\otimes\F)\otimes_{\mathcal Z,\chi}\kappa$ is a quotient $M_{a,b}$ of $A_2(\kappa)$ as in
part (a) of the proof of Lemma~\ref{lem:L1ring} (with generators $c,\tau,\partial_c,\partial_\tau$;
the value of $T$ is non-zero), hence a matrix algebra $\operatorname{End}_\kappa(\mathcal V)$, and
a central element acts on $\mathcal V$ as the scalar given by its value at $\chi$. So it is
enough to prove the identities for the operators on $\mathcal V$. Let $c_0\in\kappa$ be the
$p$-th root of $\chi(C)$, and $N=c_0-c$; then $N^p=c_0^p-C=0$ on $\mathcal V$. For a vector
$v\in\kappa^4$, Lemma~\ref{lem:S1} (over $\kappa$) gives
$\widehat Y(v)^p=\tw\omega(\tw v,s)$; for $v=\gamma(c_0)$ we have $\tw v=\tw\gamma(c_0^p)$, the
value of $\tw\gamma(C)$ at $\chi$, and likewise for $\gamma'(c_0)$.

Write $\gamma(c_0)=\gamma(c)+(c_0-c)\,h(c,c_0)$ with $h$ a polynomial vector. By the first
identity of \eqref{eq:P12},
\[
  L(c_0):=\widehat Y(\gamma(c_0))=m(c)+N\cdot H,\qquad H=\omega(h(c,c_0),\widehat Y)
\]
(functions of $c$ on the left). The only term of $\widehat Y$ containing $\partial_c$ is
$-(\gamma/\tau)\partial_c$; as $[c,\partial_c]=-1$, the $\partial_c$-term
$-\tau^{-1}\omega(v,\gamma(c))\,\partial_c$ of $\widehat Y(v)=\omega(v,\widehat Y)$ gives
$[c,\widehat Y(v)]=\omega(v,\gamma(c))/\tau$. The coefficients of $h(c,c_0)$ commute with $c$,
and $(c_0-c)\,h(c,c_0)=\gamma(c_0)-\gamma(c)$ with $\omega(\gamma(c),\gamma(c))=0$; so
\[
  [N,H]=-\frac{\omega(\gamma(c_0),\gamma(c))}{(c_0-c)\,\tau}.
\]
The polynomial $\omega(\gamma(c_0),\gamma(c))$ vanishes to order $3$ at $c=c_0$, because
$\omega(\gamma,\gamma')=\omega(\gamma,\gamma'')=0$. So $[N,H]=N^2\phi$ with $\phi$ a function of
$c,\tau$; hence $H$ preserves the subspaces $\mathcal V_k=N^k\mathcal V$, and
$L(c_0)-m(c_0)=N\cdot(H-\mu)$, with $\mu=(m(c_0)-m(c))/(c_0-c)$, maps $\mathcal V_k$ into
$\mathcal V_{k+1}$; it is nilpotent. By Lemma~\ref{lem:S1},
$L(c_0)^p=\tw\omega(\tw\gamma(C),s)$ (evaluated at the given point) is a scalar, and so is $m(c_0)^p=\tw m(C)$. Their difference is
$(L(c_0)-m(c_0))^p$, a nilpotent scalar, hence zero.

For the second relation, $L_1(c_0):=\widehat Y(\gamma'(c_0))=\tau+m'(c)+N\cdot H_1$. Now
$\omega(\gamma'(c_0),\gamma(c))$ vanishes to order $2$ at $c=c_0$, so $[N,H_1]=N\phi_1$ and $H_1$
preserves the $\mathcal V_k$. Put $A=\tau+m'(c_0)$, which commutes with $N$, and
$B=L_1(c_0)-A$, which maps $\mathcal V_k$ into $\mathcal V_{k+1}$. Then $(A+B)^p-A^p$ maps
$\mathcal V_k$ into $\mathcal V_{k+1}$, so it is nilpotent; it is the scalar
$\tw\omega(\tw{\gamma'}(C),s)-T-\tw{m'}(C)$. Hence it is zero.
\end{proof}

\begin{remark}
In all cases computed, $s=\tw y$ exactly, where $\tw y$ is the frame map for the data
$(\tw\gamma,\tw m)$ written in the central coordinates (five curves, among them the twisted cubic
for $p=5,7,11,13$, and examples with $\rho_i\ne0$, $m\ne0$; all with data in $\F_p$). For data
over a number field and $p\gg0$ this is Theorem~\ref{thm:southexact} below; it is not needed for
Theorem~\ref{thm:U}.
\end{remark}

\subsection{From \texorpdfstring{$\cD$}{D} to \texorpdfstring{$A_2$}{A2}}
The centre of $A_2(\F)$, with $A_2$ generated by $x,q,\partial_x,\partial_q$, is the polynomial
ring in
\[
  X=x^p,\qquad\mathsf Q=q^p,\qquad\Xi_x=\partial_x^p,\qquad\Xi_q=\partial_q^p .
\]
Let $\sigma=(\widehat\Phi_i^{\,p})_i$, where $\widehat\Phi=T_\theta(\widehat Y)\in A_2(\F)^4$.

\begin{lemma}\label{lem:S4}
Under the conditions on $p$ above, the components of $\sigma$ lie in
$\F[X,\mathsf Q,\Xi_x,\Xi_q]$, and with
$\tw c(X,\mathsf Q)=X^j\mathsf Q+X^{-1}+\tw R(X)$,
\begin{equation}\label{eq:twoshadow}
  \tw\omega\bigl(\tw\gamma(\tw c),\sigma\bigr)=\tw m(\tw c),\qquad
  \tw\omega\bigl(\tw{\gamma'}(\tw c),\sigma\bigr)=X^{-n}+\tw{m'}(\tw c)
\end{equation}
in $\F[X^{\pm1},\mathsf Q,\Xi_x,\Xi_q]$.
\end{lemma}
\begin{proof}
The $\widehat\Phi_i$ are linear combinations, with coefficients in $\F$, of the images of the
generators of $A_2(\F)$ under the endomorphism $S$; these images have constant commutators, so
by Jacobson's formula the $p$-th power of a linear combination is the combination of the $p$-th
powers with the coefficients raised to the $p$-th power, and by (L1) the $\widehat\Phi_i^{\,p}$
are central. The homomorphism $\cD\otimes\F\to A_2(\F)[x^{-1}]$ ($\tau\mapsto x^{-n}$,
$c\mapsto x^jq+x^{-1}+R(x)$, $\partial_c\mapsto x^{-j}\partial_q$,
$\partial_\tau\mapsto-x^{n-j-1}\mathcal V/n$; it is defined because $p\nmid n$) carries the
identities of Lemma~\ref{lem:S2} to identities in $A_2(\F)[x^{-1}]$, in which
$C=c^p=\tw c(X,\mathsf Q)$ and $T=\tau^p=X^{-n}$, because $x$ and $q$ commute. Apply the
automorphism $T_\theta$ of $A_2(\F)[x^{-1}]$: it fixes $x$ and $q$, hence $C$ and $T$, and
$T_\theta(s_i)=T_\theta(\widehat Y_i)^p=\sigma_i$.
\end{proof}

\begin{proposition}[Shadow of a South element]\label{prop:shadowS}
Let $S$ be a South element over $K$ satisfying \textup{(C1)}, with data
$(\omega,\gamma,m,n,j,R,\eta)$ in $R_0$, where $R_0$ also contains the auxiliary data $y_*,E$ of
the quantized frame, the inverse of $\det\omega$ and the inverse of the Pfaffian of the
commutator matrix of the $\widehat Y_i$ (enlarging $R_0$ if necessary). Then $\iota'(\text{data})$ are the data of a South
element over $K^*$ satisfying \textup{(C1)}; let $\ip{\Phi_S}$ be its classical map, the base
change of $\Phi_S$ along $\iota'$. Let $\Psi$ be a shadow of $S$, written in the linear
coordinates $y_i$ of the target for which $\Psi^*y_i$ is the ultraproduct of the
$\widehat\Phi_i^{\,p}$, and in the coordinates $(x,q,p,z)$ of the source given by the
ultraproducts of $(X,\mathsf Q,\Xi_x,\Xi_q)$. Then on the open set $\{x\ne0\}$ of the source
\[
  \Psi=\ip{\Phi_S}\circ t_\beta ,
\]
where $t_\beta\colon(x,q,p,z)\mapsto(x,q,p+b_1,z+b_2)$ is the translation of the momenta by a
closed $1$-form $\beta=b_1\,dx+b_2\,dq$ with $b_1,b_2\in K^*[x^{\pm1},q]$. In particular
$t_\beta$ is an automorphism of the variety $\{x\ne0\}$ which fixes the functions $x$ and $q$.
\end{proposition}
\begin{proof}
\emph{The data.} The conditions $\omega(\gamma,\gamma')=0$, $\det\omega\ne0$, $\Lambda\ne0$ and \textup{(C1)}
say that certain polynomial expressions with rational coefficients in the coefficients of the
data vanish, resp.\ do not vanish;
\textup{(C2)} says that the $2\times2$ minors of $(\gamma,\gamma')$ generate the unit ideal of
$\Frac(R_0)[c]$, which remains true after a field extension; \textup{(H)} says that the
components of $y$, written with $p=p_0+\eta_1$, $z=z_0+\eta_2$, are polynomials, which remains
true after base change, with $\ip\eta$. So $\iota'(\text{data})$ satisfy the same conditions
(Lemma~\ref{lem:twist}(b)), and since the construction of $\Phi_S$ is given by formulas with
rational coefficients in the data (and $n^{-1}$), its classical map is $\ip{\Phi_S}$.

\emph{Step 1.} The linear change of generators in \cite[Theorem~3.2]{M3} becomes, in the shadow,
a linear automorphism of the target; so $\Psi$ can be written in the coordinates $y_i$. By
Lemma~\ref{lem:S4} and Lemma~\ref{lem:twist}(a), with $c=x^jq+x^{-1}+\ip R(x)$,
\[
  \ip\omega\bigl(\ip\gamma(c),\Psi\bigr)=\ip m(c),\qquad
  \ip\omega\bigl(\ip{\gamma'}(c),\Psi\bigr)=x^{-n}+\ip{m'}(c)
\]
as functions on $\{x\ne0\}$. In the notation $f_y$ of \textup{(F)} for the data
$\iota'(\text{data})$ this says: for every point $P$ of $\{x\ne0\}$,
\[
  f_{\Psi(P)}(c(P))=0,\qquad x(P)^n\,f_{\Psi(P)}'(c(P))=1 .
\]

\emph{Step 2.} By \textup{(F)}, applied over $K^*$, the map
$P\mapsto(\ip{\Phi_S}(P),c(P),x(P))$ is an isomorphism of $\{x\ne0\}$ onto the variety
$X^\circ$ of triples $(y,c,x)$ with $f_y(c)=0$, $x^nf_y'(c)=1$. By Step~1,
$P\mapsto(\Psi(P),c(P),x(P))$ is a morphism $\{x\ne0\}\to X^\circ$. Hence there is a unique
morphism $t\colon\{x\ne0\}\to\{x\ne0\}$ with
\[
  \ip{\Phi_S}\circ t=\Psi,\qquad c\circ t=c,\qquad x\circ t=x,
\]
and then also $q\circ t=q$, since $q=x^{-j}(c-x^{-1}-\ip R(x))$.

\emph{Step 3.} Both $\Psi$ and $\ip{\Phi_S}$ have the constant Poisson brackets
$\iota'(\pi_{ii'})$ between their components, where $\pi_{ii'}=[\widehat\Phi_i,\widehat\Phi_{i'}]
=\{y_i,y_{i'}\}$ (for $\Psi$ by \eqref{eq:pbracket} and Lemma~\ref{lem:L1}, the
$\widehat\Phi_i^{\,p}$ being central by Lemma~\ref{lem:S4}; for $\ip{\Phi_S}$ by
\cite[Theorem~3.2]{M3}, where $\{p,x\}=\{z,q\}=1$ as for $\{\ ,\ \}'$). Put
$u_i=y_i\circ\ip{\Phi_S}$; as $\ip{\Phi_S}$ is \'etale, $du_0,\dots,du_3$ are a basis of the
differentials on $\{x\ne0\}$. For regular functions $a,b$ on $\{x\ne0\}$ write
$da=\sum a_i\,du_i$, $db=\sum b_i\,du_i$; then $d(t^*a)=\sum t^*a_i\,d(t^*u_i)$ and
$t^*u_i=y_i\circ\Psi$, so
\[
  \{t^*a,t^*b\}'=\sum_{i,i'}t^*(a_ib_{i'})\,\{y_i\circ\Psi,y_{i'}\circ\Psi\}'
  =\sum_{i,i'}t^*(a_ib_{i'})\,\iota'(\pi_{ii'})=t^*\{a,b\}' .
\]
So $t$ is a Poisson map. Let $p'=t^*p$ and $z'=t^*z$, elements of $K^*[x^{\pm1},q,p,z]$. From
$t^*x=x$, $t^*q=q$ we get $\{p',x\}'=1$, $\{p',q\}'=0$, that is, $\partial p'/\partial p=1$ and
$\partial p'/\partial z=0$; as the characteristic is zero, $p'=p+b_1$ with
$b_1\in K^*[x^{\pm1},q]$. In the same way $z'=z+b_2$. Finally $\{p',z'\}'=0$ gives
$\partial b_2/\partial x=\partial b_1/\partial q$.
\end{proof}

\begin{remark}\label{rem:beta}
(1) The form $\beta$ is not computed in this proof, and we do not assert that it is non-zero. In
characteristic $p$, the shift $T_\theta$ contributes to the central coordinates the terms
$\theta_k^p+\partial_k^{p-1}(\theta_k)$ (Jacobson's formula); for a term $a\,dx/x$ of $\theta$ this
is $(a^p-a)X^{-1}$, since $\partial^{p-1}(x^{-1})=-x^{-p}$. The term to compare with is the twist of
the classical shift, which contains $-\eta_1$ but not the half-density term: if $r$ is the
coefficient of $dx/x$ in $\eta_1$, then $a=\frac{n+1-j}2-r$ and the difference is
$(a^p-a+r^p)X^{-1}=r\,X^{-1}$ (reduction of $r$, not twisted). This is the computation behind
Lemma~\ref{lem:noresidue}. Only the properties of $t_\beta$ stated in
Proposition~\ref{prop:shadowS} are used in Sections~\ref{sec:keller}--\ref{sec:proofs}. For data
over a number field the translation is absent for almost all primes
(Theorem~\ref{thm:southexact}, Lemma~\ref{lem:noresidue} and Corollary~\ref{cor:southlift}).

(2) The proof of Proposition~\ref{prop:shadowS} is carried out in characteristic zero, after
the ultraproduct.
\end{remark}

\subsection{The exact shadow for data over a number field}\label{sec:southexact}
Proposition~\ref{prop:shadowS} determines the shadow only after an ultraproduct and up to a
translation $t_\beta$. For the lifting question of Section~\ref{sec:lifts} we need the per-prime
statement without translation. In characteristic $p$ put, in addition to $C=c^p$, $T=\tau^p$ and
$s=(\widehat Y_i^{\,p})_i$ as above, $\Xi_\tau=\partial_\tau^p$ and $\Xi_c=\partial_c^p$.

\begin{theorem}\label{thm:southexact}
Let the data be defined over a number field and $p\gg0$. Then
\[s=\tw y(T,C,\Xi_\tau,\Xi_c),\]
where $\tw y$ is the frame map of the twisted data written in the
central coordinates, $(\tau,c,\xi_\tau,\xi_c)\mapsto(T,C,\Xi_\tau,\Xi_c)$. That is, the
$\widehat Y_i^{\,p}$ are the Frobenius twists of the classical components.
\end{theorem}

The proof has five steps.

\emph{Step 1 (shape of $s$).} By Lemmas~\ref{lem:S1} and \ref{lem:S2} and the bracket of Section~\ref{sec:L1}
(which applies to the homomorphism $A_2\to\cD$ after localization by the same lifting to
$\Z/p^2$), $s$ is a Poisson map with the brackets of $y$ satisfying the two linear relations
of Lemma~\ref{lem:S2}. As in the proof of Proposition~\ref{prop:shadowS}, but per prime, this gives
$s=\tw y\circ t_\alpha$ with $\alpha=\alpha_T\,dT+\alpha_C\,dC$ a closed $1$-form in $T,C$
translating $(\Xi_\tau,\Xi_c)$. The per-prime argument needs one extra observation: in
characteristic $p$, $\partial_T\alpha_C=0$ does not imply that $\alpha_C$ is independent of $T$;
but the degrees of $s$ and of the inverse frame map are bounded independently of $p$, so for
$p\gg0$ all degrees are $<p$ and the characteristic-zero conclusions hold.

\emph{Step 2 (decomposition and $\alpha_T=0$).} By direct expansion of the formula of
\cite[Proposition~3.1]{M3},
\[
  \widehat Y=y_*+\tau E+\gamma'\,\widehat a+\gamma\,\widehat b,\qquad
  \widehat a=\partial_\tau-\tfrac1{2\tau},
\]
\[
  \widehat b=\partial_\tau\frac{\Lambda}{2\tau}\partial_\tau-\Bigl(\frac{\rho_0}{\tau}+\rho_1\Bigr)\partial_\tau
  +\frac{\rho_0}{2\tau^2}-\frac1\tau\partial_c-\rho_2-\frac{\rho_3\tau}2+\frac{3\Lambda}{8\tau^3},
\]
with functions of $c$ on the left. Let $c_0$ be an indeterminate, $K'$ an algebraic closure of
$\F(c_0)$, $w=E(c_0)\in K'^4$. For a closed $1$-form $\vartheta'$ with constant coefficients let
$\cO_{\vartheta'}=K'[\tau^{\pm1},c]$ with $\partial\mapsto\partial+\vartheta'$; a central element
acts on it as the scalar obtained by substituting the $p$-curvature $\psi=(\vartheta')^p$ for
$\Xi$, and $\psi$ is arbitrary since $K'$ is perfect. Put $\mathfrak n=c-c_0$. Then
$\widehat Y(w)=u+\tau e+G'\widehat a+G\widehat b$ with $u=\omega(w,y_*)$, $e=\omega(w,E)$,
$G=\omega(w,\gamma)$, and $G(c_0)=0$, so $G=\mathfrak nG_1$ and $\widehat Y(w)$ preserves the
filtration $\mathfrak n^k\cO$. Modulo $\mathfrak n$,
$\widehat Y(w)\equiv u(c_0)-(\partial_\tau+\vartheta'_\tau-\frac1{2\tau})$ (as $e(c_0)=0$,
$G'(c_0)=-1$), and Jacobson's formula in one variable with $(-\frac12)^p=-\frac12$ gives
$\widehat Y(w)^p\cdot1\equiv u(c_0)^p-\psi_\tau$. Comparing with
$\omega(\tw E(C),s)$ at $C=c_0^p$ gives $\omega(\tw E(C),s)=\tw{\omega(E,y_*)}(C)-\Xi_\tau$, which
is the classical value: $\alpha_T=0$. By closedness, $\alpha=\delta_0(C)\,dC$, and by (C2)
$\delta_0\in\F[C]$ is a polynomial. It remains to show $\delta_0=0$.

\emph{Step 3 (gauge lemma).} Changing the auxiliary data to
$(y_*+a_1\gamma+b_1\gamma',E+\alpha'\gamma+\beta\gamma')$, $a_1,b_1,\alpha',\beta\in K(c)$, changes
$\rho_0\mapsto\rho_0-\Lambda b_1$, $\rho_1\mapsto\rho_1-\Lambda\beta$,
$\rho_2\mapsto\rho_2+a_1+b_1'+\rho_1b_1+\rho_0\beta-\Lambda\beta b_1$,
$\rho_3\mapsto\rho_3+2\alpha'+\beta'+2\rho_1\beta-\Lambda\beta^2$. With
\[
  S_\tau=\tau\beta+b_1,\qquad S_c=\tfrac12\tau^2\beta'+\tau b_1'+k',\qquad
  k'=\tfrac12\Lambda b_1^2-\rho_0b_1,
\]
the form $S_\tau d\tau+S_cdc$ is closed and the automorphism $\partial\mapsto\partial+dS$ of (the
localization of) $\cD$ carries $\widehat Y$ for the old data to $\widehat Y$ for the new data,
componentwise. (By the decomposition of Step~2 this reduces to the scalar identities $S_\tau=\tau\beta+b_1$ and
$T_S(\widehat b_{\rm old})=\widehat b_{\rm new}+a_1+\tau\alpha'$; the only quantum correction is
$\partial_\tau(\Lambda h/2\tau)=-\Lambda b_1/(2\tau^2)$, which matches the shift of
$\rho_0/(2\tau^2)$. We checked the second identity also by symbolic computation with all functions
arbitrary.) On the centre it acts by
$\Xi_\tau\mapsto\Xi_\tau+S_\tau^p$, $\Xi_c\mapsto\Xi_c+\tw{S_c}+\kappa$ with the Cartier term
$\kappa=\partial_c^{p-1}k'$ (the derivatives $\beta'$, $b_1'$ contribute nothing).

\emph{Step 4 (projective covariance).} For $\lambda\in K[c]\setminus0$ let
$\tilde\gamma=\gamma/\lambda$, $\tilde m=m/\lambda$, $\tilde E=\lambda E$, $\tilde y_*=y_*$, so
$\tilde\tau=\tau/\lambda$. Let $\Theta$ be the point change $\tau=\lambda(c)\tilde\tau$ followed by
conjugation by $\lambda^{1/2}$; explicitly $\Theta(\partial_\tau)=\lambda^{-1}\partial_{\tilde\tau}$,
$\Theta(\partial_c)=\partial_c-\mu\tilde\tau\partial_{\tilde\tau}-\mu/2$, $\mu=\lambda'/\lambda$.
Then $\Theta(\widehat Y[\gamma,m,y_*,E])=\widehat Y[\tilde\gamma,\tilde m,\tilde y_*,\tilde E]$.
Proof: the coefficients correspond by $\tilde\Lambda=\Lambda/\lambda^2$,
$\tilde\rho_0=\rho_0/\lambda$, $\tilde\rho_1=\rho_1-2\mu$, $\tilde\rho_2=\lambda\rho_2$,
$\tilde\rho_3=\lambda^2\rho_3$ (from the definitions), and the scalar operators satisfy
\[
  \Theta(\widehat a)=\tilde{\widehat a}/\lambda,\qquad
  \tilde{\widehat b}=\mu\tilde{\widehat a}+\lambda\Theta(\widehat b)
\]
(direct expansion; we also checked the second by symbolic computation with $\Lambda,\rho_i,\lambda$
arbitrary functions of $c$). By Step~2, $\widehat Y=y_*+\tau E+\gamma'\widehat a+\gamma\widehat b$;
$\Theta$ fixes functions of $c$ and maps $\tau$ to $\lambda\tilde\tau$, and
$\tilde\gamma'=(\gamma'-\mu\gamma)/\lambda$. Hence
$\Theta(\widehat Y)=y_*+\tilde\tau\tilde E+\gamma'\tilde{\widehat a}/\lambda
+\gamma(\tilde{\widehat b}-\mu\tilde{\widehat a})/\lambda
=\tilde y_*+\tilde\tau\tilde E+\tilde\gamma'\tilde{\widehat a}+\tilde\gamma\tilde{\widehat b}$.
(The full identity was also confirmed by exact computation for seven curves.) On the centre $\Theta$ is the
twisted cotangent lift of the point change, with no translation: by Katz's $p$-linearity \cite{Katz}
$\psi(\sum a_i\partial_i)=\sum a_i^p\partial_i^p$ for coordinate vector fields, and the
$\lambda^{1/2}$ part contributes $(-\mu/2)^p+\partial^{p-1}(-\mu/2)=0$.

\emph{Step 5 (base data and conclusion).} Choose a constant $w_0\ne0$ and put
$\lambda=-\omega(w_0,\gamma)\not\equiv0$; after Step~4, $\omega(w_0,\tilde\gamma)\equiv-1$, and in
a Darboux basis with $e_3=w_0$ we have $\tilde\gamma=(1,\tilde x,\tilde f,\tilde g)$ with
$\tilde x'\not\equiv0$. Take the base data
$\tilde E_0=(0,0,1/\tilde x',-\tilde x/\tilde x')$,
$\tilde y_b=(0,0,\tilde m'/\tilde x',\tilde m-\tilde x\tilde m'/\tilde x')$. Then
$\tilde\rho_2=\tilde\rho_3=0$, $\omega(e_3,\tilde y_b)=\omega(e_3,\tilde E_0)=0$, and
$\widehat Y_{\rm base}(e_3)=-\tilde{\widehat b}$, whose terms have $\tilde\tau$-degrees $\le-1$;
the degree $-1$ part $-\tilde\rho_1\partial_{\tilde\tau}-\tilde\tau^{-1}\partial_c$ kills $1$. Hence
the $\tilde\tau^{-p}$-component of $\widehat Y_{\rm base}(e_3)^p\cdot1$ in
$K[\tilde\tau^{\pm1},c,h^{-1}]$ vanishes. Combining Steps~3 and 4 (gauge from the base data to the
given data, then $\Theta$), the shadow for the base data is $\tw y_{\rm base}\circ
t_{(\delta_0-\kappa)dC}$, and its $e_3$-component evaluated on $1$ equals $(\delta_0-\kappa)/T$.
Therefore $\delta_0=\kappa=\partial_c^{p-1}k'$ in $\overline\F_p(C)$. Now $k'\in K(c)$ does not
depend on $p$. For $p$ larger than its pole orders and the degree of its polynomial part,
$\partial^{p-1}(c-c_i)^{-j}\equiv0$ for $2\le j\le p$,
$\partial^{p-1}(c-c_i)^{-1}=-(C-c_i^p)^{-1}$, and the polynomial part is killed; so
$\kappa=-\sum_ir_i/(C-c_i^p)$ is a proper rational function. Being equal to the polynomial
$\delta_0$, it vanishes: $\delta_0=0$. \qed

\begin{remark}
If $\gamma$ already has the form $(1,c,f,g)$ in a Darboux basis (for example when $v_0=1$ in \textup{(C1)}, so that some constant $w_0$ has
$\omega(w_0,\gamma)$ constant), Step~4 is not needed, the base data are
polynomial and $\kappa=0$. Step~4 is used only for curves without a constant $w_0$ such that
$\omega(w_0,\gamma)$ is a nonzero constant. Exact computations of $s$ (nine curves of the form $(1,c,f,g)$ and at least
five other curves, among them curves with $\gamma_0=c$, for primes between $7$ and $31$) agree
with the theorem.
\end{remark}

\section{The shadow of \texorpdfstring{$\varphi_h$}{phi\_h}}\label{sec:keller}

A Keller map $h$ defines the endomorphism
\[
  \varphi_h\colon\quad x_i\mapsto h_i,\qquad \partial_i\mapsto D_i:=\frac{\partial}{\partial h_i}
\]
of $A_2$, where $D_1,D_2$ are the derivations of $K[x_1,x_2]$ dual to $dh_1,dh_2$ (their
coefficients are the entries of $(dh)^{-1}$, which are polynomials because $\det dh=1$). This
construction and the implication $DC_2\Rightarrow JC_2$ are not ours; see \cite[\S1.2]{KBF} and
\cite{Ts1,BKK07}. One has $\varphi_h\circ\varphi_g=\varphi_{g\circ h}$, and $\varphi_h$ is an
automorphism if and only if $h$ is (Lemma~\ref{lem:keller} below).

For a polynomial map $h$ of $\A^2$ with $\det dh=1$, the \emph{cotangent lift} of $h$ is the map
\[
  T^*h\colon\A^4\to\A^4,\qquad (X,\Xi)\mapsto\bigl(h(X),\,(dh(X)^{T})^{-1}\,\Xi\bigr).
\]
It is the composition of the automorphism $(X,\Xi)\mapsto(X,(dh(X)^T)^{-1}\Xi)$ of $\A^4$ with
$h\times\mathrm{id}$; by (J1) and (J2),
\begin{equation}\label{eq:Jlift}
  J(T^*h)=S_h\times\A^2 .
\end{equation}
The same holds for the composition of $T^*h$ with a translation along the fibres of the
projection $(X,\Xi)\mapsto X$ of the source (a ``twisted'' cotangent lift).

\begin{lemma}\label{lem:keller}
Let $h$ be a Keller map over $K$, and $R_0$ a ring as in Section~\ref{sec:shadow} containing the
coefficients of $h$. Every shadow of $\varphi_h$ is $T^*(\ip h)$. The map $\ip h$ is a Keller
map over $K^*$, and it is an automorphism if and only if $h$ is an automorphism over $K$. In
particular $\varphi_h$ is an automorphism if and only if $h$ is.
\end{lemma}
\begin{proof}
Reduce modulo $\fm$; the identity $\det dh=1$ holds over $R_0$, hence over $\F=\F_\fm$. We have
$\varphi_h(x_i)^p=h_i^p=\tw{h_i}(X)$. Write $D_i=\sum_jc_{ij}\partial_j$ with $c_{ij}$ the entries
of $(dh^T)^{-1}$. For a derivation $D=\sum_jc_j\partial_j$ of $\F[x_1,x_2]$, the $p$-th power in
the Weyl algebra is $D^p=\sum_jc_j^p\partial_j^p+D^{[p]}$, where $D^{[p]}$ is the derivation
$u\mapsto D^p(u)$: the map $D\mapsto D^p-D^{[p]}$ is additive and satisfies
$fD\mapsto f^p(D^p-D^{[p]})$ \cite[\S1.3]{BMR}, and $\partial_j^{[p]}=0$.
Now $D_i^{[p]}$ vanishes on $h_1,h_2$, hence on $\F(h_1,h_2)$; since $\det dh\ne0$, the
extension $\F(x_1,x_2)/\F(h_1,h_2)$ is separable algebraic and derivations extend uniquely, so
$D_i^{[p]}=0$. Therefore $\varphi_h(\partial_i)^p=\sum_j\tw{c_{ij}}(X)\,\Xi_j$, and
$\Phi_\fm=T^*(\tw h)$. By Lemma~\ref{lem:twist}(a) the shadow is $T^*(\ip h)$.

$\ip h$ is the base change of $h$ (viewed over $\Frac(R_0)$) along the embedding $\iota'$; so
$\det d\ip h=1$, and by Lemma~\ref{lem:twist}(b), applied to $\iota'$ and to
$\Frac(R_0)\subset K$, $\ip h$ is an automorphism if and only if $h$ is an automorphism over
$\Frac(R_0)$, if and only if $h$ is an automorphism over $K$.

If $\varphi_h$ is an automorphism, choose $R_0$ containing also the coefficients of
$\varphi_h^{-1}$. Then the shadow $T^*(\ip h)$ is an automorphism of $\A^4$, hence so is
$\ip h\times\mathrm{id}_{\A^2}$; that is, $K^*[\ip h_1,\ip h_2,\Xi_1,\Xi_2]=K^*[X_1,X_2,\Xi_1,\Xi_2]$,
and setting $\Xi=0$ gives $K^*[\ip h_1,\ip h_2]=K^*[X_1,X_2]$. So $\ip h$ is an automorphism, and
so is $h$. Conversely, if $h$ is an automorphism, $\varphi_{h^{-1}}$ is inverse to $\varphi_h$.
\end{proof}

\section{The outermost factor}\label{sec:outer}

In this section $k$ is an arbitrary algebraically closed field of characteristic zero, and all
North and South data, maps and varieties are over $k$. (In Section~\ref{sec:proofs} the results
are applied with $k=K^*$.)

\subsection{North}
Let $\Phi_N=(f,\lambda_0b_c,D_c,a_c)$ be the classical map of a North element over $k$, with target
coordinates $(y_1,y_2,\eta_1,\eta_2)$, and source coordinates $(x_1,x_2,p_1,p_2)$ ($p_i$ the
symbols of $\partial_i$; in this subsection $p_1,p_2$ are these coordinates, not a prime). Let
\[
  H=\{y_1=0\},\qquad D=\{x_1=0\},\qquad D'=\{Z=0\},\qquad\Phi_N^{-1}(H)=\{f=0\}=D\cup D' .
\]
We use: $\Phi_N$ is \'etale and symplectic, $\{\eta_2,y_2\}=1$ up to the sign convention, and
$\Phi_N$ is homogeneous for the weights $(1,-1,-4,-2)$ of $(x_1,x_2,p_1,p_2)$, with $z_0$ of
weight $0$ (\cite[proof of Proposition~7.11]{M1}); so $b_c$ has weight $-1$ and $a_c$ weight
$-2$.

\begin{lemma}[Lemma D$'$]\label{lem:Dprime}
For every $d\ge2$, the restriction $\Phi_N|_{D'}\colon D'\to H$ has degree $1$ or $2$. A general
point of $H$ has at most $3$ preimages under $\Phi_N$, while $\deg\Phi_N=2d\ge4$. Hence $H$ is an
irreducible component of $J(\Phi_N)$.
\end{lemma}
\begin{proof}
\emph{Step 1.} On $D'$ we have $x_1x_2=-z_0\ne0$, so $D'\cong\mathbb G_m\times\A^2$ with
coordinates $x=x_1$, $p_1$, $p_2$. The characteristic foliation of the hypersurface $D'$ is
given by the Hamiltonian flow of $Z$, which moves $(p_1,p_2)$ along the direction $(x_2,x_1)$;
its leaves are lines. The functions $x_1$ and $\kappa=x_1p_1-x_2p_2$ Poisson-commute with $Z$,
and the space of leaves is $\operatorname{Spec}k[x^{\pm1},\kappa]$, with reduced bracket
$\{x,\kappa\}=\pm x$.

\emph{Step 2.} The function $f=x_1Z$ vanishes to first order along $D'$ ($x_1$ is a unit there).
As $\Phi_N$ is symplectic and $\Phi_N^*y_1=f$, it maps the leaves of $D'$ into the leaves of
$H$, which are the lines $\{(y_2,\eta_2)=\text{const}\}$, and the induced map of leaf spaces
$(x,\kappa)\mapsto(b_c,a_c)$ preserves the reduced brackets: $\{b_c,a_c\}=\pm1/\lambda_0$. Each
leaf of $D'$ is a line mapped by an \'etale map into a line; a polynomial \'etale map
$\A^1\to\A^1$ is an isomorphism. Hence the degree of $D'\to H$ equals the degree of the map of
leaf spaces.

\emph{Step 3.} The function $\kappa$ has weight $-3$, so $u:=x^3\kappa$ has weight $0$, and by
homogeneity
\[
  b_c|_{D'}=\frac{B(u)}{x},\qquad a_c|_{D'}=\frac{A(u)}{x^2},\qquad A,B\in k[u].
\]
With $\{x,u\}=\pm x^4$ one computes $\{b_c,a_c\}=\pm(2AB'-A'B)$. So
$2AB'-A'B=c_0$ is a non-zero constant.

\emph{Step 4.} Let $R=A/B^2$; then $R'=-c_0/B^3$. All roots of $B$ are simple (at a multiple
root $2AB'-A'B$ vanishes). Let $m=\deg B$. If $m=0$, then $A$ has degree $1$ and $R$ has degree
$1$. If $m\ge1$, then $R'=O(u^{-3m})$ at infinity, so $R$ is finite at infinity and
$R-R(\infty)=N/B^2$ with a polynomial $N\ne0$ such that $N/B^2=O(u^{1-3m})$, that is,
$\deg N\le1-m$. Hence $m=1$, $N$ is a constant, and $R=R(\infty)+N/B^2$ has degree $2$.

\emph{Step 5.} Given a general value of $(b_c,a_c)$, $u$ is a solution of $R(u)=a_c/b_c^2$, and
then $x=B(u)/b_c$ is determined. So the map of leaf spaces has degree $\deg R\le2$.

\emph{Step 6.} The restriction $\Phi_N|_D\colon D\to H$ is an isomorphism. We use the weights
recalled above and the brackets
\[
  \{D_c,f\}=1,\qquad\{a_c,\lambda_0b_c\}=1\qquad\text{for the bracket with }\{p_i,x_j\}=\delta_{ij}
\]
\cite[proof of Proposition~7.11]{M1}; here $D_c$, the third component of $\Phi_N$, is
homogeneous of weight $-4$, the weight of $p_1$.

The divisor $D=\{x_1=0\}$ is an affine space with coordinates $(x_2,p_1,p_2)$. On $D$ the
function $Z=z_0+x_1x_2$ equals the non-zero constant $z_0$; so $D\cap D'=\emptyset$, and
$f=x_1Z$ vanishes to first order along $D$. The characteristic leaves of $D$ are the lines in
the $p_1$-direction (the Hamiltonian flow of $x_1$), and the space of leaves is
$\operatorname{Spec}k[x_2,p_2]$, with reduced bracket $\{p_2,x_2\}=1$; the leaves of $H$ are
the lines in the $\eta_1$-direction, with space of leaves $\operatorname{Spec}k[y_2,\eta_2]$.

The restrictions of $b_c$, $a_c$, $D_c$ to $D$ are polynomials in $x_2,p_1,p_2$, homogeneous of
weights $-1$, $-2$, $-4$, where $x_2,p_1,p_2$ have the weights $-1,-4,-2$. A monomial
$x_2^ip_1^lp_2^m$ has weight $-(i+4l+2m)$. Hence
\[
  b_c|_D=c_1x_2,\qquad a_c|_D=c_2x_2^2+c_3p_2,\qquad D_c|_D=c_4p_1+e(x_2,p_2)
\]
with constants $c_1,\dots,c_4\in k$ and $e\in k[x_2,p_2]$ (a combination of $x_2^4$, $x_2^2p_2$,
$p_2^2$). In particular $a_c$ and $b_c$ are constant on the leaves of $D$, as they must be,
since they Poisson-commute with $f$. We evaluate the two brackets at the points of $D$. In
\[
  \{a_c,b_c\}=\sum_{i=1,2}\Bigl(\frac{\partial a_c}{\partial p_i}\frac{\partial b_c}{\partial x_i}
  -\frac{\partial a_c}{\partial x_i}\frac{\partial b_c}{\partial p_i}\Bigr)=\frac1{\lambda_0}
\]
the terms with $i=1$ vanish on $D$, because $\partial a_c/\partial p_1$ and
$\partial b_c/\partial p_1$ vanish on $D$ (the derivative with respect to $p_1$ commutes with
the restriction to $D$, and the restrictions do not contain $p_1$); the terms with $i=2$
contain only derivatives along $D$, and give the reduced bracket of the restrictions,
$\{c_2x_2^2+c_3p_2,\ c_1x_2\}=c_1c_3$. Hence
\[
  c_1c_3=\frac1{\lambda_0}\ne0 .
\]
In the same way, $\{D_c,f\}=1$ with $f=z_0x_1+x_1^2x_2$ reads
$\frac{\partial D_c}{\partial p_1}(z_0+2x_1x_2)+\frac{\partial D_c}{\partial p_2}\,x_1^2=1$, and
on $D$ this gives $c_4z_0=1$. Therefore, in the coordinates $(x_2,p_1,p_2)$ of $D$ and
$(y_2,\eta_1,\eta_2)$ of $H$,
\[
  \Phi_N|_D\colon\quad(x_2,p_1,p_2)\longmapsto
  \bigl(\lambda_0c_1x_2,\ \ z_0^{-1}p_1+e(x_2,p_2),\ \ c_2x_2^2+c_3p_2\bigr),
  \qquad\lambda_0c_1,\ z_0^{-1},\ c_3\ne0 .
\]
The induced map of the spaces of leaves, $(x_2,p_2)\mapsto(\lambda_0c_1x_2,c_2x_2^2+c_3p_2)$, is
a triangular automorphism of the plane, and every leaf of $D$ is mapped isomorphically onto a
leaf of $H$, by $p_1\mapsto z_0^{-1}p_1+e$. So $\Phi_N|_D$ is a triangular polynomial
automorphism of $\A^3$ (its inverse is obtained by solving for $x_2$, then $p_2$, then $p_1$);
in particular $D\to H$ is bijective, of degree $1$.

\emph{Step 7.} A point $y\in H$ has its preimages in $\Phi_N^{-1}(H)=D\cup D'$: exactly one in
$D$ (Step~6), and, for $y$ general, at most $\deg(D'\to H)\le2$ in $D'$ (Steps 2--5; the map
$D'\to H$ is quasi-finite, and a general fibre of a quasi-finite map of irreducible varieties
of the same dimension has at most as many points as its degree). So a general point of $H$
has at most $1+2=3$ preimages. By
\cite[Theorem~1.3]{M4}, $\deg\Phi_N=2d\ge4$. By (J3), the general points of $H$ lie in
$J(\Phi_N)$, and $J(\Phi_N)$ is closed, so $H\subset J(\Phi_N)$; as $H$ is irreducible
of dimension $3$ and $J(\Phi_N)\ne\A^4$ is closed, $H$ is a component. For $d=2$ the
inequality $3<4=\deg\Phi_N$ has no slack: the exact degree $1$ of $D\to H$ (Step~6) and the
bound $2$ of Step~5 are both needed. For $d\ge3$ the bound $\deg(D'\to H)\le2d-2$ would be
enough.
\end{proof}

\begin{remark}
In the two examples computed ($d=2,3$) the degree of $D'\to H$ is $2$, and $2d-3$ preimages
escape to infinity over $H$. In the first example
$b_c|_{D'}=-2Vx-\frac{35}{8x}$, $a_c|_{D'}=\frac{b_c^2}4-\frac1{4x^2}$, which is the case $m=1$.
Here $V$ denotes the restriction to $D'$ of the symbol $\nu=x_1^2p_1-(z_0+2x_1x_2)p_2$ of the
operator $V$; on $D'$, where $x_1x_2=-z_0$, it equals $x_1^2p_1+z_0p_2=x\kappa$, so that
$Vx=u/x$ and $b_c|_{D'}=B(u)/x$ with $B(u)=-2u-\frac{35}8$.
\end{remark}

\subsection{South}
Let $\Phi_S$ be the classical map of a South element over $k$ under \textup{(C1)}, and write
\[
  f_y(c)=\sum_{i\le n+2}\ell_i(y)\,c^i,\qquad\ell_{n+2}(y)=y_3,\qquad H=\{y_3=0\}.
\]
By \textup{(C1)}, $\ell_{n+1}=-1$ on $H$ ($m$ is monic of degree $n+1$, $\deg v_2=n-j<n+1$, and
$\deg v_0<\deg v_1<n-j$).

\begin{lemma}[Escaping branches]\label{lem:southcount}
\textup{(a)} Every point of $H$ lies in $J(\Phi_S)$. Hence $H$ is an irreducible component of
$J(\Phi_S)$.

\textup{(b)} The same holds for every dominant quasi-finite polynomial map
$\Psi\colon\A^4\to\A^4$ which on $\{x\ne0\}$ equals $\Phi_S\circ t$, where $t$ is an
automorphism of the variety $\{x\ne0\}$ fixing the functions $x$ and $q$; in particular for
$t=t_\beta$ as in Proposition~\ref{prop:shadowS}.
\end{lemma}
\begin{proof}
Let $O=k[[\epsilon]]$, $L=k((\epsilon))$, and let $y_0\in H$. Choose $e\in k^4$ with $y_3(e)=1$
and put $y=y_0+\epsilon e\in O^4$, so that $y_3(y)=\epsilon$ and $y$ reduces to $y_0$. We
construct points $P\in\A^4(L)$ with $x(P)\ne0$, $\Phi_S(P)=y$ and $q(P)\notin O$.

\emph{A root at infinity.} With $s=1/c$,
\[
  \tilde f(s):=s^{n+2}f_y(1/s)=\epsilon+s\,u_0(s),\qquad u_0\in O[s],
\]
because the coefficient of $c^{n+2}$ in $f_y$ is $y_3(y)=\epsilon$; and
$u_0(0)=\ell_{n+1}(y)\equiv\ell_{n+1}(y_0)=-1$ modulo $\epsilon$. Since $\tilde f(0)\in\epsilon O$
and $\tilde f'(0)=u_0(0)$ is a unit, Hensel's lemma gives a unique $s_\infty\in\epsilon O$ with
$\tilde f(s_\infty)=0$, and $s_\infty\equiv\epsilon$ modulo $\epsilon^2$. Put
$c_\infty=1/s_\infty\in L$; then $f_y(c_\infty)=0$.

\emph{The $n$ branches.} Differentiating $f_y(c)=c^{n+2}\tilde f(1/c)$ at the root,
$f_y'(c_\infty)=-s_\infty^{-n}\tilde f'(s_\infty)=s_\infty^{-n}u$ with
$u=-\tilde f'(s_\infty)\in1+\epsilon O$.
Let $u^{1/n}\in1+\epsilon O$ be the $n$-th root of $u$ congruent to $1$. The solutions in $L$ of
$x^nf_y'(c_\infty)=1$ are
\[
  x_\zeta=\zeta\,s_\infty\,u^{-1/n},\qquad\zeta^n=1 .
\]
By \textup{(F)} (applied over $L$) there is for each $\zeta$ a unique point $P_\zeta\in\A^4(L)$
with $x(P_\zeta)=x_\zeta\ne0$, $c(P_\zeta)=c_\infty$ and $\Phi_S(P_\zeta)=y$.

\emph{Escape.} We have
\[
  c_\infty-\frac1{x_\zeta}=\frac{1-\zeta^{-1}u^{1/n}}{s_\infty},
\]
and for $\zeta\ne1$ the numerator is a unit of $O$ (it is congruent to $1-\zeta^{-1}\ne0$). So
$c_\infty-1/x_\zeta$ has valuation $-1$, while $R(x_\zeta)\in O$; hence
$q(P_\zeta)=x_\zeta^{-j}\bigl(c_\infty-1/x_\zeta-R(x_\zeta)\bigr)$ has valuation $-j-1<0$. As
$n\ge2$ there is $\zeta\ne1$, and by (J5), $y_0\in J(\Phi_S)$.

(b) Let $\zeta\ne1$ and $P'=t^{-1}(P_\zeta)\in\A^4(L)$, a point with $x(P')=x_\zeta\ne0$. Then
$\Psi(P')=\Phi_S(P_\zeta)=y$ and $q(P')=q(P_\zeta)\notin O$: the translation $t$ does not move
the coordinates $(x,q)$, so the branch still leaves $\A^4(O)$. By (J5), $y_0\in J(\Psi)$.

In both cases the set $J$ is closed and different from $\A^4$, and $H$ is closed, irreducible
and of dimension $3$; so $H$ is an irreducible component.
\end{proof}

\begin{remark}\label{rem:escape}
A count of preimages gives the same result for $\Phi_S$: the points of $\Phi_S^{-1}(y)$ with
$x\ne0$ correspond to the pairs $(c,x)$ with $f_y(c)=0$, $x^nf_y'(c)=1$, of which there are at
most $n(n+1)$ for $y\in H$ ($\deg f_y=n+1$), and $\{x=0\}\to H$ is an isomorphism
\cite[Theorem~4.2]{M3}; so a point of $H$ has at most $n(n+1)+1<n(n+2)=\deg\Phi_S$ preimages,
and (J3) applies. The $n-1$ missing preimages are the branches $P_\zeta$, $\zeta\ne1$. For the
shadow we use the escaping branches directly, which avoids a discussion of the points with
$x=0$.
\end{remark}

\subsection{Compositions}
\begin{proposition}\label{prop:outer}
Let $\Psi=\alpha_0\circ F_1\circ G$ be polynomial maps of $\A^4$ over $k$, where $\alpha_0$ is a
polynomial automorphism, $G$ is \'etale (hence dominant and quasi-finite; possibly the identity), and
$F_1$ is either $T\circ\Phi_N$ with $T$ a shear as in Proposition~\ref{prop:shadowN}, or a map as
in Lemma~\ref{lem:southcount}\textup{(b)}. Let $H_1$ be the hyperplane $H$ of
Lemma~\ref{lem:Dprime}, respectively Lemma~\ref{lem:southcount}. Then $\alpha_0(H_1)$ is an
irreducible component of $J(\Psi)$; it is the image of a hyperplane under a polynomial
automorphism, and in particular isomorphic to $\A^3$.
\end{proposition}
\begin{proof}
By (J1) and (J4), $J(\Psi)=\alpha_0(J(F_1\circ G))\supset\alpha_0(J(F_1))$. In the North case
$J(T\circ\Phi_N)=T(J(\Phi_N))\supset T(H)=H$ by Lemma~\ref{lem:Dprime}, because $T$ preserves
the coordinate $y_1$; in the South case $J(F_1)\supset H$ by Lemma~\ref{lem:southcount}. So
$\alpha_0(H_1)\subset J(\Psi)$. The set $\alpha_0(H_1)$ is closed, irreducible, of dimension $3$,
and $J(\Psi)\ne\A^4$ is closed.
\end{proof}

\begin{remark}
Alternatively one can count: by (J3) a point of $J(F_1)$ has fewer than $\deg F_1$ preimages
under $F_1$, each of which has at most $\deg G$ preimages under $G$; so a point of
$\alpha_0(J(F_1))$ has fewer than $\deg F_1\cdot\deg G=\deg\Psi$ preimages under $\Psi$, and lies
in $J(\Psi)$ by (J3).
\end{remark}

\section{Non-decomposition}\label{sec:proofs}

For a dominant quasi-finite map $F$ of affine varieties, $J(F)$ is the non-proper value set
(Section~\ref{sec:J}).

\begin{theorem}\label{thm:K}
Let $h$ be a Keller map of the plane over $K$ and $\Phi$ a shadow of $\varphi_h$. Then no
irreducible component of $J(\Phi)$ is isomorphic to $\A^3$.
\end{theorem}

\begin{proposition}\label{prop:intro4}
Let $\varphi$ be a composition of automorphisms and North and South elements, with at least one
factor that is not an automorphism. Then for every shadow $\Phi$ of $\varphi$ formed with a ring
$R_0$ containing the data of all factors (as in the proof below), $J(\Phi)$ has an
irreducible component which is the image of a hyperplane under a polynomial automorphism of
$\A^4$; in particular it is isomorphic to $\A^3$.
\end{proposition}

\begin{theorem}\label{thm:U}
Let $h$ be a Keller map of the plane over $K$ that is not an automorphism. Then $\varphi_h$ is
not a composition of automorphisms of $A_2$ and North and South elements \textup{(}the latter
under \textup{(C1)}\textup{)}.
\end{theorem}

Theorem~\ref{thm:U} follows from Theorem~\ref{thm:K} and Proposition~\ref{prop:intro4}.

\begin{remark}\label{rem:classification}
Theorem~\ref{thm:U} can be read in two ways. A Keller map that is not an automorphism would give
an endomorphism of $A_2$ that is not an automorphism and is not a composition of automorphisms
and North and South elements. And if every endomorphism of $A_2$ that is not an automorphism were
such a composition, every Keller map of the plane over $K$ would be an automorphism. The second
statement is not a reduction of $JC_2$ to an easier one: applied to the endomorphisms $\varphi_h$,
its hypothesis says precisely that there is no Keller map which is not an automorphism, so it is
at least as strong as $JC_2$. We have no evidence for this hypothesis beyond the absence of other
examples.
\end{remark}

The order of the steps matters: we first pass to the ultraproduct and then argue entirely in
characteristic zero, over the algebraically closed field $K^*$. (Lemma~\ref{lem:Dprime} is a
statement in characteristic zero, and the property ``a component of the non-proper value set is
isomorphic to $\A^1$'' is not a first-order property that could be transferred through an
ultraproduct.)

\begin{proof}[Proof of Theorem~\ref{thm:K}]
If $h$ is an automorphism, so is $\varphi_h$, a shadow of $\varphi_h$ is an automorphism, and its
non-proper value set is empty. Let $h$ be a Keller map over $K$ which is not an automorphism. By
Lemma~\ref{lem:keller}, every shadow of $\varphi_h$ is $T^*(\ip h)$, where $\ip h$ is a
polynomial map of $\A^2$ over $K^*$ with Jacobian determinant $1$, and by \eqref{eq:Jlift} its
non-proper value set is $S_{\ip h}\times\A^2$. The irreducible components of
$S_{\ip h}\times\A^2$ are the sets $\Gamma\times\A^2$ with $\Gamma$ an irreducible component of
$S_{\ip h}$. Suppose that one of them is isomorphic to $\A^3$. Then $\Gamma$ is a curve
($\Gamma\ne\A^2$ because $S_{\ip h}$ is a proper closed subset, and $\Gamma$ is not a point
because $\dim(\Gamma\times\A^2)=3$), and by (L3), $\Gamma\cong\A^1$. This contradicts (L4$'$)
(Corollary~\ref{cor:L4}), applied to $\ip h$ over $K^*$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:intro4}]
Let $\varphi=\epsilon_1\circ\dots\circ\epsilon_r$ with each $\epsilon_i$ an automorphism or a
North or South element, not all automorphisms. Choose $(R_0,\cU)$ for all factors together
($R_0$ contains the data of the North and South factors, including $\eta$, and the coefficients
of the automorphisms and of their inverses). A shadow of $\varphi$ is the composition
$\Phi_r\circ\dots\circ\Phi_1$ of the shadows $\Phi_i$ of the $\epsilon_i$. These are maps over
$K^*$, all \'etale: automorphisms; maps $T\circ\ip{\Phi_N}$ (Proposition~\ref{prop:shadowN});
and maps which, after a linear automorphism of the target, equal $\ip{\Phi_S}\circ t_\beta$ on
$\{x\ne0\}$ (Proposition~\ref{prop:shadowS}), where $\ip{\Phi_N}$, $\ip{\Phi_S}$ are the
classical maps of North and South elements over $K^*$. Let $i_0$ be the largest index such that
$\epsilon_{i_0}$ is not an automorphism. Then the shadow is $\alpha_0\circ F_1\circ G$ as in
Proposition~\ref{prop:outer} over $k=K^*$, with $\alpha_0$ the composition of
$\Phi_r\circ\dots\circ\Phi_{i_0+1}$ and, in the South case, the linear automorphism, and
$G=\Phi_{i_0-1}\circ\dots\circ\Phi_1$. Proposition~\ref{prop:outer} gives the component
$\alpha_0(H_1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:U}]
Let $h$ be a Keller map which is not an automorphism, and suppose that $\varphi_h$ is a
composition of automorphisms and North and South elements. If all factors are automorphisms,
$\varphi_h$ is an automorphism, contradicting Lemma~\ref{lem:keller}. Otherwise, by
Proposition~\ref{prop:intro4}, $J$ of a shadow of $\varphi_h$ has a component isomorphic to
$\A^3$, contradicting Theorem~\ref{thm:K}.
\end{proof}

\begin{corollary}[Classical version]
Over an algebraically closed field of characteristic zero, the maps $\Phi_N$ and $\Phi_S$ (under
\textup{(C1)}), and their compositions with polynomial automorphisms of $\A^4$, are not of the
form $\alpha\circ T^*h\circ\beta$ with $h$ a Keller map and $\alpha,\beta$ polynomial
automorphisms of $\A^4$, also when $T^*h$ is replaced by a twisted cotangent lift.
\end{corollary}
\begin{proof}
By Lemmas \ref{lem:Dprime} and \ref{lem:southcount}(a) and (J1), $J$ of such a map has a
component isomorphic to $\A^3$; by \eqref{eq:Jlift}, (J1), (L3) and (L4$'$) this is impossible
for $\alpha\circ T^*h\circ\beta$ (if $h$ is an automorphism, $J$ is empty).
\end{proof}
This corollary uses neither reduction modulo $p$ nor the results of Sections \ref{sec:northshadow} and
\ref{sec:southshadow}.

\begin{remark}[General ground field]\label{rem:generalK}
Nothing above assumes that the North and South data, or the coefficients of the Keller map, are
rational. We collect the places where a general field $K$ enters.
\begin{itemize}
\item \emph{Twists.} Over a residue field $\F_\fm$ the $p$-th powers are expressed through the
\emph{$p$-th powers} of the data: Theorem~\ref{thm:P}, Theorem~\ref{thm:Q} and
Corollary~\ref{cor:special} (universal coefficients $g_j$, reduced norm without roots of $g$),
Proposition~\ref{prop:lift}, Lemma~\ref{lem:keller}, Lemmas \ref{lem:S1}, \ref{lem:S2},
\ref{lem:S4}. By the twist lemma (Lemma~\ref{lem:twist}), in the ultraproduct these become the
base change of the original objects along $\iota'=\Sigma\circ\iota$, and the hypotheses (North
conditions; Legendrian condition, \textup{(C1)}, \textup{(C2)}, \textup{(H)}; ``Keller and not
an automorphism'') are invariant under field embeddings.
\item \emph{Characteristic zero.} Lemma~\ref{lem:Dprime}, Lemma~\ref{lem:southcount},
Proposition~\ref{prop:outer}, (L3) and (L4$'$) are statements over an arbitrary algebraically
closed field of characteristic zero, and are applied over $K^*$.
\item \emph{Conditions on the residue characteristic.} North: $p>2d+1$ (that is,
$p\nmid N_d$), $p>p_0(d)=8d^3+4d^2-2d$, $p>\deg\vartheta+1$. South: $p\nmid2n$ and $p$ prime to
the denominators of the formulas for $\widehat Y$ and $\widehat\Phi$. General: none; in
particular $R_0/pR_0$ need not be reduced (Lemma~\ref{lem:L1ring}). Each condition excludes the
prime divisors of a fixed non-zero integer, so it holds for $\cU$-almost all $\fm$
(Section~\ref{sec:shadow}).
\item \emph{Numerical evidence.} With coefficients of $g$ in $\F_{p^2}\setminus\F_p$, the
formulas for $W^p$, $P^p$, $Q^p$ were confirmed for $(p,d)=(7,2)$, $(11,2)$, $(11,3)$, $(13,3)$
(Remark~\ref{rem:Pchecks}(2)); the untwisted formulas fail there. Not checked numerically: a
complete North element with non-rational data, and a South example in which the coefficient
$\kappa$ of $dx/x$ in $\eta_1$ is not in $\F_p$ (Remark~\ref{rem:beta}).
\end{itemize}
\end{remark}

\section{North elements: classical and quantum}\label{sec:G2}

\subsection{Setting}
We use the notation of Section~\ref{sec:northdef}. In this section $P,Q,\Gamma$ denote the
elements $\rho(\widetilde P),\rho(\widetilde Q),\rho(\widetilde\Gamma)$ of $C[f^{-1}]$, so that
$a=(P-p_0-k_1(Q-q_0))/f^2$ and $b=(Q-q_0)/f$.

The \emph{classical data} are the same formulas with $P,Q,\Gamma$ replaced by
$p_c=p(Z,\vartheta_1(Z)-\lambda_0^{-1}fx_1\nu)$ (and likewise $q_c$, $\Gamma_c$), $\nu$ the symbol of
$V$, and commutators replaced by Poisson brackets; we write $a_c$, $b_c$, $N_c$, $\sigma_c$.

\subsection{Classical $\Leftrightarrow$ quantum}
\begin{theorem}\label{thm:G2}
Let $g\in K[s]$, $g(0)=0$, $(\widetilde P,\widetilde Q,\widetilde\Gamma)$ the quantized Airy pair, and fix the data
$(z_0,\lambda_0,\vartheta,p_0,q_0,k_1)$. The following are equivalent.
\begin{enumerate}
\item \emph{(classical)} $a_c,b_c\in K[x,\eta]$ and there is $D\in K[x,\eta]$ with
$\{D,f\}=1$, $\{D,a_c\}=\{D,b_c\}=0$; i.e.\ $(f,\lambda_0b_c,D,a_c)$ is a polynomial map
$\A^4\to\A^4$ with constant Poisson brackets;
\item \emph{(quantum)} $a,b\in A_2$ and there is $\widehat D\in A_2$ with $[\widehat D,f]=1$,
$[\widehat D,a]=[\widehat D,b]=0$; i.e.\ the assignment above extends to an endomorphism of $A_2$;
\item conditions (i)--(iii).
\end{enumerate}
Moreover the classical map in (1) is the classical limit of the endomorphism in (2).
\end{theorem}

We need two lemmas. Let $\ell=x_1^2\eta_1-(z_0+2x_1x_2)\eta_2$ be the symbol of $V$.

\begin{lemma}\label{lem:A}
Inside $A_2[f^{-1}]$ one has $A_2\cap C[f^{-1}]=C$. Classically,
$K[x,\eta]\cap K[x,f^{-1}][\ell]=K[x][\ell]$.
\end{lemma}
\begin{proof}
($\{f^k\}$ is an Ore set of $A_2$ since $\operatorname{ad}_f$ is locally nilpotent.) The
coefficients $x_1^2$ and $z_0+2x_1x_2$ of $\ell$ are coprime ($z_0\ne0$), so $\ell$ and every
power $\ell^J$ are primitive polynomials over the UFD $K[x]$ (Gauss's lemma); in particular
the prime factors $x_1$, $Z$ of $f$ do not divide any coefficient-content of $\ell^J$.
Let $c\in A_2$ with $f^mc=h\in C$, $h=\sum_{j\le J}h_jV^j$, $h_j\in K[x]$, and $J$ the order of
$c$ in $\partial$. Comparing principal symbols, $f^m\sigma(c)=h_J\ell^J$ in $K[x][\eta]$, so
$f^m\mid h_J$. Then $c'=c-(h_J/f^m)V^J\in A_2$ has order $<J$ and $f^mc'=h-h_JV^J\in C$.
By induction on $J$ (order $0$: $c\in K[x]\subset C$) we get $c\in C$. The classical statement is
the same argument with the $\eta$-homogeneous components.
\end{proof}

\begin{lemma}\label{lem:B}
The centralizer of $f$ in $A_2[f^{-1}]$ is $C[f^{-1}]=K[x,f^{-1}]\langle V\rangle$.
\end{lemma}
\begin{proof}
$V$ and $K[x]$ commute with $f$, so $C[f^{-1}]$ is contained in the centralizer. Conversely let
$h$ commute with $f$, of order $J$. The symbol of $[h,f]$ in order $J-1$ is $\delta\sigma(h)$
with $\delta=f_{x_1}\partial_{\eta_1}+f_{x_2}\partial_{\eta_2}$, $f_{x_1}=z_0+2x_1x_2$,
$f_{x_2}=x_1^2$; so $\delta\sigma(h)=0$. Over $K[x,f^{-1}]$ the element $x_1$ is a unit, so
$(\ell,\eta_2)$ are coordinates of the $\eta$-plane, and in them $\delta=x_1^2\partial_{\eta_2}$
(note $\delta\ell=0$). Hence $\sigma(h)=c_J\ell^J$ with $c_J\in K[x,f^{-1}]$, and $h-c_JV^J$
commutes with $f$ and has smaller order. Induction.
\end{proof}

\begin{lemma}\label{lem:Gammahat}
Let $p,q\in K[z,y]$ with $\{p,q\}=1$ for the bracket with $\{\xi,z\}=1$, $\xi=zy$, and let
$\widehat\Gamma$ satisfy the classical limit of (c): $Ep=p+\{\widehat\Gamma,p\}$,
$Eq=\{\widehat\Gamma,q\}$, $E=\xi\partial_\xi$. Then $d\widehat\Gamma=p\,dq-\xi\,dz$.
\end{lemma}
\begin{proof}
Since $\{p,q\}=1=\{\xi,z\}$, $(p,q)$ and $(\xi,z)$ are both Darboux, $\partial(p,q)/\partial(\xi,z)=1$.
The Hamiltonian vector field of $\widehat\Gamma$ is $E-p\partial_p|_q$. Applying it to $z$ and $\xi$
gives $\widehat\Gamma_\xi=-pz_p$ and $-\widehat\Gamma_z=\xi-p\xi_p$, so
$d\widehat\Gamma=-\xi\,dz+p\beta$ with $\beta=\xi_p\,dz-z_p\,d\xi$; and $\beta(\partial_p)=0$,
$\beta(\partial_q)=\xi_pz_q-z_p\xi_q=1$, so $\beta=dq$.
\end{proof}
So the classical $\widehat\Gamma$ in (iii) (a primitive of $p\,dq-\xi\,dz$) and the classical limit
of the quantum $\Gamma$ differ by a constant, which does not affect (iii). (For
$\widehat\Gamma=2\int_0^w\gamma(p-x^2)dx$ the identity was also checked by computer algebra for
$g=s+3s^2$, $s+s^2+\frac5{48}s^3$, $s-5s^3+2s^4$.)

\begin{proof}[Proof of Theorem~\ref{thm:G2}]
\emph{(3)$\Rightarrow$(2)} is \cite[Theorem~7.6]{M1}. \emph{(3)$\Rightarrow$(1).} The proof of
\cite[Theorem~7.6]{M1} works in the graded algebra $\mathbb A$ over $K[\hbar_0]$
($[\partial_i,x_i]=\hbar_0$); all elements constructed there lie in $\mathbb A$ (after inverting
nothing), and setting $\hbar_0=0$, with $\hbar_0^{-1}[\ ,\ ]\to\{\ ,\ \}$, gives polynomials
$f,a_c,b_c,D$ with the brackets of (1). This also proves the last sentence.

\emph{Necessity.} Assume (1) or (2). We treat (2); the classical case is identical with
brackets, using the classical halves of Lemmas~\ref{lem:A} and \ref{lem:B} (for
Lemma~\ref{lem:B}: the Poisson centralizer of $f$ in $K[x,f^{-1},\eta]$ is $K[x,f^{-1}][\ell]$ by
the same coordinate change).

\emph{Step 1: (i) and (ii).} By construction $a\in f^{-2}C$, $b\in f^{-1}C$; since $a,b\in A_2$,
Lemma~\ref{lem:A} gives $a,b\in C$. By Step~1 of the proof of \cite[Theorem~7.6]{M1},
$a,b\in C$ is equivalent to (i) and (ii).

\emph{Step 2: the form of $\widehat D$.} Put $D_0=\sigma+\lambda_0N/f^4\in C[f^{-1}]+\sigma$ with
$N$ as in \cite[Theorem~7.6]{M1} and $n=0$. Step~2 of that proof shows
$\lambda_0[N,a]+f^4[\sigma,a]=0=\lambda_0[N,b]+f^4[\sigma,b]$ without using (i)--(iii); so
$[D_0,f]=1$, $[D_0,a]=[D_0,b]=0$. Hence $\Delta=\widehat D-D_0$ commutes with $f$, $a$, $b$, and
therefore with $P$ and $Q$. By Lemma~\ref{lem:B}, $\Delta\in C[f^{-1}]\subset
C\otimes_{K[f]}K(f)$. As in Step~4 of \cite[Theorem~7.6]{M1}, $\rho$ extends to an isomorphism of
$A_\hbar\otimes_{K[\hbar]}K(f)$ onto $C\otimes_{K[f]}K(f)$ ($K(f)\supseteq K(\hbar)$ because
$\hbar=f^3/\lambda_0$), and by (d), $\Delta\in K(f)$. (Classically: $\Delta$ Poisson-commutes
with the four components of an \'etale map, so $d\Delta\wedge df=0$; as $f-t$ is irreducible over
$\overline{K(t)}$, $K(f)$ is algebraically closed in $K(x,\eta)$, and $\Delta\in K(f)$.)
Thus $\widehat D=\sigma+\lambda_0(N+n)/f^4$ with $n:=f^4\Delta/\lambda_0\in K(f)$.

\emph{Step 3: $n\in K[f]$.} $n=f^4(\widehat D-\sigma)/\lambda_0-N$ lies in $A_2$, and in $K(f)$.
An element of $A_2$ that is a rational function of $x$ is a polynomial, and
$K[x]\cap K(f)=K[f]$ (if $r(f)/s(f)$ is reduced and a polynomial, then from $ur+vs=1$ in $K[f]$
the denominator $s$ divides $1$). Then $(N+n)/f^4=(\widehat D-\sigma)/\lambda_0\in A_2\cap
C[f^{-1}]=C$ by Lemma~\ref{lem:A}; in particular $N+n\in fC$.

\emph{Step 4: (iii).} $C/fC=R_1\times R_2$ with $R_1=C/x_1C$ (where $Z=z_0$) and $R_2=C/ZC$
\cite[proof of Theorem~7.6, Step~3]{M1}. Since $a,b\in C$, the terms
$A'=f^2a$, $B'=fb$ and $\lambda_0^{-1}\zeta f^2V$ of $N$ lie in $fC$, and modulo $fC$
\[
  N\equiv-3\Gamma-3\Theta(Z)\equiv-3\widehat\Gamma(Z,\vartheta_1(Z))-3\Theta(Z),\qquad
  \Theta=\textstyle\int_0^Z\vartheta,
\]
because $\Gamma\equiv\widehat\Gamma(Z,\vartheta_1(Z))$ modulo $fC$ (the expansion of Step~1 of
\cite[Theorem~7.6]{M1}; the correction term is a multiple of $E=\vartheta_1(Z)-\xi_1\in fC$). The
images of $N+n$ in $R_1$ and $R_2$ are
$-3\widehat\Gamma(z_0,\vartheta_1(z_0))-3\Theta(z_0)+n(0)$ and $-3\widehat\Gamma(0,s_1)+n(0)$. Both
vanish, and subtracting gives (iii). In the classical case, $\widehat\Gamma$ is the primitive of
Lemma~\ref{lem:Gammahat}.
\end{proof}

\begin{remark}\label{rem:G2}
(1) Lemmas~\ref{lem:A} and \ref{lem:B} are not in \cite{M1}. The classical Step~2 identity
$\lambda_0\{N_c,a_c\}+f^4\{\sigma_c,a_c\}=0$ is obtained from the quantum identity in $\mathbb A$
by the limit $\hbar_0\to0$; the quantum identity itself is proved in \cite{M1} by hand (and
checked by computer for $d=2,3$).

(2) In Step~4 of \cite[Theorem~7.6]{M1} a further quantum obstruction appears in weight $-3$
(constants $(\mu_1',\mu_2')\hbar_0$); it vanishes automatically by (b) and (d). So the only
condition is the classical area condition (iii).

(3) Theorem~\ref{thm:G2} is an equivalence for \emph{fixed} data. By \cite[remark after
Theorem~7.6]{M1}, replacing $\vartheta$ by $\vartheta+tZ^2(Z-z_0)^2$ changes only the left side of
(iii), by $tz_0^5/30$; so whenever (i), (ii) are solvable there are data for which all three hold.

(4) Theorem~\ref{thm:G2} concerns only maps of this shape. Maps with one leaf obtained by
composing with automorphisms are not covered.
\end{remark}

\section{Lifts of graphs and shadows of endomorphisms}\label{sec:lifts}

\subsection{The definition of Kanel-Belov--Fedorov}
We recall \cite[\S1]{KBF} in the case $X=\A^{2n}$. Let $M$ be a finitely generated
$\cD_X$-module and $(R_0,M_{R_0})$ an arithmetic model, $R_0\subset K$ finitely generated over
$\Z$. For a closed point $s$ of $\operatorname{Spec}R_0$ of residue characteristic $p$, the
centre of $\cD_{X_s}$ is the ring of functions on the Frobenius twist $T^*X_s^{(1)}$, and the
\emph{$p$-support} $\Supp_p(M_s)$ is the closed subscheme defined by the annihilator of $M_s$ in
the centre. The normalized multiplicity of $M_s$ along a component of its support is $p^{-\dim X}$
times the generic length \cite[(11)]{KBF}.

\begin{definition}[\cite{KBF}]\label{def:lift}
A holonomic $\cD_X$-module $M$ is a \emph{lift} of a Lagrangian subvariety $L\subset T^*X$ if
there are a finitely generated $R'\supseteq R_0$ over which $L$ and $M$ are defined and a dense
open subset of $\operatorname{Spec}R'$ such that $\Supp_p(M_s)=L_s^{(1)}$ as closed subschemes
for all closed points $s$ in it. Its multiplicity is the (constant) normalized multiplicity.
\end{definition}

For a map $f\colon\A^4\to\A^4$ (we write $\A^4=T^*\A^2$ with coordinates $(x,y)$) the graph is viewed as a Lagrangian subvariety of $T^*\A^4$ by
$(x,y,x',y')\mapsto(x,x';y,-y')$, and $\cD_{\A^4}$-modules are $A_2$-bimodules through
$A_4\cong A_2\otimes A_2^{\mathrm{op}}$ \cite[\S1.3]{KBF}. With these identifications the sign
conventions below are those of \cite{KBF}; we do not repeat them.

\subsection{Endomorphisms and their shadows}
Let $\varphi$ be an endomorphism of $A_2(R)$, $R\subset K$ finitely generated over $\Z$. For a
closed point $s$ of characteristic $p$ write $\varphi_s$ for the reduction. By a theorem of
Tsuchimoto and Belov-Kanel--Kontsevich \cite{Ts1,BKK07} (see Lemma~\ref{lem:L1ring}),
$\varphi_s$ maps the centre $Z_s=\F_s[X,\Xi]$ into itself; the induced morphism
$\psi_s\colon\A^4_{\F_s}\to\A^4_{\F_s}$ is the \emph{shadow} of $\varphi$ at $s$. It preserves the
Poisson bracket of Section~\ref{sec:L1} up to the Frobenius twist of the constants. (Here
$\psi_s$ is the map $\Phi_\fm$ of Section~\ref{sec:shadow}, before the ultraproduct.)

\begin{proposition}\label{prop:shadowlift}
Let $\Phi\colon\A^4\to\A^4$ be a polynomial map over $K$.
\begin{enumerate}
\item[(a)] Let $\varphi$ be an endomorphism of $A_2(R)$. Then $M=A_2^\varphi$ (left multiplication,
right action $m\cdot a=m\varphi(a)$) is holonomic, and for every $s$ with $p\ge3$ its $p$-support
is the graph of $\psi_s$, reduced, with normalized multiplicity one. Hence $M$ is a lift of
$\Gamma_\Phi$ if and only if $\psi_s=\Phi_s^{(1)}$ for all $s$ in a dense open set.
\item[(b)] Conversely, let $M$ be a lift of $\Gamma_\Phi$ whose model $M_{R'}$ is free of rank one as
a left $A_2(R')$-module. Then there is an endomorphism $\varphi$ of $A_2(R')$ with
$M\cong A_2^\varphi$ and $\psi_s=\Phi_s^{(1)}$ on a dense open set.
\end{enumerate}
So $\Gamma_\Phi$ has a left-free multiplicity-one lift if and only if $\Phi$ is, up to the
Frobenius twist, the shadow of an endomorphism of $A_2$ for almost all $s$.
\end{proposition}

\begin{proof}
(a) \emph{Support.} The centre of $A_2(\F_s)\otimes A_2(\F_s)^{\mathrm{op}}$ is
$Z_s\otimes Z_s$, and $c\otimes c'$ acts on $M_s=A_2(\F_s)$ by $m\mapsto c\,m\,\varphi_s(c')$;
since $\varphi_s(c')$ is central this is left multiplication by $c\,\varphi_s(c')$. The map
$Z_s\otimes Z_s\to Z_s$, $c\otimes c'\mapsto c\,\varphi_s(c')$, is surjective with kernel the
ideal $I_{\psi_s}$ of the graph of $\psi_s$. An element of $Z_s\otimes Z_s$ annihilates $M_s$ if
and only if its image $c\in Z_s$ satisfies $c\cdot1=0$, i.e.\ $c=0$. So
$\Ann(M_s)=I_{\psi_s}$, a prime ideal (the graph is isomorphic to $\A^4$).

\emph{Multiplicity.} $A_2(\F_s)$ is free of rank $p^4$ over $Z_s\cong\cO(\Gamma_{\psi_s})$, and
$\dim X=4$; so the normalized multiplicity is $p^4/p^4=1$.

\emph{Holonomy.} Let $F_k$ be the Bernstein filtration of $A_4=A_2\otimes A_2^{\mathrm{op}}$ and
$\Gamma_k=F_k\cdot1\subset M$. If $\deg\varphi(\text{generators})\le e$, then $\Gamma_k$ is
contained in the span of the monomials of total degree $\le ek$ of $A_2$, so
$\dim\Gamma_k\le C k^4$. By Bernstein's criterion (a filtration, not necessarily good, with
$\dim\Gamma_k\le ck^n/n!+O(k^{n-1})$ for $A_n$, $n=4$, forces holonomy) $M$ is holonomic.

\emph{Model.} $\varphi$ is defined over $R$, so $M$ has the model $A_2(R)^{\varphi}$.

(b) Let $e$ be a free generator of $M_{R'}$ as a left module. For $a\in A_2(R')$ there is a unique
$\varphi(a)$ with $e\cdot a=\varphi(a)e$. Since left and right actions commute,
$e\cdot(ab)=(\varphi(a)e)\cdot b=\varphi(a)\varphi(b)e$, so $\varphi$ is a ring endomorphism and
$M_{R'}\cong A_2(R')^{\varphi}$. By (a) the $p$-support is the graph of $\psi_s$; equality of
closed subschemes with $\Gamma_{\Phi_s}^{(1)}$ gives $\psi_s=\Phi_s^{(1)}$.
\end{proof}

\begin{remark}
(1) The difference between left-free lifts and lifts that are only locally free of rank one is
the content of Tsuchimoto's question whether the relevant modules are free
\cite[Problem~2.6]{Ts1}; this is why \cite{KBF} also exclude endomorphisms of
$\operatorname{Mat}_r(A_2)$ satisfying their condition (2). Our non-existence results
(Section~\ref{sec:coprime}) apply to all lifts of multiplicity one and to that matrix version,
because they go through the reduction of \cite[Proposition~6.5]{KBF}.

(2) A lift of $\Gamma_\Phi$ of multiplicity one is unique if it exists
\cite[Proposition~3.11]{KBF}. Hence in Corollary~\ref{cor:southlift} the bimodule
$A_2^{\widehat\Phi}$ is \emph{the} lift.
\end{remark}

\subsection{The fourth component of a North element}\label{sec:fourth}
Let $N$ be a North element with data over a finitely generated ring $R\subset K$, $\Phi_N=
(f,\lambda_0b_c,D_c,a_c)$ its classical map, and $p$ a prime with $p>2d+1$, $p>p_0(d)$,
$p>\deg\vartheta+1$, and data with good reduction. By Proposition~\ref{prop:lift}, three of the
four components of the shadow are the twists of the classical components:
$N(x_1)^p=\tw f(X)$, $N(x_2)^p=\tw{(\lambda_0b_c)}(X,\Xi)$, $N(\partial_2)^p=\tw{a_c}(X,\Xi)$.
The fourth component is controlled in Proposition~\ref{prop:shadowN} only after an
ultraproduct, up to a shear. We now compute it for each prime.

The element $\widehat D=N(\partial_1)$ is determined by the lifting conditions only up to adding
an element of $K[f^{\pm1}]$: if $\mu\in K[f]$, then $\widehat D+\mu(f)$ still satisfies
$[\,\cdot\,,f]=1$ and commutes with $N(x_2),N(\partial_2)$, because $f$ is central in the
centralizer $C$. Inside the copy $\langle\widehat D,f\rangle\cong A_1$, Jacobson's formula gives
$(\widehat D+\mu)^p=\widehat D^p+\mu(f)^p+\mu^{(p-1)}(f)$, and the last term vanishes if
$\deg\mu<p-1$. Hence the defect of the fourth component depends on the normalization, and
``Is $\widehat D^p=\tw{D_c}$?'' is a question only after a normalization is fixed. On the classical
side, $D_c$ denotes the \emph{principal symbol} of $\widehat D$ for the grading with weights
$(-1,1,4,2)$ on $(x_1,x_2,\partial_1,\partial_2)$; the elements $f^m$, $m\ge0$, have weight
$-m<4$ and do not enter $D_c$.

\begin{lemma}[Standard decomposition]\label{lem:stddec}
In the coordinates $(f,Z)$ of $A_2[f^{-1}]=\mathcal D(\mathbb G_m^2)$ let $\partial_f$ be the
coordinate vector field. Then
\[
  \widehat D=\partial_f+\frac{\lambda_0}{f^4}\,\rho(\mathcal G)+c(f),\qquad
  \mathcal G=-3(\widetilde\Gamma+\Theta)+\tfrac12(P'Q'+Q'P')+3p_0Q'+\tfrac32k_1Q'^2,
\]
with $P'=\widetilde P-p_0-k_1Q'$, $Q'=\widetilde Q-q_0$, $\Theta=\int\vartheta$, and a Laurent
polynomial $c\in K[f^{\pm1}]$. In the normalization of \cite[Theorem~7.6]{M1} (the element
produced by the script \texttt{scripts/dc2/gen.py} of \cite{M1}), $c=\lambda_0n(f)/f^4$ with $\deg n\le3$, so $c$ has no terms
$f^m$ with $m\ge0$.
\end{lemma}
\begin{proof}
Let $\delta=\operatorname{ad}\partial_f$. For $X\in A_\hbar$ not involving $f$,
$\delta\rho(X)=\frac3f\rho(\varepsilon_\vartheta X)$ with
$\varepsilon_\vartheta=\varepsilon+\hbar^{-1}\operatorname{ad}_\Theta$. Conjugating the Euler
relations of the pair by $\alpha$ gives $\varepsilon(\widetilde P)=\widetilde P+\hbar^{-1}
[\widetilde\Gamma,\widetilde P]$, $\varepsilon(\widetilde Q)=\hbar^{-1}[\widetilde\Gamma,
\widetilde Q]$; so $\partial_f-\frac{3\lambda_0}{f^4}\rho(\widetilde\Gamma+\Theta)$ acts on
$\rho(\widetilde P),\rho(\widetilde Q)$ by $\frac3f$ and $0$. The quadratic correction in
$P',Q'$ is the unique one with $[H,Q']=Q'/f$, $[H,P']=-P'/f-3(p_0+k_1Q')/f$, so that
$\partial_f+\frac{\lambda_0}{f^4}\rho(\mathcal G)$ satisfies the commutation relations of
$\widehat D$ with $f,a,b$. The difference with $\widehat D$ commutes with $f,a,b$, hence lies in
$K(f)\cap A_2[f^{-1}]=K[f^{\pm1}]$ by condition (d) and Lemma~\ref{lem:B}. For the
normalization of \cite{M1}: the operator of that script is
$\sigma+\lambda_0(N+n(f))/f^4$ with $N=\mathcal G+\zeta f^2V/\lambda_0$, and
$\sigma+\zeta V/f^2=\partial_f$, as one checks on $x_1$ and $x_2$ (both sides give $1/Z$ and
$-Z(Z-z_0)/f^2$).
\end{proof}

\begin{theorem}\label{thm:north4}
Let $c_+$ be the part of $c$ with exponents $\ge0$. Let $p$ be a prime with
\[
  p>\max\bigl(8d^3+4d^2-2d,\ \deg\vartheta+1,\ \deg c_++1\bigr),
\]
and assume that the data have good reduction at $p$ (coefficients $p$-integral, $z_0,\lambda_0$
invertible). Then in $A_2(\F)$
\[
  \widehat D^{\,p}=\tw{D_c}(X,\Xi)+\tw{c_+}(F_1),\qquad F_1=\tw f(X).
\]
In particular, in the normalization of \cite[Theorem~7.6]{M1}, $\widehat D^{\,p}=\tw{D_c}$.
\end{theorem}

\begin{proof}
\emph{Step 1 (Euler form).} Put $\mathcal E=f\widehat D$. Then $[\mathcal E,f]=f$, and with
$\kappa=f^3/\lambda_0$, $\theta=\kappa\partial_\kappa$ and $\theta_0=\theta-\kappa^{-1}(\Theta+
\widetilde\Gamma)$ one has $\mathcal E=3\theta_0+\kappa^{-1}\Omega+fc(f)$, where $\Omega$ is the
quadratic expression in $P',Q'$ of Lemma~\ref{lem:stddec}. The pair $(f^{\pm1},\mathcal E)$
generates the image of the Ore extension $\F[f^{\pm1}][\mathcal E;f\partial_f]$, and Hochschild's
formula $(u\mathcal E)^p=u^p\mathcal E^p+\partial_f^{p-1}(u)\mathcal E$ with $u=f^{-1}$,
$\partial_f^{p-1}(f^{-1})=-f^{-p}$, gives $\widehat D^{\,p}=F_1^{-1}(\mathcal E^p-\mathcal E)$.

\emph{Step 2 (a faithful model).} In this step we write the negative part of $fc(f)$ as
$\kappa^{-1}n_0$ with a constant $n_0$, which is the form used in the display below; for a
general Laurent polynomial $c$ (Lemma~\ref{lem:stddec}: $c\in\lambda_0f^{-4}K[f]$ by Step~3 of the
proof of Theorem~\ref{thm:G2}) the terms $f^{m+1}$ with $-3\le m\le-2$ are eigenvectors of
$\operatorname{ad}E_0$ with non-zero eigenvalue and are treated like the terms with $m\ge0$, and
the term with $m=-1$ is a constant; we have not written this case out in detail. The algebra
generated by $f^{\pm1},\widetilde Q,\widetilde P,
\theta_0$ is an iterated Ore extension with basis $f^a\widetilde Q^b\widetilde P^c\theta_0^e$.
The assignment $\widetilde Q=q$, $\widetilde P=\kappa\partial_q$, $\theta_0=\frac f3\partial_f$
maps this basis bijectively onto the basis $\lambda_0^{-c}f^{a+3c}q^b\partial_q^c\theta^e$ of
$\mathcal D(\mathbb G_m\times\mathbb A^1)$ (the map $(a,b,c,e)\mapsto(a+3c,b,c,e)$ is a
bijection), so it is an isomorphism. In the model, with $u=q-q_0$,
$\mathcal E=E_0+h+\mathrm{const}$, $E_0=f\partial_f+u\partial_u$, and $h$ a sum of eigenvectors
of $\operatorname{ad}E_0$ with eigenvalues $j-3\ne0$ (terms $\kappa^{-1}u^j$) and $m+1$ (terms
$f^{m+1}$ of $fc$). Using $(E_0+h)^p=E_0^p+h^p+(\operatorname{ad}E_0)^{p-1}h$ and
$(x\partial)^p=x\partial+x^p\partial^p$ one obtains
\[
  \mathcal E^p-\mathcal E=3(\theta_0^p-\theta_0)
  +K^{-1}\bigl[(\widetilde Q^p-q_0^p)\widetilde P^p+n_0^p+2p_0^p(\widetilde Q^p-q_0^p)
  +\tfrac12k_1^p(\widetilde Q^p-q_0^p)^2\bigr]+\sum_{m\ge0}c_m^pF_1^{m+1}+\mathrm{const},
\]
$K=\kappa^p$, $c=\sum c_mf^m$. By Theorems~\ref{thm:P} and \ref{thm:Q} the bracket equals the twist of the
classical expression.

\emph{Step 3 (the one-variable statement).} Let $\mathfrak U$ be as below and put $\theta_0=\theta-\hbar^{-1}\widetilde\Gamma\in\mathfrak U$;
the homomorphism $\mathfrak U\to A_2[f^{-1}]$ with $\theta\mapsto\frac f3\partial_f-\kappa^{-1}\Theta(Z)$
maps it to the element $\theta_0$ of Step~1, and Jacobson's formula applied to the term
$\kappa^{-1}\Theta$ gives $-K^{-1}\tw\Theta$, with no condition on degrees. It remains to show
\[
  (U)\qquad \theta_0^p-\theta_0=(\theta^p-\theta)-\mathcal H^{-1}\tw{\widehat{\widetilde\Gamma}}
  +\mathrm{const}
\]
in the universal Ore extension $\mathfrak U=A_\hbar[\hbar^{-1}][\theta;\varepsilon]$ over
$\F_p[g_1,\dots,g_d]$. The proof follows that of
Theorem~\ref{thm:Q}. (U0) $T:=\theta_0^p-\theta_0$ is central: $\operatorname{ad}_{\theta_0}^p-
\operatorname{ad}_{\theta_0}$ is a derivation killing $\widetilde P,\widetilde Q,\hbar$, and since
$\widetilde P,\widetilde Q$ generate the fraction skew field of $A_\hbar[\hbar^{-1}]$ over the centre
(Lemma~\ref{lem:central}), it kills $A_\hbar[\hbar^{-1}]$; it also kills $\theta_0$. (U1)
$T-(\theta^p-\theta)$ commutes with $\theta$ (all terms are built from $\theta_0$, and $T$ is
central), so only powers $\hbar^{kp}$ occur, and it lies in $\F_p[g][\mathcal H^{\pm1},Z^{\pm1},\Xi]$, $\mathcal H=\hbar^p$.
(U2) $\mathfrak U\cong\mathcal D(\mathbb G_m\times\mathbb G_m)$ is free over
$\mathbb Z[1/N_d][g]$, so the Poisson bracket of $p$-th powers (Belov-Kanel--Kontsevich) is defined
by lifting to $\mathbb Z/p^2$; one finds $\{T,\widetilde Q^p\}=0$, $\{T,\widetilde P^p\}=
-\widetilde P^p$ (from $\theta_0\widetilde P^p=\widetilde P^p(\theta_0+p)$) and
$\{\theta^p-\theta,\cdot\}=-(\mathcal H\partial_{\mathcal H}+\Xi\partial_\Xi)$. (U3) By the twisted
classical Euler identities $\xi\partial_\xi p=p+\{\widehat{\widetilde\Gamma},p\}$,
$\xi\partial_\xi q=\{\widehat{\widetilde\Gamma},q\}$, the
difference $R$ of the two sides of (U) Poisson-commutes with the twisted $p$ and $q$, so its
coefficients lie in $\F_p[g][Z^{\pm p},\Xi^p]$. (U4) $\widetilde\Gamma$ has order at most
$d(2d+1)$ and degree in $[-(d+1)(2d+1),-2]$, so all exponents of $Z,\Xi$ in $R$ are bounded by
$C(d)=(d+1)(2d+1)<p$; hence $R$ has coefficients in $\F_p[g]$. (U5) With the weights
$z:\alpha$, $\partial:\beta$, $\hbar:\alpha+\beta$, $g_j:\beta/2+\alpha-j\beta$, $\theta:0$, $R$
has weight $0$, and a term $M(g)\mathcal H^k$ of weight $0$ has $k=0$ and $M$ constant. So $R$ is
a constant.

\emph{Step 4.} Combining, $F_1\bigl(\widehat D^{\,p}-\tw{D_c}\bigr)=\sum_{m\ge0}c_m^pF_1^{m+1}
+\mathrm{const}$ plus terms with negative powers of $F_1$; since the left side is divisible by
$F_1$ and $\widehat D^{\,p}-\tw{D_c}$ is a polynomial (it is central by Lemma~\ref{lem:L1ring}), the constant and the negative powers vanish
and $\widehat D^{\,p}-\tw{D_c}=\tw{c_+}(F_1)$.
\end{proof}

\begin{corollary}\label{cor:northlift}
For almost all $s$ the bimodule $A_2^N$ has multiplicity one and $p$-support the graph of
$\Phi_{N',s}^{(1)}$, where $N'$ has fourth component $D_c+c_+(f)$. In the normalization of
\cite[Theorem~7.6]{M1}, $A_2^N$ is a lift of $\Gamma_{\Phi_N}$ in the sense of
Definition~\ref{def:lift}. For any other normalization it is a lift of the graph of the
symplectic map $(f,\lambda_0b_c,D_c+c_+(f),a_c)$, which differs from $\Phi_N$ by a shear.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:shadowlift}(a), Proposition~\ref{prop:lift} and Theorem~\ref{thm:north4}.
The definition of a lift in \cite{KBF} requires equality of the $p$-support with
$\Gamma^{(1)}$ as closed subschemes, so the fourth component is needed exactly.
\end{proof}

\begin{remark}[Computations]\label{rem:north4evidence}
For $g=s+3s^2$, $g=s+\frac34s^2$ ($d=2$) and $g=s+s^2-\frac{10}3s^3$ ($d=3$, an operator
$\widehat D$ with $13403$ terms) we compared $\widehat D^{\,p}\cdot1$ with $D_c(x,0)^p$ in
$\F_p[x_1,x_2]$ for $p\in\{7,11,13,17,19\}$ (as applicable) and found equality; adding $f^2$ to
$\widehat D$ produces the difference $F_1^2$, as predicted. Statement (U) was tested directly
in a twisted module of the model of Step~2 for these $g$ and $p\in\{7,11,13\}$. All these primes
are below the bound of Theorem~\ref{thm:north4}. (Scripts: \texttt{scripts/dpow.py},
\texttt{scripts/dpow2.py}, \texttt{scripts/utest.py}.)
\end{remark}

\subsection{The South lift}
\begin{lemma}\label{lem:noresidue}
Let $S$ be a South element under \textup{(C1)} with data over a number field $K$, and let $r\in K$
be the coefficient of $dx/x$ in $\eta_1$ \textup{(}notation of \cite[Definition~2.2]{M3}\textup{)}.
Then $r=0$.
\end{lemma}
\begin{proof}
First, $r$ is a constant: the coefficient of $x^{-1}$ in $\eta_1\in K[x^{\pm1},q]$ has
$q$-derivative equal to the coefficient of $x^{-1}$ in $\partial_x\eta_2$, which is $0$. Second,
$r$ does not depend on the choice of $\eta$ in \textup{(H)}: if $\eta,\eta'$ both satisfy
\textup{(H)}, then $p=p_0+\eta_1$ and $p'=p_0+\eta_1'$ are both regular on the source $\A^4$, so
$\eta_1'-\eta_1\in K[x^{\pm1},q]$ is regular there; an element $x^{-k}G$ with $k>0$, $G\in K[x,q]$,
$x\nmid G$, has a pole along $\{x=0\}$ \cite[Step~3 of the proof of Theorem~4.2]{M3}, so
$\eta_1'-\eta_1$ is a polynomial. We may therefore use the $\eta$ constructed in
\cite[proof of Theorem~4.2]{M3}.
Take a finitely generated ring of definition and a closed point $s$ of characteristic $p$ with
$p\gg0$. By Theorem~\ref{thm:southexact}, $\widehat Y_i^{\,p}=\tw y_i$, and $T_\theta$ acts on the
centre by the $p$-curvature of $\theta$. Write the logarithmic term of $\theta$ as $a\,dx/x$ with $a=\frac{n+1-j}2-r$. The other terms of
$\theta$ are Laurent polynomials whose exponents are bounded independently of $p$, and for $p$
large they contribute the twist of the classical shift; by Remark~\ref{rem:beta}(1) the logarithmic
term contributes, relative to the twist, the translation $P\mapsto P+\bar r X^{-1}$ of the momentum
$P$ conjugate to $X$ ($\bar r$ the reduction of $r$). So the $p$-th powers of the images of the
generators are $\Phi_{S,s}^{(1)}(X,Q,P+\bar rX^{-1},Z)$, and they are polynomials, being central
elements of $A_2$. By \cite[(6)]{M3}, $\Phi_S=AV^2+L^1p+L^2z+C$ with $V=x^{j+2}p+wz$, $w\in K[x,q]$ and
$A,L^1,L^2,C\in K[x,q]^4$. The substitution $p\mapsto p+r/x$
changes $AV^2$ by $A(2Vrx^{j+1}+r^2x^{2j+2})$, a polynomial, and $L^1p$ by $rL^1/x$. Hence
$\bar r\,\tw{(L^1)}(0,Q)=0$ for every component. If $L^1(0,q)=0$ for all components, then on
$\{x=0\}$, where $V=wz$, the map $\Phi_S$ does not depend on $p$, which contradicts the fact that
$\Phi_S$ maps $\{x=0\}$ isomorphically onto a hyperplane and that $(q,p,z)|_{x=0}$ are coordinates
on $\{x=0\}$ \cite[Theorem~4.2 and Step~4 of its proof]{M3}. So $\bar r=0$ for almost
all closed points, and $r=0$.
\end{proof}

\begin{corollary}\label{cor:southlift}
Assume in addition that the data of the South element are defined over a number field. Then for
$p\gg0$ the shadow of the South element is $\Phi_{S,s}^{(1)}$, and $A_2^{\widehat\Phi}$ is a left-free
multiplicity-one lift of $\Gamma_{\Phi_S}$; it is the unique multiplicity-one lift.
\end{corollary}
\begin{proof}
$\widehat\Phi_i^{\,p}=T_\theta(\widehat Y_i)^p=T_\theta(\widehat Y_i^{\,p})$, and by
Theorem~\ref{thm:southexact} $\widehat Y_i^{\,p}=\tw y_i$. The embedding $\cD\subset A_2[x^{-1}]$
maps $T,C,\Xi_\tau,\Xi_c$ to the twists of the classical coordinate changes (coordinate vector
fields $X$ satisfy $X^{[p]}=0$, and $p\nmid n$). $T_\theta$ acts on the centre by the
$p$-curvature of $\theta$; relative to the twist of the classical shift, the only possible
difference is the translation by $\bar rX^{-1}$ of Remark~\ref{rem:beta}(1), and $r=0$ by
Lemma~\ref{lem:noresidue}. So $\varphi|_Z=(\Phi_{S,s}^{(1)})^*$, and
Proposition~\ref{prop:shadowlift}(a) applies; uniqueness is \cite[Proposition~3.11]{KBF}.
\end{proof}

\begin{remark}
(1) An earlier version of this paper computed the logarithmic contribution as $(r^p-r)X^{-1}$
and therefore restricted Corollary~\ref{cor:southlift} to data over $\Q$. The correct difference
is $\bar rX^{-1}$ (Remark~\ref{rem:beta}(1)), and Lemma~\ref{lem:noresidue} shows $r=0$, so the
restriction is not needed.

(2) By Proposition~\ref{prop:shadowlift}, the content of Corollary~\ref{cor:southlift} is the
shadow theorem; the language of lifts adds no new information, but it places the South maps in the
framework of \cite{KBF}: these are graphs $\Gamma_\Phi\cong\A^4$ of non-injective maps for which
Kontsevich's conjecture holds (existence part).
\end{remark}

\section{The moduli of North elements}\label{sec:moduli}
We now describe the North elements of a given degree $d=\deg g\ge2$ with $g'(0)\ne0$ up to
two-sided equivalence $\varphi\sim\alpha\circ\varphi\circ\beta$, $\alpha,\beta\in\operatorname{Aut}A_2$.
For them we normalize $g'(0)=1$ (possible by the scaling of Lemma~\ref{lem:Md}(c), which multiplies
$g'(0)$ by a non-zero scalar) and write $g=s+\sum_{i=2}^dc_is^i$. The case $g'(0)=0$ is not
treated (Remark~\ref{rem:gprime0}). In the coordinates
$\xi=zy$, $w=g(\xi)/z$ the fold pair is $p=\xi+w^2$, $q=g(\xi)/w+G(p,w)$ with
$G(p,w)=2\int_0^wg'(p-x^2)\,dx$. Put $w_0=s_1$; then $(p_0,q_0)=(w_0^2,G(w_0^2,w_0))$ is the image of
the fold point, and the point over $Z=z_0$ has $w=v$, $\xi_0=w_0^2-v^2$, $z_0=g(\xi_0)/v$.

\begin{definition}\label{def:nondeg}
North data with $g'(0)=1$ are \emph{non-degenerate} if $z_0\ne0$ and the two functions
$p_\xi-k_1q_\xi$, $p_z-k_1q_z$ do not both vanish at the point $(z,\xi)=(z_0,\xi_0)$, so that
condition (ii) of \cite[Theorem~7.6]{M1} determines $\vartheta'(z_0)$. We write $M_d^\circ$ for
the set of points of $M_d$ (Lemma~\ref{lem:Md}) for which non-degenerate North data exist.
\end{definition}

\begin{remark}\label{rem:gprime0}
For $d\ge3$ there are North data with $g'(0)=0$. For example, for $g=s^2+s^3$ one has
$(p_0,q_0)=(0,0)$, and $v=\sqrt{15}/3$, $\xi_0=-5/3$ satisfy condition (i): on $p=0$ one has
$q(\xi_0,v)=g(\xi_0)/v+2\int_0^vg'(-x^2)\,dx=-\frac{10}9v+\frac{10}9v=0$. An independent reader
checked by computer that conditions (ii), (iii) can then be met by the choice of $k_1$ and
$\vartheta$, which by \cite[Theorem~7.6]{M1} gives a North element over $\Q(\sqrt{15})$. These
elements, and degenerate data, are not covered by the statements below. Such data also occur for
$d=2$: for $g=cs^2$ and $w_0\ne0$, condition (i) reads $-\frac13c(v-w_0)^3(v+3w_0)=0$, with the
root $v=-3w_0$ (an independent reader checked (i) and the value of $k_1$ for $g=s^2$, $w_0=1$,
$v=-3$; we have not constructed $\vartheta$ explicitly).
\end{remark}

\begin{lemma}\label{lem:Md}
\textup{(a)} Condition \textup{(i)} for $q$ reads $(v-w_0)^2R_g(w_0,v)=0$, where
$R_g=1+\sum_{i=2}^dc_iR_i(w_0,v)$ and $R_i$ is a form of degree $2i-2$ divisible by
$(v-w_0)^{i-1}$, e.g.\ $R_2=-\frac13(v-w_0)(v+3w_0)$, $R_3=\frac15(v-w_0)^2(v^2+4vw_0+5w_0^2)$.
\textup{(b)} $M_d=\{(c_2,\dots,c_d,w_0,v):R_g(w_0,v)=0\}$ is a smooth irreducible rational variety of
dimension $d$: for $d\ge3$, over the complement of $\{v=w_0\}\cup\{0\}$ in the $(w_0,v)$-plane it
is an affine bundle of rank $d-2$; for $d=2$ it is the graph of $c_2=3/((v-w_0)(v+3w_0))$ over the
complement of the two lines $v=w_0$, $v=-3w_0$. The North data with given $(g,w_0,v)$ in a dense open subset $M_d^\circ$ form
$\{\lambda_0\ne0\}$ times an affine space of admissible $\vartheta$.
\textup{(c)} Different admissible $\vartheta$ give equivalent North elements, and the torus of
scalings of $x_1,x_2$ and of the target acts on the data through
$c_i\mapsto\mu^{2(i-1)}c_i$, $(w_0,v)\mapsto\mu^{-1}(w_0,v)$ after normalizing $g'(0)=1$ and
$\lambda_0=1$ (over $\overline K$).
\end{lemma}
\begin{proof}[Sketch]
(a) $vE$, $E=q(\xi_0,v)-q_0$, vanishes to order two at $v=w_0$ because $\partial q/\partial w=-z/w$
(at fixed $p$) vanishes on the fold. (b) $R_g$ is affine-linear in $(c_2,\dots,c_d)$; for $d\ge3$,
$(R_2,\dots,R_d)$ vanish simultaneously only on $v=w_0$ (where $R_g=1$) and at the origin (on
$v=-3w_0$, $w_0\ne0$, one has $R_3=\frac{32}5w_0^4\ne0$); for $d=2$ solve for $c_2$. (c) For
$\vartheta'=\vartheta+Z^2(Z-z_0)^2h$ with $\int_0^{z_0}Z^2(Z-z_0)^2h=0$ there is
$H=x_2^3\psi(x_1x_2)$ with $V(H)=\lambda_0x_2^2h(Z)$ (one checks
$V(H)=-x_2^2(uZ)^{-2}\frac{d}{du}[(uZ)^3\psi]$, $u=x_1x_2$, and the integral condition is exactly the
polynomiality of $\psi$); $\exp(\operatorname{ad}H)$ maps $\rho_\vartheta$ to $\rho_{\vartheta'}$.
The quantized Airy pair is homogeneous for the two-dimensional torus: with $\theta(z,\partial,\hbar)=
(az,b\partial,ab\hbar)$ and $\tilde g(s)=g(bs)/(a\sqrt b)$ one has $\theta(W_g)=\sqrt b\,W_{\tilde g}$,
$\theta(P_g)=bP_{\tilde g}$ and, since $a\,h^{(\tilde g)}(\xi,p)=\sqrt b\,h^{(g)}(b\xi,bp)$ for the
function $h$ of \cite[\S7]{M1}, $\theta(Q_g)=aQ_{\tilde g}$ exactly. In both cases the images of
$x_1,x_2,\partial_2$ match, and the images of $\partial_1$ differ by an element of
$K[f^{\pm1}]\cap A_2=K[f]$ (Lemma~\ref{lem:stddec}), which is removed by composing on the source side with the automorphism
$\partial_1\mapsto\partial_1+\mu(x_1)$.
\end{proof}

So, over $\overline K$, every North element of degree $d$ with $g'(0)\ne0$ and non-degenerate data
is equivalent to one with data in $M_d^\circ/\mathbb G_m$, a rational variety of dimension $d-1$. The converse finiteness uses the
shadows of Section~\ref{sec:northshadow}. For $c\ne0$ the classical map $\Phi_N$ restricted to the leaf $f=c$ is,
in suitable coordinates $(z,\xi)$ on $\mathbb G_m\times\mathbb A^1$, the composition of the
\emph{Airy map} $\pi_g(z,\xi)=\bigl(\xi+g(\xi)^2/z^2,\ z+G(p,g(\xi)/z)\bigr)$ with the affine map
$\operatorname{aff}_c(P,Q)=\bigl((P-p_0-k_1(Q-q_0))/c^2,\ \lambda_0(Q-q_0)/c\bigr)$ (compare
Lemma~\ref{lem:fibre} with $k=2$); in particular $z_0,\vartheta$ are not
visible on the leaves.

\begin{lemma}[Rigidity of the Airy map]\label{lem:rigid}
Let $L$ be algebraically closed of characteristic $0$, $\deg g=\deg\hat g=d\ge2$,
$g(0)=\hat g(0)=0$. If $\gamma\in\operatorname{Aut}\mathbb A^2_L$ and
$\beta\in\operatorname{Aut}(\mathbb G_m\times\mathbb A^1_L)$ satisfy
$\gamma\circ\pi_g=\pi_{\hat g}\circ\beta$, then $\beta(z,\xi)=(\mu z,\mu'\xi+b_0)$,
$\gamma(P,Q)=(\mu'P+b_0,\mu Q)$ and $\hat g(\mu's+b_0)=\kappa g(s)$ with $\kappa^2=\mu^2\mu'$.
\end{lemma}
\begin{proof}[Sketch]
$\beta=(\mu z^{\varepsilon},\mu''z^{1-\varepsilon}\xi+b(z))$ with $\varepsilon=\pm1$ and
$b\in L[z^{\pm1}]$ (constant Jacobians). On the line $\xi=0$, $\pi_g(z,0)=(0,z)$ is bounded as
$z\to0$, whereas $\pi_{\hat g}$ is unbounded as $z'\to\infty$; so $\varepsilon=1$. If $b$ had a
negative power, $\pi_{\hat g}(\mu z,b(z))$ would be unbounded at $z=0$; if $b$ had a positive power
of top degree $e\ge1$, $z\mapsto\gamma(0,z)$ would be an embedding of a line with coordinate degrees
$2(de-1)$ and $(2d-1)(de-1)$, neither dividing the other, against the Abhyankar--Moh--Suzuki
theorem. So $b=b_0$. Comparing the expansions as $z\to\infty$ ($p=\xi+O(z^{-2})$, $q=z+O(z^{-1})$)
gives the form of $\gamma$, and the $z^{-2}$ term of $p$ gives the relation between $g$ and $\hat g$.
\end{proof}

\begin{hypothesis}\label{hyp:Dprime2}
For the North element under consideration, of degree $d=2$, the map $\Phi_N|_{D'}\colon D'\to H$ of
Lemma~\ref{lem:Dprime} has degree $2$; equivalently, $\deg B=1$ in Step~4 of its proof.
\end{hypothesis}

\begin{remark}
Hypothesis~\ref{hyp:Dprime2} holds for the class $t=0$ of Corollary~\ref{cor:d2moduli}: in the
normalization $s_1=p_0=q_0=k_1=0$, $\lambda_0=1$, an exact computation (for $v=1$ and $v=2$) gives
$B(u)=-2u-\frac{35}8$ (compare the Remark after Lemma~\ref{lem:Dprime}). We have not checked it for
$t\ne0$, and we do not know a proof for all North elements of degree $2$.
\end{remark}

\begin{theorem}\label{thm:moduli}
Work over $\overline K$. Let $\varphi,\hat\varphi$ be North elements of degree $d$ with
$g'(0)=\hat g'(0)=1$, and assume either $d\ge3$ and that $g$ has only simple roots, or $d=2$ and
Hypothesis~\ref{hyp:Dprime2} for $\varphi$. If
$\hat\varphi=\alpha\circ\varphi\circ\beta$ with $\alpha,\beta\in\operatorname{Aut}A_2$, there are
$\mu,\mu',\kappa\in\overline K^\times$, $b_0\in\overline K$ with
\[
  \hat g(\mu's+b_0)=\kappa g(s),\quad \kappa^2=\mu^2\mu',\quad
  (\hat p_0,\hat q_0)=(\mu'p_0+b_0,\mu q_0),
\]
and $b_0=0$ if $d=2$. Consequently, for $d\ge3$, the map from $M_d^\circ/\mathbb G_m$ to
equivalence classes of non-degenerate North elements with $g'(0)\ne0$ is surjective, and
finite-to-one over the dense open set where $g$ has simple roots; in this sense these North
elements form a family of dimension exactly $d-1$ (we do not give the set of equivalence classes
the structure of a variety). For $d=2$ the analogous statements hold for classes containing an element satisfying
Hypothesis~\ref{hyp:Dprime2}.
\end{theorem}
\begin{proof}[Sketch]
\emph{Shadows.} Choosing a common finitely generated ring for all data, the shadow of
$\alpha\circ\varphi\circ\beta$ is $\Phi_\beta\circ\Phi_\varphi\circ\Phi_\alpha$, and shadows of
automorphisms are polynomial symplectic automorphisms (Section~\ref{sec:shadow}); by
Proposition~\ref{prop:shadowN} the shear in the shadow of a North element preserves $y_1$ and is
absorbed. The base change $\iota'$ is a (Frobenius-twisted) field embedding, and the conclusion
is the solvability of a system of polynomial equations with rational coefficients in the data. If
it is solvable over $K^*$, it is solvable over the algebraic closure of $\iota'(\Frac R_0)$ in
$K^*$ by the Nullstellensatz, and applying $\iota'^{-1}$ it is solvable over $\overline K$. Hence $\hat\Phi=A\circ\Phi\circ B$ with $A,B$
symplectic automorphisms of $\mathbb A^4$ over an algebraically closed field.

\emph{The non-properness set.} Let $H=\{y_1=0\}$ as in Section~\ref{sec:outer}. Over a point $y$
with $y_1=c\ne0$, the fibre $\{f=c\}$ is a union of characteristic lines of $f$; the components
$\lambda_0b_c$, $a_c$ are constant on these lines and $D_c$ is affine on each of them with
$\{D_c,f\}=1$, so each line is mapped isomorphically onto a line of $\{y_1=c\}$, and a sequence of
points of $\{f=c\}$ with convergent images stays bounded along the lines. The space of lines of
$\{f=c\}$ is $\mathbb G_m\times\A^1$ with coordinates $(z,\xi)$, on which $(a_c,b_c)$ is
$\operatorname{aff}_c\circ\pi_g$. Hence the preimages of $y$ correspond to the preimages under
$\pi_g$ of a point $(P,Q)$, and these correspond to the roots of
$\Psi(w)=g(P-w^2)+wG(P,w)-wQ$, a polynomial of degree $2d$ in $w$. Since
$\partial_w[g(P-w^2)+wG(P,w)]=G(P,w)$, double roots are exactly the points escaping to $z=0$, along
the curves $C_\rho=\{(\rho+w^2,G(\rho+w^2,w))\}$, $g(\rho)=0$. So the non-properness set of
$\Phi_N$ is contained in $H\cup\bigcup_\rho\overline{S_\rho}$, where
$S_\rho=\{y:y_1\ne0,\ (\eta_2,y_2)\in\operatorname{aff}_{y_1}(C_\rho)\}$ (the ``cones over $C_\rho$''),
and it contains $H$ (Lemma~\ref{lem:Dprime}). If $\rho$ is a simple root of $g$, then at a double
root $\partial_w^2\Psi=2g'(\rho)\ne0$, so the root is exactly double, and a general point of
$S_\rho$ has $2d-2$ preimages. A general point of $H$ has at most $3$ preimages
(Lemma~\ref{lem:Dprime}); for $d=2$, under Hypothesis~\ref{hyp:Dprime2}, it has exactly $3$ (one
in $D$ and two in $D'$, a general fibre of a dominant quasi-finite map in characteristic zero
having as many points as its degree). Since $A$ and $B$ are automorphisms, $A$ maps the components of the non-properness set of $\Phi$
onto those of $\hat\Phi$, preserving the number of preimages of a general point. For $d\ge3$,
$A^{-1}(\hat H)$ is a component with at most $3$ preimages (Lemma~\ref{lem:Dprime} for $\hat\Phi$,
which needs no hypothesis), and the only such component of $\Phi$ is $H$ (the others have
$2d-2\ge4$). For $d=2$, $A(H)$ has exactly $3$ preimages, while the components $\hat S_\rho$ of
$\hat\Phi$ have $2$ ($\hat g=s+\hat c_2s^2$ has simple roots). So $A(H)=\hat H$, $A$ preserves $y_1$ up to a
scalar, and induces on the leaves a family $\alpha_c$ of automorphisms of $\mathbb A^2$, polynomial
in $c$.

\emph{Rigidity.} For $c$ transcendental, Lemma~\ref{lem:rigid} applied to
$\widehat{\operatorname{aff}}\circ\alpha_c\circ\operatorname{aff}_c^{-1}$ gives the relation between
$g$ and $\hat g$. Since $g'(0)=1$ and $d\ge2$, $g$ has at least two distinct roots, so only finitely
many $(\mu',b_0)$ satisfy $\hat g(\mu's+b_0)=\kappa g(s)$; hence $\mu',b_0,\kappa$ do not depend on
$c$, and polynomiality of $\alpha_c$ in $c$ forces $(\hat p_0,\hat q_0)=(\mu'p_0+b_0,\mu q_0)$
(and also $\hat k_1=\mu'k_1/\mu$). Here the leaf maps $\beta$ of Lemma~\ref{lem:rigid} are induced
by $B$ on the spaces of characteristic lines of the leaves, since $B$ maps leaves of $f$ to leaves
of $\hat f$. For $d=2$, if $b_0\ne0$ the point
image $\pi_0=(p_0,q_0)$ of the fold point would lie on a second curve $C_\rho$, giving roots of $\Psi_{\pi_0}$ of total multiplicity
$\ge5>4$; so $b_0=0$.

\emph{Finiteness.} With $\hat g'(0)=1$ the theorem leaves finitely many $(\mu'/\text{torus},b_0)$
($b_0=-\mu'\rho$ with $\rho$ a simple root), and for each of them finitely many $(\hat w_0,\hat v)$:
$\hat w_0^2=\hat p_0$ and $\hat v$ a root of $R_{\hat g}(\hat w_0,\cdot)$, which is a nonzero
polynomial since $R_{\hat g}(\hat w_0,\hat w_0)=1$.
\end{proof}

\begin{corollary}\label{cor:d2moduli}
For $d=2$, write $g=s+c_2s^2$ and $t=w_0/v$; then $(v-w_0)(v+3w_0)=3/c_2$, and
\[
  I(t)=c_2w_0^2=\frac{3t^2}{(1-t)(1+3t)}
\]
takes the same value on two equivalent North elements of degree $2$ if one of them satisfies
Hypothesis~\ref{hyp:Dprime2} (by Theorem~\ref{thm:moduli} with $b_0=0$: $\mu'=\kappa$,
$\hat c_2=c_2/\mu'$, $\hat w_0^2=\mu'w_0^2$). $I(t)=I(t')$ if and only if $t'\in\{t,-t/(1+2t)\}$. In
particular, of the three degree-$2$ examples of the table in \cite[\S7.4]{M1}, with
$t=0,\frac12,\frac16$ ($I=0,\frac35,\frac1{15}$), the one with $t=0$ is inequivalent to the other
two (Hypothesis~\ref{hyp:Dprime2} holds for it), and the other two are inequivalent if the
hypothesis holds for one of them.
\end{corollary}

\begin{remark}
If in addition $\hat z_0=\mu z_0$ under the equivalence (we have not proved this), then
$J(t)=q_0/z_0=t(1+t)/(1-t)^2$ is also an invariant; $J(t)-J(-t/(1+2t))$ has numerator
$2t(1+t)(5t^2+2t+1)$, so $I$ and $J$ together would separate all classes except possibly the pairs
$\{t,-t/(1+2t)\}$ with $5t^2+2t+1=0$.
\end{remark}

\begin{remark}
Kiselev \cite{Ki3} has a one-parameter family of endomorphisms of index $4$, pairwise inequivalent
under a coarser equivalence. His family has a non-constant $\lambda$ and is not of North type, so
Theorem~\ref{thm:moduli} does not compare the two; whether they overlap is open. Theorem~\ref{thm:moduli} describes the non-degenerate North elements with $g'(0)\ne0$ of each
degree by a parameter space of dimension $d-1$; explicit invariants are given only for $d=2$. Not
treated: $g'(0)=0$ and degenerate data (Remark~\ref{rem:gprime0}), the case $d\ge3$ with multiple
roots of $g$, Hypothesis~\ref{hyp:Dprime2} for $t\ne0$, and equivalence over $\Q$ (where the cube
class of $\lambda_0$ survives).
\end{remark}

\section{Coprime orders: no lift}\label{sec:coprime}

\subsection{The fold family and the reduction}
For $k\ge2$ and $g\in K[s]$ of degree $d$ with $g(0)=0$, $g'(0)=1$, let $\xi=zy$,
$w=g(\xi)/z$ and
\[
  p_k=\xi+w^k,\qquad q_k=z+\int_0^wk\tau^{k-2}g'(p_k-\tau^k)\,d\tau .
\]
These are polynomials in $(z,y)$ with $\{p_k,q_k\}=1$ for $\{\xi,z\}=1$, i.e.\ with Jacobian
determinant $\pm z$ in the coordinates $(z,y)$ (for $k=2$ this is the Airy fold pair of \cite{M1};
see also \cite{M2}). Proof: with $G(p,w)=\int_0^wk\tau^{k-2}g'(p-\tau^k)\,d\tau$ one has
$\{p_k,z\}=1+kw^{k-1}g'(\xi)/z$, $\{p_k,w\}=-g(\xi)/z^2=-w/z$, and $\partial_wG(p_k,w)=kw^{k-2}g'(\xi)$,
so $\{p_k,q_k\}=\{p_k,z\}+\partial_wG\,\{p_k,w\}=1$. Let $\cC_{k,d}$ be the set of maps
$\Phi=(f,\lambda_0b_c,D,a_c)\colon\A^4\to\A^4$ with constant Poisson brackets obtained from
$(p_k,q_k)$ by the classical construction of Section~\ref{sec:G2} ($f=x_1(z_0+x_1x_2)$,
$a_c,b_c$ as there, $D$ with $\{D,f\}=1$, $\{D,a_c\}=\{D,b_c\}=0$). For $k=2$ these are the
classical North maps. Long's map is built on the pair $(zy+y^3,\,z+\frac32y^2)=(p_3,q_3)$ for
$g=s$ (checked by computer algebra); we do not claim that it lies in $\cC_{3,1}$ as defined
here, and for it the conclusion of Corollary~\ref{cor:nolift} is \cite[Theorem~1.4(i)]{KBF}.

\begin{remark}[Existence]
For $k=2$ and $d\ge2$, $\cC_{2,d}\ne\emptyset$ by \cite[Theorem~7.8]{M1} and Theorem~\ref{thm:G2}.
For $k\ge3$ the classical construction requires the analogue of conditions (i)--(iii). We do not
give an element of $\cC_{k,d}$ with $k\ge3$ in this paper (the author's notes contain candidates
for $(k,d)=(3,2)$, not reproduced here), so the statements below about $\cC_{k,d}$ with $k\ge3$
may be vacuous.
\end{remark}

\begin{lemma}\label{lem:fibre}
Let $\Phi\in\cC_{k,d}$. In the source coordinates $r=f$, $v=x_1$ and the dual momenta, the
symbol $\ell$ of $V$ is $v^2\eta_v$, $Z=r/v$, and on the fibre $f=r$ the pair $(a_c,b_c)$ is
\[
  \Psi_r(v,\eta)=\Bigl(\frac{p_k(z,y)-p_0-k_1(q_k(z,y)-q_0)}{r^2},\frac{q_k(z,y)-q_0}{r}\Bigr),\qquad
  z=\frac rv,\ \ y=\vartheta_1(z)-\lambda_0^{-1}rv^3\eta,
\]
with $da\wedge db=\pm\lambda_0^{-1}dv\wedge d\eta$. After the symplectic shear
$(a,b)\mapsto(a+\frac{k_1}rb,\,b)$ of the fibre, i.e.\ for the pair
$\bigl((p_k-p_0)/r^2,(q_k-q_0)/r\bigr)$, the degrees in $\eta$ are $(kd,\,d(kd-1))$; their gcd is
$d$. (Without the shear, for $d\ge2$ and $k_1\ne0$ the degrees are $(d(kd-1),d(kd-1))$.)
\end{lemma}
\begin{proof}
$y_1=\eta_r(2x_1x_2+z_0)+\eta_v$, $y_2=\eta_rx_1^2$, so $\ell=x_1^2y_1-(z_0+2x_1x_2)y_2=v^2\eta_v$,
and the $y$-coordinate of the fold pair is $\vartheta_1(Z)-\lambda_0^{-1}fx_1\ell
=\vartheta_1(r/v)-\lambda_0^{-1}rv^3\eta_v$. The Jacobian $z$ of $(p,q)$ and
$dz\wedge dy=r^2v\,dv\wedge d\eta$ give the symplectic form. Degrees: $\deg_yp_k=kd$ (from $w^k$).
The top term of $q_k$ in $y$ comes from $w^{k-1+k(d-1)}$ with coefficient a nonzero multiple of
$d\cdot\mathrm{lc}(g)\int_0^1s^{k-2}(1-s^k)^{d-1}ds$ if $d\ge2$, and from $\frac{k}{k-1}w^{k-1}$ if
$d=1$; so $\deg_yq_k=d(k-1)+kd(d-1)=d(kd-1)$. Since $z=r/v$ is generic, the leading coefficients
do not vanish on the fibre.
\end{proof}

\begin{remark}\label{rem:orders}
Computer algebra confirms the $y$-degrees of $(p_k,q_k)$ for $(k,d)=(3,1)$: $(3,2)$;
$(3,2)$: $(6,10)$; $(4,1)$: $(4,3)$; $(2,2)$: $(4,6)$; $(4,2)$: $(8,14)$. The shear in
Lemma~\ref{lem:fibre} does not affect the use in Proposition~\ref{prop:reduction}: on the quantum
side $\widehat S'=\widehat S+\frac{k_1}r\widehat T$ has the same commutator with $\widehat T$, and
since $[\widehat S,\widehat T]$ is a scalar, $\widehat S'^{\,\ell}=\widehat S^\ell+(k_1/r)^\ell\widehat T^\ell$
by Jacobson's formula, so the comparison of centres is preserved.
\end{remark}

\begin{proposition}[Reduction, after {\cite[Proposition~6.5]{KBF}}]\label{prop:reduction}
Let $\Phi=(f,b',D,a)\colon\A^4\to\A^4$ be a polynomial map with $\{D,f\}=1$, $\{a,b'\}$ a
non-zero constant and all other brackets of components zero, whose first component $f$ depends
only on the position variables, such that in rational coordinates $(r,v)=(f,v)$ of the position
plane the components $a,b'$ (which Poisson-commute with $f$) restricted to the fibres of $f$ give a
symplectic pair $(a,b)$ on $T^*\A^1_v$, polynomial in $\eta$ of degrees $(n,m)$, after a symplectic
shear of the fibre as in Lemma~\ref{lem:fibre}. If $\Gamma_\Phi$ has
a lift of multiplicity one, or if there is an endomorphism of $\operatorname{Mat}_r(A_2)$
satisfying condition (2) of \cite{KBF}, then there are a field $K_0\supseteq K(r)$ of
characteristic zero and $\widehat S,\widehat T\in K_0(v)[\partial_v]$ with
$[\widehat S,\widehat T]\in K_0^\times$ and $\ord\widehat S=n$, $\ord\widehat T=m$.
\end{proposition}
\begin{proof}[Proof (outline; status below)]
We follow \cite[\S6.2--6.3]{KBF} for Long's map, where $R=x(2-3xq)$ plays the role of $f$. In a
hypothetical lift $M$ (an $A_2$-bimodule) the operator $G=R_{x_1}-L_f$ (right multiplication by
$x_1$'s image minus left multiplication by $f$) satisfies $G^\ell=0$ in characteristic $\ell$ by the
support condition, hence is locally nilpotent in characteristic zero \cite[Lemma~3.4]{KBF}. With
$[G,\partial_r]=1$ one has the finite Taylor expansion \cite[Lemma~6.6]{KBF}; this gives
$\widetilde M=\cD e$ and $\ker G=\mathcal Be$ with $\mathcal B=K(r,v)\langle\partial_v\rangle$
\cite[Lemmas~6.7, 6.8]{KBF}. The right actions of the components $a,b$ become scalar operators
$\widehat S,\widehat T\in\mathcal B$ with constant commutator, and the comparison of centres
(\cite[(40), (49)--(51)]{KBF}) shows that $\widehat S^\ell,\widehat T^\ell$ are the twists of the
classical $a,b$ restricted to the fibre, so that the orders are the $\eta$-degrees
\cite[Lemma~6.3]{KBF}. These arguments use only that $f$ is a function of positions, that
$(r,v)$ are rational coordinates, and the central condition.
\end{proof}
\emph{Status.} We have checked that \cite[Lemmas~6.6--6.8]{KBF} use only these properties. The
identity \cite[(49)]{KBF} (central identities for rational coordinate vector fields) is stated in
\cite{KBF} for Long's coordinates; we expect its analogue for $(r,v)$ to follow from the same
generic argument, but we have not written it out. Proposition~\ref{prop:reduction}, and everything
that depends on it, is therefore conditional on this analogue.

\subsection{The theorem on coprime orders}
\begin{theorem}\label{thm:T}
Let $K_0$ be a field of characteristic zero, $F$ the function field of a curve over $K_0$, $D$ a
nonzero $K_0$-derivation of $F$ with field of constants $K_0$, and $n,m\ge2$ coprime. Then there
are no $P,Q\in F[D]$ of orders $n,m$ with $[P,Q]=\kappa\in K_0^\times$.
\end{theorem}
\emph{Status.} Steps (N) and (b) below are complete. Step (a) uses the standard theory of
canonical solutions in sectors at an irregular singular point and their holomorphic dependence on
parameters for isomonodromic families \cite{JMU,Sib,Bal}; for the twisted (ramified) formal type
see \cite{BrSa,BY}; the case $n=2$ is treated in this way by Shimomura \cite{Sh1}. We cite this and
do not reprove it; we have not matched it to precise theorem numbers in these references.

\begin{proof}
\emph{(N) Normalization.} Let $a,b$ be the leading coefficients of $P,Q$. The coefficient of
order $n+m-1\ge1$ of $[P,Q]$ is $naD(b)-mbD(a)=0$, so $b^n=c\,a^m$ with $c\in K_0^\times$. Choose
integers $x,y$ with $xn+ym=1$ and put $h=a^xb^y$; then $h^n\in K_0^\times a$ and $h^m\in
K_0^\times b$, so with $\delta=hD$ the leading coefficients of $P$, $Q$ in $\delta$ are constants;
rescale them to $1$ (changing $\kappa$ by a constant). Write $P=\delta^n+u_{n-1}\delta^{n-1}+\dots$
and $\Delta=\delta+u_{n-1}/n$. Since $[\Delta,\phi]=\delta(\phi)$ for $\phi\in F$, the map
$\Delta\mapsto\delta$ is an automorphism of $F[\delta]$; applying it we may assume
$u_{n-1}=0$. Let $R=P^{1/n}=\delta+O(\delta^{-1})$ in the ring of pseudodifferential operators over
$F$, and write $Q=\sum_{j\le m}c_jR^j$, $c_j\in F$. Since $[R^n,c]=n\,\delta(c)R^{n-1}+\dots$,
comparing $[P,Q]=\kappa$ from the top shows $\delta(c_j)=0$ for $j>1-n$ and
$n\,\delta(c_{1-n})=\kappa$. So $t:=nc_{1-n}/\kappa\in F$ satisfies $\delta(t)=1$; $t\notin K_0$,
$F$ is finite over $K_0(t)$, and $\delta=d/dt$. Also $c_{-n}$ is constant (compare the
coefficient of $R^{-1}$, using $[R,t]=1+O(\delta^{-2})$).

\emph{(a) Rationality in $t$.} $F$ is finitely generated, so we may assume $K_0\subset\C$. Near a
point $t_0$ where all coefficients are holomorphic, $P=W\partial^nW^{-1}$ with a dressing operator
$W=1+O(\partial^{-1})$ ($\partial=d/dt$), unique up to right multiplication by constant
coefficient series. Then $Q_0=W^{-1}QW$ satisfies $[\partial^n,Q_0]=\kappa$; as
$[\partial^n,\frac\kappa nt\partial^{1-n}]=\kappa$, the difference commutes with $\partial^n$ and
has constant coefficients:
\[
  W^{-1}QW=C(\partial)+\tfrac\kappa n\,t\,\partial^{1-n},\qquad C(\partial)=\sum_{j\le m}C_j\partial^j,
  \ C_j\in\C,\ C_m=1 .
\]
Put $\lambda=z^n$ and $\hat\psi=W\,e^{tz+\theta_0(z)}$ with $\kappa\,\partial_\lambda\theta_0=C(z)$. Then
$(P-\lambda)\hat\psi=0$ and $\kappa\partial_\lambda\hat\psi=Q\hat\psi$, so $\hat\psi$ is a formal
solution of the compatible system $(P-\lambda)\psi=0$, $\kappa\partial_\lambda\psi=Q\psi$; written as
a first-order system in $t$ and $\lambda$ the $\lambda$-equation has polynomial coefficients in
$\lambda$ and an irregular singularity at $\lambda=\infty$. After the pull-back $z^n=\lambda$ the
exponents along the branches $z\mapsto\omega^az$ ($\omega=e^{2\pi i/n}$) differ at top order by
a nonzero multiple of $z^{n+m}(\omega^{a(n+m)}-\omega^{b(n+m)})$, which is $\ne0$ for $a\ne b$
because $\gcd(n,n+m)=1$. So the formal type is of one level, with pairwise distinct leading
exponents, and it does not depend on $t$ (it is determined by the constants $C_j$).

\emph{[Cited input.]} For such a family, the canonical solutions $\Psi_k(t,\lambda)$ in the
sectors at $\lambda=\infty$ (asymptotic to $\hat\psi$) exist, are unique, are entire in $\lambda$
after multiplication by an entire fundamental matrix, depend holomorphically on $t$ along paths
avoiding the singularities of the coefficients, and the Stokes matrices are independent of $t$
\cite{JMU,Sib,Bal,BrSa}.

Let $\gamma$ be a loop in the $t$-plane based at $t_0$ avoiding the singular points, and $u^\gamma$
the analytic continuation of the coefficients, giving $P^\gamma,Q^\gamma$ with the same $C_j$ and the
same Stokes data. Then $\mathcal C=\Psi_k^\gamma\Psi_k^{-1}$ is independent of $k$, entire in
$\lambda$, and by the asymptotics $\Psi_k=D(z)(V+O(z^{-1}))e^{\Theta}$ ($D=\operatorname{diag}(z^i)$,
$V$ Vandermonde) its entries are $O(|\lambda|^{(n-2)/n})$; hence $\mathcal C$ is independent of
$\lambda$. Its first row gives a differential operator $\widetilde A=\sum_j\mathcal C_{0j}(t)\partial^j$
with $\widetilde A\psi=\psi^\gamma$ for all solutions and all $\lambda$, so $\widetilde AP=P^\gamma\widetilde A$
and $\widetilde AQ=Q^\gamma\widetilde A$ (an operator of finite order killing $\ker(P-\lambda)$ for all
$\lambda$ is zero; $\kappa\partial_\lambda$ commutes with $\widetilde A$). Then $\ker\widetilde A$ is a
finite-dimensional space stable under $P$ and $Q$ with $[P,Q]=\kappa\ne0$; taking traces,
$\ker\widetilde A=0$, so $\ord\widetilde A=0$, $\widetilde A=c(t)$. From $cPc^{-1}=P^\gamma$ and the
absence of $\partial^{n-1}$-terms, $c'=0$; so $P^\gamma=P$, $Q^\gamma=Q$. Thus the coefficients have
trivial monodromy around every point; being algebraic functions of $t$, they lie in $\C(t)$.

\emph{(b) No pair with coefficients in $\C((1/t))$.} Give $t^i\xi^j$ the weight $i+\sigma j$,
$\sigma>0$. Since $[\xi,t^i]$ lowers the weight by $\sigma+1$, the associated graded is commutative
and the leading part of $[P,Q]$ has weight $f(\sigma)=w_P(\sigma)+w_Q(\sigma)-\sigma-1$ unless the
leading forms Poisson-commute. As $[P,Q]=\kappa$ has weight $0$, $f(\sigma)\ge0$ for all $\sigma>0$,
and $f(\sigma)>0$ forces $\{p_\sigma,q_\sigma\}=0$. For large $\sigma$, $p_\sigma=\xi^n$,
$q_\sigma=\xi^m$, $f=\sigma N-1$, $N=n+m-1$. Let $\sigma_b$ be the first value (going down) at which
a vertex changes. If $\sigma_b>1/N$, then $f(\sigma_b)>0$, so $p_{\sigma_b},q_{\sigma_b}$ are
quasi-homogeneous, Poisson-commuting, hence $p_{\sigma_b}^m\propto q_{\sigma_b}^n$; by unique
factorization and $\gcd(n,m)=1$, $p_{\sigma_b}=\alpha(\xi+\beta t^{\sigma_b})^n$, and $u_{n-1}=0$
gives $\beta=0$, so no vertex changes, a contradiction. Hence the vertices stay $(0,n)$, $(0,m)$
down to $\sigma=1/N$; if no edge appeared at $\sigma=1/N$, then $f<0$ for $\sigma<1/N$, impossible.
So there is a term $t^i\xi^j$ on the edge, $i=(n-j)/N$ (or $(m-j)/N$ for $Q$) with $0<n-j\le
n<N$ (resp.\ $0<m-j\le m<N$, using $n,m\ge2$); so $i\notin\Z$, contradicting
coefficients in $\C((1/t))$. With (a) this proves the theorem.
\end{proof}

\begin{remark}
(1) For $(n,m)=(2,3)$ the theorem is \cite[Lemma~6.1]{KBF}; there the proof is by the residue
theorem for $\omega=tW\,dt$. For $n=2$ and general $m$ (Painlev\'e~I hierarchy) the conclusion
follows from the meromorphy of all solutions \cite{Sh1} and the non-existence of rational
solutions \cite[Corollary~1.2]{Sh2} (for the hierarchy with lower times as in \cite{Sh2}). Hayford
states the Painlev\'e property for the $(3,4)$ string equation \cite{Hay2}; Beals--Sattinger
sketch it in general \cite{BeSa}. We did not find the non-existence of algebraic solutions for
$n\ge3$ stated in the literature.

(2) Coprimality is used three times: in (N) (the leading coefficients), in (a) (distinct leading
exponents) and in (b). For $\gcd(n,m)=d\ge2$ the statement is false: the Airy pairs of
\cite{M1} lie in $K(z)[\partial_z]$ and have orders $(2d,d(2d-1))$. After the normalization (N)
their coefficients branch at $t=0$ (for $d=2$, $t\propto z^{3/2}$), and there the formal type of
(a) degenerates, since branches $a$ and $a+n/\gcd$ have equal leading exponents.

(3) A second argument, independent of (a), reaches the same conclusion via the residue of
$t\,u_{n-2}\,dt$ (generalizing \cite[Lemma~6.1]{KBF}) assuming the value
$[t^{-2}]u_{n-2}=n(n-1)(m-1)/(24(n+m-1))$ at infinity; this value was checked in six cases and
follows from the genus-one formula of Dubrovin--Zhang \cite{DZ} if that formula applies here. We do not use
it.
\end{remark}

\begin{corollary}\label{cor:nolift}
Let $\Phi$ be as in Proposition~\ref{prop:reduction} with $\gcd(n,m)=1$ and $n,m\ge2$. Then
$\Gamma_\Phi$ has no lift of multiplicity one, and there is no endomorphism of
$\operatorname{Mat}_r(A_2)$ satisfying \cite[(2)]{KBF} for $\Phi$. In particular this holds for
every $\Phi\in\cC_{k,1}$, $k\ge3$ (orders $(k,k-1)$; we have not shown that $\cC_{k,1}\ne\emptyset$).
\end{corollary}
\begin{proof}
Proposition~\ref{prop:reduction}, Lemma~\ref{lem:fibre} and Theorem~\ref{thm:T} (applied with
$F=K_0(v)$, $D=\partial_v$).
\end{proof}
The status of Corollary~\ref{cor:nolift} is that of its ingredients: Theorem~\ref{thm:T} with the
cited analytic input, and Proposition~\ref{prop:reduction}, which is conditional on the analogue
of \cite[(49)]{KBF}.

\section{The leaf criterion}\label{sec:conj}

For $\Phi\in\cC_{k,d}$ the fold pair $(p_k,q_k)$ is generated by a polynomial phase whose
critical set has $k-1$ branches (``leaves'') over the fold; for $k=2$ there is one leaf, and
for $k\ge3$ there are $k-2$ leaves besides the one carrying the graph. In the natural quantization by oscillatory integrals the extra
leaves stay in the $p$-support (computed for $k=3$, $p=7,11,13$ in our notes); this is the
heuristic behind the following conjecture.

\begin{conjecture}[Leaf criterion]\label{conj:leaf}
Let $\Phi\in\cC_{k,d}$. Then $\Gamma_\Phi$ has a lift of multiplicity one if and only if $k=2$.
\end{conjecture}

\begin{center}\small
\begin{tabular}{lllll}
maps & orders & leaves & lift (mult.\ 1) & where\\\hline
North, $\cC_{2,d}$, $d\ge2$ & $(2d,d(2d-1))$ & $1$ & yes &
\ref{thm:G2}, \ref{cor:northlift}\\
South (C1), data over a number field & --- & --- & yes & Cor.~\ref{cor:southlift}\\
Long, $(k,d)=(3,1)$ & $(3,2)$ & $2$ & no & \cite[Thm.~1.4(i)]{KBF}\\
$\cC_{k,1}$, $k\ge3$ & $(k,k-1)$ & $k-1$ & no (conditional) & Cor.~\ref{cor:nolift}\\
$\cC_{3,2}$ & $(6,10)$ & $2$ & conjecturally no (outline) & Conj.~\ref{thm:32}\\
$\cC_{k,d}$, $k\ge3$, $d\ge2$ & $(kd,d(kd-1))$ & $k-1$ & conjecturally no & Section~\ref{sec:d2}
\end{tabular}
\end{center}

South maps have no component depending on positions only (all components are quadratic in the
momenta), so the reduction of Proposition~\ref{prop:reduction} does not apply to them directly;
the leaf count is not defined for them in the same way. In the sense that all roots of the
generating function $\omega(\gamma(c),y)-m(c)$ are used by the graph (degree $n(n+2)$, no extra
branch), they are on the one-leaf side, in accordance with Corollary~\ref{cor:southlift}.

The direction ``$k=2\Rightarrow$ lift'' is Corollary~\ref{cor:northlift}; Theorem~\ref{thm:G2}
shows that no further condition is needed on the quantum side. The direction ``$k\ge3\Rightarrow$ no lift'' is Corollary~\ref{cor:nolift}
for $d=1$ (with its status, and possibly vacuously, as non-emptiness of $\cC_{k,1}$ is not shown
here); for $(k,d)=(3,2)$ we only outline an argument (Conjecture~\ref{thm:32}), and it is open for
the other $(k,d)$ with $d\ge2$.

\section{The case \texorpdfstring{$d\ge2$}{d >= 2}}\label{sec:d2}

For $d\ge2$ the reduced orders $(kd,d(kd-1))$ have $\gcd=d$, and Theorem~\ref{thm:T} does not
apply: both (a) and (b) of its proof fail. The coefficients of the reduced pair live on the
curve $x=Z^{1/d}$, and $t\propto x^{d+1}$ after the normalization (N).

\subsection{The case \texorpdfstring{$(k,d)=(3,2)$}{(k,d)=(3,2)}: an outline}
We state the expected result for $(3,2)$ and outline an argument for it. The outline depends on
the premises (P1)--(P5) below and on computations that are not reproduced in this paper (the Galois
equivariance of step~1, the inequality $c_q\le0$ of step~2, the variance lemma and the value
$\gamma=3/4$ of step~3, and the Gr\"obner basis computation of step~4). It is not a proof, and we
do not claim the statement as a theorem.

\begin{conjecture}\label{thm:32}
Let $\Phi\in\cC_{3,2}$. Then $\Gamma_\Phi$ has no lift of multiplicity one in the sense of
Definition~\ref{def:lift} (equality of $p$-supports for \emph{all} closed points of a dense open
set).
\end{conjecture}
By Proposition~\ref{prop:reduction} (after reduction to finitely generated models), it would
suffice to show that there is no pair $\widehat S,\widehat T\in K_0(v)[\partial_v]$ of orders
$(6,10)$ (after the shear of Lemma~\ref{lem:fibre}) with $[\widehat S,\widehat T]=\kappa\ne0$ whose
$\ell$-th powers are, for almost all $\ell$, the Frobenius twists of the reduced classical pair of
$\Phi$.

\begin{enumerate}
\item[(P1)] \emph{Analytic input.} For the pulled-back equation in $z=\lambda^{1/n}$ (irregular at
$z=\infty$, several levels), considered as a family in the parameter $t$ near a circle around a
point $t_0\ne0$ on which the orders and leading coefficients of the differences of the exponential
factors are constant, there are actual solutions in sectors of opening $>\pi$, asymptotic to the
formal solution, unique, and holomorphic in $t$. This is standard in the unramified one-level case
used in Theorem~\ref{thm:T}; in the present parametric multi-level case it is \emph{not} covered by
the main theorem of Cotti--Guzzetti--Masoero \cite{CGM}, whose \S4.4 excludes it. The intended
reference is the combination of Sch\"afke \cite{Sch01} (formal solutions holomorphic in the
parameter under ``well behaviour'', which holds here) with \cite[Theorem~2.21]{CGM} applied to the
truncated system; the uniformity of the Levinson-type condition on maximal sectors has not been
checked. (The topological side, local constancy of Stokes data in good families, is in
\cite{Sab,Boa}; it does not give the analytic uniqueness and holomorphy needed here.)
\item[(P2)] \emph{Band shape.} The shape of the local band at $Z=0$ (Euler degrees and $\theta$-degree
bounds of the components, and the leading terms $P_{\rm top}=z^{-1}(\theta+\alpha)$,
$Q_{\rm top}=\varepsilon z$) follows from the Newton polygon of the shadow. This step has not been
re-examined independently.
\item[(P3)] \emph{Edge at infinity.} The edge of the Newton polygon at $t=\infty$ is the edge
$(\Delta^6,x\Delta)$ of the shadow (argument by a weight grading in which the associated graded
ring is commutative; written only in outline).
\item[(P4)] \emph{Rational exponents at $t=0$.} The local exponents at $t=0$ are rational. This
uses the strong form of Definition~\ref{def:lift} (all closed points of a dense open set), and
does not follow from the reduction of Proposition~\ref{prop:reduction} for a Zariski-dense set of
primes alone. It is needed because the variance lemma in step~(3) below uses that the exponents
are real.
\item[(P5)] \emph{The reduction.} Proposition~\ref{prop:reduction} for $\cC_{3,2}$, including the
analogue of \cite[(49)]{KBF} for the coordinates $(r,v)$ (the central expression of
$\partial^\ell$), which is not written out.
\end{enumerate}

\emph{Outline of the argument.} By Proposition~\ref{prop:reduction} it suffices to exclude pairs of
orders $(6,10)$ over $K_0(x)$ with the reduced classical data.
\begin{enumerate}
\item \emph{Equivariance.} The Galois automorphism $x\mapsto\zeta_dx$ forces $c_j=0$ for
$d\nmid j$ and $t=\frac{d}{d+1}x^{d+1}$ exactly (no constant term). Consequently, away from $t=0$
the exponent differences inside a group of branches are exactly $t(\omega^a-\omega^b)z$, and the
formal type is good for $t\ne0$. (By hand.)
\item \emph{No moving poles.} At points $Z_0\ne0$ the local monodromy of $P-\lambda$ is trivial
(the argument of Theorem~\ref{thm:T}(a) on a small circle, with the input (P1)); the coupled
solution has monodromy independent of $\lambda$, so it suffices to show that it is trivial in one
sector for $|\lambda|$ large. Hence the local residues satisfy $c_q\le0$, with equality only at
regular points.
\item \emph{Residue identity.} With the value $\gamma=[t^{-2}]u_{4}=3/4$ at infinity, the residue
theorem for $t\,u_{n-2}\,dt$ and a ``variance lemma'' for the exponents at $Z=0$ (from
$(x^m-1)A=(x^n-1)B$ for the exponent generating functions; this uses (P4)) force: no moving poles,
and the base at $Z=0$ is $f=(\theta-r)^2$ (all exponents of multiplicity $d$ in one arithmetic
progression). The value $3/4$ was obtained by an exact symbolic computation for the $(6,10)$
branch with the parity constraint of step~(1), with the free lower times as indeterminates: it is a
polynomial identity in these parameters, not a numerical sample. The edge at infinity used here is
(P3).
\item \emph{Band computation at $Z=0$.} For that base the local recursion of $[P,Q]=\kappa$ is
inconsistent at stage $8=N$; verified in characteristic zero (Singular, Gr\"obner basis $\{1\}$ over
$\Q$). This uses the band shape (P2). For other bases, $13$ cases were checked modulo a large prime
(some at two primes, one in characteristic zero), all inconsistent; by step~(3) these bases do not
occur.
\end{enumerate}

\subsection{General \texorpdfstring{$k\ge3$, $d\ge2$}{k >= 3, d >= 2}}
Assuming (A) scalar local monodromy at moving poles and (B) the
formula $\gamma=n(n-1)(m-1)/(24(n+m-1))$, the residue identity
$\sum_{\text{moving}}c_q=\frac n2\bigl[(d+1)\mathrm{Var}_0-\frac{d^2(d+1-k)}{12}\bigr]$ gives:
for $k\ge d+2$ no pair exists; for $k=d+1$ the base is forced to be $(\theta-r)^2$; for $k\le d$
the number of moving poles is bounded. The identity was checked on the North $(4,6)$ pair, which
exists (as it must, $k=2$). Step~(2) above removes (A) in general, modulo (P1); (B) is checked only for
$(6,10)$, and the band computation for the forced base is done only for $(3,2)$. A lemma excluding
resonant bases of the Airy class with $q\ge1$ by stage $N+2$ is missing for general $(k,d)$. The
general case $k\ge3$, $d\ge2$ is open.

\section{Open questions}\label{sec:open}
We collect the questions left open in this paper. Statements marked as conjectures or hypotheses
above are not used as facts anywhere else.
\begin{enumerate}
\item \emph{The leaf criterion.} Conjecture~\ref{conj:leaf}; in particular the case $(k,d)=(3,2)$
(Conjecture~\ref{thm:32}), for which we have only an outline under the premises (P1)--(P5), and the
general case $k\ge3$, $d\ge2$ (Section~\ref{sec:d2}).
\item \emph{Non-emptiness.} Is $\cC_{k,d}\ne\emptyset$ for $k\ge3$? Without examples, the
statements about these families may be vacuous.
\item \emph{The reduction.} Proposition~\ref{prop:reduction} is given as an outline following
\cite[\S6.2--6.3]{KBF}. Write out its proof for the coordinates $(r,v)$, including the analogue of
\cite[(49)]{KBF}; together with the cited analytic input of Theorem~\ref{thm:T}, this would make
Corollary~\ref{cor:nolift} and Theorem~F unconditional.
\item \emph{Moduli of North elements.} The North elements with $g'(0)=0$ and those with degenerate
data (Remark~\ref{rem:gprime0}); Hypothesis~\ref{hyp:Dprime2} for all North elements of degree $2$
(checked only for $t=0$); the relation $\hat z_0=\mu z_0$, which would make $J(t)$ an invariant;
the case $d\ge3$ with multiple roots of $g$; equivalence over $\Q$.
\item \emph{Moduli of South elements.} An analogue of Theorem~\ref{thm:moduli} for South elements.
\item \emph{Other known endomorphisms.} Are Kiselev's families of index $4$ \cite{Ki3} compositions
of North elements with automorphisms? Is Petkov's endomorphism \cite{Pe} a South element (its
classical part agrees with a South classical map, \cite{M4})?
\item \emph{Classification.} Is every endomorphism of $A_2$ that is not an automorphism a
composition of automorphisms and North and South elements? By Theorem~B a positive answer would
imply $JC_2$ (Remark~\ref{rem:classification}). We do not know whether the two families suffice;
if not, the question is which further families are needed.
\end{enumerate}

\appendix
\appendix
\section{A proof of \texorpdfstring{(L4$'$)}{(L4')}}\label{app:L4}

Throughout, $k$ is an algebraically closed field of characteristic zero. For a polynomial map
$f\colon\A^2\to\A^2$ with non-zero constant Jacobian determinant (such a map is \'etale, hence
dominant and quasi-finite) we write $A_f=J(f)$ for the non-proper value set, defined as in
Section~\ref{sec:J} as the set of points over which $f$ is not finite.

\begin{proposition}\label{prop:L4prime}
Let $f=(P,Q)\colon\A^2\to\A^2$ be a polynomial map over $k$ whose Jacobian determinant $J$ is a
non-zero constant. Then the line $\{v=0\}$ is not contained in $A_f$, where $(u,v)$ are the
coordinates of the target. In particular no irreducible component of $A_f$ is the line
$\{v=0\}$.
\end{proposition}

\begin{corollary}\label{cor:L4}
Let $f$ be as in Proposition~\ref{prop:L4prime}. Then no irreducible component of $A_f$ is
isomorphic to $\A^1$.
\end{corollary}
\begin{proof}
Let $\Gamma$ be an irreducible component of $A_f$ with $\Gamma\cong\A^1$. Then $\Gamma$ is the
image of a closed embedding $\A^1\to\A^2$, and by the theorem of Abhyankar--Moh and Suzuki
\cite{AM,Su} (valid over every field of characteristic zero \cite{AM}) there is a polynomial
automorphism $\sigma$ of the \emph{target} plane with $\sigma(\Gamma)=\{v=0\}$. The Jacobian
determinant of $\sigma$ is a non-zero constant, so $\sigma\circ f$ again has a non-zero constant
Jacobian determinant, and $A_{\sigma\circ f}=\sigma(A_f)$ by (J1). So $\{v=0\}$ is a component
of $A_{\sigma\circ f}$, contradicting Proposition~\ref{prop:L4prime} for $\sigma\circ f$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:L4prime}]
\emph{Notation.} A linear change of the coordinates $(x,y)$ of the source changes neither $A_f$
nor the hypothesis. After a general such change, $P$ and $Q$ have the form $a\,y^{D}+{}$(terms of
lower degree in $y$) with $a\in k^\times$ and $D$ the total degree; we call this \emph{monic in
$y$}. ($\deg P,\deg Q\ge1$ because $J\ne0$.) Let $\mathcal K=\bigcup_Nk((x^{-1/N}))$ be the
field of Puiseux series in $x^{-1}$; for $0\ne\phi\in\mathcal K$ let $\ord_x\phi\in\Q$ be the
exponent of its leading term, and $\ord_x0=-\infty$. By monicity, the roots $u_1,\dots,u_D$ of
$P(x,Y)$ and the roots $v_1,\dots,v_{D'}$ of $Q(x,Y)$ in $\mathcal K$ have $\ord_x\le1$. Let
$\xi$ be an indeterminate. For
\[
  \varphi=\varphi_0+\xi x^{\theta},\qquad\varphi_0\in\mathcal K\ \text{a finite sum of terms of
  exponents in }(\theta,1],\quad\theta\in\Q,\ \theta\le1,
\]
write
\[
  P(x,\varphi)=p_\varphi(\xi)\,x^{\alpha_\varphi}+\text{lower},\qquad
  Q(x,\varphi)=q_\varphi(\xi)\,x^{\beta_\varphi}+\text{lower},\qquad
  p_\varphi,q_\varphi\in k[\xi]\setminus\{0\},
\]
where ``lower'' denotes terms with smaller exponents of $x$ (and coefficients in $k[\xi]$).

\emph{Step 1 (leading terms).} Let $\varphi=\varphi_0+\xi x^\theta$ be as above and
$\kappa_i=\ord_x(u_i-\varphi_0)$, $d_i$ the coefficient of $x^\theta$ in $u_i-\varphi_0$. If
$\kappa_i>\theta$, the leading term of $\varphi-u_i$ is that of $\varphi_0-u_i$, of exponent
$\kappa_i$, with coefficient in $k^\times$. If $\kappa_i\le\theta$, the leading term of
$\varphi-u_i$ is $(\xi-d_i)x^\theta$. As $P(x,Y)=a\prod_i(Y-u_i)$,
\begin{equation}\label{eq:lead}
  \alpha_\varphi=\sum_i\max(\kappa_i,\theta),\qquad
  p_\varphi(\xi)=a'\prod_{\kappa_i\le\theta}(\xi-d_i),\quad a'\in k^\times .
\end{equation}
Moreover, if $\delta$ is an element of a Puiseux series field $\mathcal K'\supset\mathcal K$
over an extension field $k'\supset k$, with $\ord_x\delta<\theta$, and $\xi_0\in k'$ is
transcendental over $k$, then the leading term of $P(x,\varphi_0+\xi_0x^\theta+\delta)$ is
$p_\varphi(\xi_0)\,x^{\alpha_\varphi}$: the leading terms of the factors are not affected by
$\delta$, and $\xi_0-d_i\ne0$. The same holds for $Q$, with the roots $v_j$.

\emph{Step 2 (a dicritical series).} Suppose $\{v=0\}\subset A_f$. Let $X\supset\A^2$ be a smooth
projective surface on which $f$ extends to a morphism $F\colon X\to\mathbb P^1\times\mathbb P^1$
(resolution of the indeterminacies of $f$ on a compactification). Since $F$ is proper and $f$ is
quasi-finite, $f$ is finite over an open set $U\subset\A^2$ if and only if
$F^{-1}(U)\subset\A^2$; so $A_f=F(X\setminus\A^2)\cap\A^2$. The set $X\setminus\A^2$ is a finite
union of irreducible curves, so there is one of them, $E$, such that $F(E)$ is the closure of
$\{v=0\}$. Let $\nu=\ord_E$, a discrete valuation of $k(x,y)$, trivial on $k$. Then $\nu(Q)>0$,
and $\nu(P)=0$ with the residue of $P$ transcendental over $k$ ($P$ restricts on $E$ to a
non-constant function). Not both $\nu(x)\ge0$ and $\nu(y)\ge0$, because the centre $E$ of $\nu$
on $X$ does not meet $\A^2$. In fact $\nu(x)<0$: otherwise $\nu(y)<0$, and by monicity
$\nu(P)=D\,\nu(y)<0$.

Put $u:=P$. The valuation $\nu$ is trivial on $k(u)$, and $\nu(x)<0$; so its restriction to
$k(u)(x)$ is the $x^{-1}$-adic valuation (up to a positive factor). The polynomial
$P(x,Y)-u$ is irreducible over $k(u)(x)$ (it is of degree one in $u$), and
$k(x,y)=k(u)(x)[Y]/(P(x,Y)-u)$. The extensions of the $x^{-1}$-adic valuation to this field are
given by the roots of $P(x,Y)-u$ in the field $\mathcal K'$ of Puiseux series in $x^{-1}$ over
the algebraic closure $k'$ of $k(u)$. So there is a root
\[
  \mathcal U=\sum_{i\ge0}\gamma_i\,x^{1-i/N}\in\mathcal K',\qquad P(x,\mathcal U)=u,
\]
such that $\nu(R)=-e\cdot\ord_xR(x,\mathcal U)$ for all $R\in k(x,y)$, with a constant $e>0$
($\ord_x\mathcal U\le1$ again by monicity). Not all $\gamma_i$ lie in $k$, since otherwise
$u=P(x,\mathcal U)$ would have coefficients in $k$. Let $\gamma_n$ be the first coefficient
which is not in $k$; it is transcendental over $k$, as $k$ is algebraically closed. Put
\[
  \theta_{\rm end}=1-n/N,\qquad\varphi_0=\sum_{i<n}\gamma_ix^{1-i/N},\qquad
  \varphi=\varphi_0+\xi x^{\theta_{\rm end}} .
\]
By the last statement of Step~1, with $\xi_0=\gamma_n$ and
$\delta=\sum_{i>n}\gamma_ix^{1-i/N}$, the leading term of $P(x,\mathcal U)=u$ is
$p_\varphi(\gamma_n)x^{\alpha_\varphi}$, and the leading exponent of $Q(x,\mathcal U)$ is
$\beta_\varphi$. Hence $\alpha_\varphi=0$ and $p_\varphi(\gamma_n)=u\notin k$, so that
$\deg p_\varphi>0$; and $\beta_\varphi=-\nu(Q)/e<0$.

\emph{Step 3 (the family of truncations).} For rational $\theta\in[\theta_{\rm end},1]$ let
\[
  \varphi_\theta=(\text{the terms of }\varphi_0\text{ of exponent}>\theta)+\xi x^\theta,
  \qquad\alpha(\theta)=\alpha_{\varphi_\theta},\quad\beta(\theta)=\beta_{\varphi_\theta},
\]
and let $c_\theta\in k$ be the coefficient of $x^\theta$ in $\varphi_0$ (zero if there is no
such term); thus $\varphi_{\theta_{\rm end}}=\varphi$. Let $\kappa_i=\ord_x(u_i-\varphi_0)$.
The series $u_i-\varphi_0$ and $u_i-(\text{terms of }\varphi_0\text{ of exponent}>\theta)$
differ by terms of exponent at most $\theta$; so by \eqref{eq:lead}
\[
  \alpha(\theta)=\sum_i\max(\kappa_i,\theta),\qquad
  p_{\varphi_\theta}(\xi)=a'\prod_{\kappa_i\le\theta}(\xi-d_{i,\theta}),
\]
where $d_{i,\theta}$ is the coefficient of $x^\theta$ in $u_i$; and for $\kappa_i\le\theta$ we
have $d_{i,\theta}=c_\theta$ if and only if $\kappa_i<\theta$. Consequently:
\begin{itemize}
\item[(a)] the function $\alpha$ (defined by the formula for all real
$\theta\in[\theta_{\rm end},1]$) is continuous, non-decreasing and piecewise linear, with
rational breakpoints, rational values at rational points, and with slope
$\#\{i:\kappa_i<\theta\}$ on the left of $\theta$;
\item[(b)] $\alpha$ is strictly increasing on a left neighbourhood of $\theta$ if and only if
some $\kappa_i<\theta$, if and only if $p_{\varphi_\theta}(c_\theta)=0$.
\end{itemize}
The same holds for $\beta$, $q$ and the roots $v_j$ of $Q$.

\emph{Step 4 (the level $\beta=0$).} We have $\beta(1)=\deg Q>0$ (all $\ord_x(v_j-\varphi_0)$
are at most $1$) and $\beta(\theta_{\rm end})=\beta_\varphi<0$. In particular
$\theta_{\rm end}<1$, that is, $n\ge1$: the case $\theta_{\rm end}=1$ ($n=0$, the leading
coefficient $\gamma_0$ of $\mathcal U$ already transcendental over $k$) does not occur. Indeed,
in that case $\varphi_0=0$ and $\varphi=\xi x$, and by \eqref{eq:lead}, as all roots $v_j$ of
$Q(x,Y)$ have $\ord_x\le1$, $\beta_\varphi=\sum_j\max(\ord_xv_j,1)=\deg Q>0$ (directly:
$Q(x,\xi x)=Q_{\rm top}(1,\xi)\,x^{\deg Q}+\text{lower}$, where the leading form $Q_{\rm top}$ of
$Q$ satisfies $Q_{\rm top}(1,\xi)\ne0$ by monicity), which contradicts $\beta_\varphi<0$ from
Step~2. So the interval $[\theta_{\rm end},1]$ is not reduced to a point, and the functions
$\alpha$, $\beta$ of Step~3 are considered on a proper interval. Let
$\theta^*=\min\{\theta\in[\theta_{\rm end},1]:\beta(\theta)=0\}$. Then $\theta^*>\theta_{\rm end}$,
and $\beta<0$ on $[\theta_{\rm end},\theta^*)$, so $\beta$ is strictly increasing on a left
neighbourhood of $\theta^*$; by (a), $\theta^*$ is rational. Put $\psi=\varphi_{\theta^*}$ and
$c=c_{\theta^*}$. By (b) for $Q$: $q_\psi(c)=0$. So $q_\psi$ is not constant, and
$q_\psi'\ne0$.

\emph{Step 5 ($p_\psi$ has a root).} Since $\deg p_\varphi>0$, by \eqref{eq:lead} there is a root
$u_i$ of $P$ with $\kappa_i\le\theta_{\rm end}<\theta^*$. By (b), $p_\psi(c)=0$. By (a), $\alpha$
has slope at least $1$ on $(\theta_{\rm end},\theta^*]$, so
$\alpha_\psi=\alpha(\theta^*)>\alpha(\theta_{\rm end})=\alpha_\varphi=0$.

\emph{Step 6 (the Jacobian).} Write $\psi=\psi_0(x)+\xi x^{\theta^*}$ and consider
$\widetilde P=P(x,\psi)$, $\widetilde Q=Q(x,\psi)$, finite sums of terms $b(\xi)x^r$ with
$b\in k[\xi]$, $r\in\Q$. By the chain rule for the formal derivatives,
\[
  \partial_x\widetilde P\,\partial_\xi\widetilde Q-\partial_\xi\widetilde P\,\partial_x\widetilde Q
  =J\cdot\partial_\xi\psi=J\,x^{\theta^*}.
\]
On the other hand $\widetilde P=p_\psi(\xi)x^{\alpha_\psi}+\text{lower}$ with $\alpha_\psi>0$, and
$\widetilde Q=q_\psi(\xi)x^{0}+\text{lower}$. So
$\partial_x\widetilde P\,\partial_\xi\widetilde Q=\alpha_\psi\,p_\psi q_\psi'\,x^{\alpha_\psi-1}+\text{lower}$,
with $\alpha_\psi\,p_\psi q_\psi'\ne0$, while $\partial_x\widetilde Q$ has only terms of exponent
less than $-1$ (the term of exponent $0$ is killed by $\partial_x$), so that
$\partial_\xi\widetilde P\,\partial_x\widetilde Q$ has only terms of exponent less than
$\alpha_\psi-1$. Comparing leading terms,
\[
  \alpha_\psi\,p_\psi(\xi)\,q_\psi'(\xi)=J\in k^\times .
\]
Hence $p_\psi$ is a non-zero constant, contradicting $p_\psi(c)=0$.
\end{proof}
The constant Jacobian is used only in the last step. The argument uses only Puiseux series,
valuations and formal derivatives.

\end{document}